\documentclass[11pt,twoside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[letterpaper,hmargin=1.08in,vmargin=1.02in,headheight=15pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,61,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Connectivity of the minimal spanning forest in six-dimensional spread-out percolation},
  pdfauthor={Tianyi Bai and Yuval Peres},
  pdfsubject={Invasion percolation and minimal spanning forests in six dimensions},
  pdfkeywords={minimal spanning forest, invasion percolation, spread-out percolation}}
\usepackage{mathrsfs}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Piv}{\operatorname{Piv}}

\allowdisplaybreaks[1]
\title{\bfseries Connectivity of the minimal spanning forest\\
in six-dimensional spread-out percolation}
\author{Tianyi Bai\textsuperscript{1} \and Yuval Peres\textsuperscript{2}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
 \begin{center}
 {\LARGE\@title\par}\vskip 1.2em
 {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}\vskip .8em
 \begin{minipage}{0.92\textwidth}\centering\footnotesize
 \textsuperscript{1}State Key Laboratory of Mathematical Sciences,
 Academy of Mathematics and Systems Science,\\
 Chinese Academy of Sciences, Beijing, China.
 \href{mailto:tianyi.bai73@amss.ac.cn}{\nolinkurl{tianyi.bai73@amss.ac.cn}}\\[3pt]
 \textsuperscript{2}Beijing Institute of Mathematical Sciences and
 Applications, Beijing, China.
 \href{mailto:yperes@gmail.com}{\nolinkurl{yperes@gmail.com}}
 \end{minipage}\par
 \end{center}\vskip .6em}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We prove that the free minimal spanning forest on the sufficiently
spread-out lattice of $\mathbb Z^6$ is almost surely a single tree.
We grow two invasions from neighbouring vertices in the same edge
environment and compare them when they have visited the same number
of vertices. By counting edges between large near-critical clusters,
we estimate the probability that both invasions enter a common cluster.
The proof uses the six-dimensional percolation estimates
of~\cite{HutchcroftZ6}. We also obtain two-sided estimates for the
supercritical percolation density near criticality.
\end{abstract}
\section{Introduction}\label{sec:intro}

Join two distinct vertices of $\ZZ^6$ if their sup distance is at
most $L$, and give the edges independent labels with a common
continuous distribution. The \emph{free minimal spanning forest}
consists of those edges that are not the heaviest edge of any
finite cycle.

\begin{theorem}[Connectivity of the free MSF in six dimensions]\label{thm:main}
For every sufficiently large fixed integer $L$, the free minimal
spanning forest on this graph is almost surely a single tree.

More precisely, start two invasions at $0$ and $e_1=(1,0,0,0,0,0)$
using the same labels. Each invasion repeatedly adds the least-labelled
edge from its visited set to an unvisited vertex. Let $M_n$ be the
event that the first $n$ vertices of one invasion and the first $n$
vertices of the other have a vertex in common. Set
$n_k=\lfloor 2^{4k}(k\log 2)^{-10/21}\rfloor$.
For every $d>0$ there exist integers $A\ge3$, $B\ge2$ and a
constant $c_d>0$ such that for all sufficiently large $k$,
\begin{equation}\label{eq:main-rate}
 \PP(M_{n_k}^c)\ge d
 \quad\Longrightarrow\quad
 \PP(M_{(A+B)n_k}\setminus M_{n_k})\ge\frac{c_d}{k}.
\end{equation}
\end{theorem}

To see why \eqref{eq:main-rate} suffices, suppose the two invasions
never meet with probability $d>0$. The hypothesis then holds at every
scale. Since $n_{k+1}/n_k\to16$, each possible first meeting time
belongs to only a bounded number of intervals $(n_k,(A+B)n_k]$.
The sum of the probabilities of first meeting in these intervals
is thus finite, contradicting the divergence of $\sum_k c_d/k$.
Every invasion edge minimizes the label across a finite cut and so
belongs to the forest. Meeting connects the two seeds. Translation
invariance, coordinate symmetry and countability give connectivity
simultaneously for all nearest-neighbour pairs.

\subsection{The model and further results}\label{subsec:main-results}

Write $G_6^\infty(L)=(\ZZ^6,E_L)$ for the graph in
Theorem~\ref{thm:main}, $\mathfrak F$ for its free minimal spanning
forest and $N(\mathfrak F)$ for the number of trees. Its edge set
and degree are
\[
  E_L := \big\{\{x, y\} \subset \ZZ^6 : 0 < \|x - y\|_\infty \le L\big\}, \qquad D_L := (2L + 1)^6 - 1.
\]
We write $\|x\|_\infty := \max_{1 \le j \le 6} |x_j|$ and $|x|_2 := (\sum_{j=1}^6 x_j^2)^{1/2}$ for the $\ell^\infty$ and Euclidean norms on $\RR^6$, and we denote closed $\ell^\infty$ balls by $B_r(x) := \{y \in \ZZ^6 : \|y - x\|_\infty \le r\}$ and $B_r := B_r(0)$. Assign independent exponential random variables $(\omega_e)_{e \in E_L}$ of rate $D_L^{-1}$ to the edges of $G_6^\infty(L)$:
\[
  \PP(\omega_e \le \beta) = \mathfrak{p}(\beta) := 1 - e^{-\beta / D_L}, \qquad \beta \ge 0.
\]
At intensity $\beta$, an edge is open if $\omega_e\le\beta$. The open
edges have the law $\PP_\beta$ of Bernoulli bond percolation with kernel
$J(x)=D_L^{-1}\1_{\{0<\|x\|_\infty\le L\}}$ as in~\cite{HutchcroftZ6}.
The order of the labels determines the forest and the invasions.
Their joint law is therefore the same for all i.i.d.\ atomless real labels.

Write $K_\beta(x)$ for the $\beta$-open cluster of $x\in\ZZ^6$.
Let $\chi(\beta)=\EE_\beta|K_\beta(0)|$ and
$\beta_c=\sup\{\beta\ge0:\chi(\beta)<\infty\}$. For $\beta<\beta_c$ put
\[
  \zeta(\beta) := \frac{\EE_\beta\big[|K_\beta(0)|^2\big]}{\chi(\beta)}, \qquad
  \xi(\beta)^2 := \frac{1}{\chi(\beta)}\,\EE_\beta\!\left[\sum_{x \in K_\beta(0)} |x|_2^2\right].
\]
We write $\theta(\beta)=\PP_\beta(|K_\beta(0)|=\infty)$ for the
percolation density, $\tau_\beta(x)=\PP_\beta(0\leftrightarrow_\beta x)$
for the two-point function and $\pi_\beta(r)=\PP_\beta(0\leftrightarrow_\beta
B_r^c)$ for the one-arm probability.

Invasion percolation (Prim's algorithm) starting from a vertex $x \in \ZZ^6$ constructs an increasing sequence of connected vertex sets $(V_x(j))_{j \ge 1}$ with $V_x(1) := \{x\}$ by adding at step $j \to j+1$ the unvisited endpoint of the unique edge $e_j$ minimizing $\omega_e$ among all edges with exactly one endpoint in $V_x(j)$; we write $\eta_{x,j} := \omega_{e_j}$ for the intensity label selected at step $j \to j+1$ and $\sigma_x(r) := \min\{j \ge 1 : V_x(j) \not\subset B_r(x)\}$ for the first exit time from $B_r(x)$. For the two adjacent roots $0$ and $e_1 := (1,0,0,0,0,0)$, we write $V_1(j) := V_0(j)$, $V_2(j) := V_{e_1}(j)$, $\eta_{1,j} := \eta_{0,j}$, $\eta_{2,j} := \eta_{e_1,j}$, and define the meeting events
\begin{equation}\label{eq:intro-meeting}
  M_j := \big\{V_1(j) \cap V_2(j) \neq \varnothing\big\} \quad (j \ge 1), \qquad
  D := \bigcap_{j \ge 1} M_j^c.
\end{equation}
Throughout the paper, for real $r \ge 3$ we set
\begin{equation}\label{eq:intro-scales}
  t_r := \log r, \qquad
  m_r := r^4 t_r^{-10/21}, \qquad
  h_r := m_r^{-1/2} = r^{-2} t_r^{5/21}, \qquad
  b_r := \beta_c - h_r.
\end{equation}

Thus $n_k=\lfloor m_{2^k}\rfloor$. We write $L_0$ for a lower
bound on the range, chosen large enough for Theorem~\ref{thm:main}
and the following three results. The first is the specialization
of~\cite[Theorem~1.4(a),(b) and Corollary~13.17]{HutchcroftZ6}
to the sup norm.

\begin{theorem}[Sharp critical one-arm asymptotics]\label{thm:one-arm}
Let $L \ge L_0$, let $c_G,c_V,c_S>0$ be the amplitudes of~\cite[Theorem~1.1]{HutchcroftZ6}, and let $\mathcal{I}$ be unit-mass integrated super-Brownian excursion in $\RR^6$ normalized as in~\cite[Theorem~1.2]{HutchcroftZ6}. Define the $\ell^\infty$-support radius $\mathcal{R} := \max\{\|z\|_\infty : z \in \supp(\mathcal{I})\}$. Then $0 < \EE[\mathcal{R}^2] < \infty$, and
\begin{equation}\label{eq:sharp-one-arm}
  \pi_{\beta_c}(r) \sim \sqrt{\frac{2}{\pi}}\,2^{11/21}\,\frac{c_S}{c_V}\,\EE[\mathcal{R}^2]\,r^{-2}(\log r)^{11/21}
  \qquad (r \to \infty).
\end{equation}
Moreover, along any sequence $\beta_n \le \beta_c$ in the subcritical window with $n(\beta_c - \beta_n)^2 c_G^2 / c_V \to w \in [0,\infty)$ and $r_n, \eta_n$ as in Theorem~\ref{thm:Z6-main}, for every $x > 0$,
\begin{equation}\label{eq:window-one-arm}
  \lim_{n \to \infty} \frac{\pi_{\beta_n}(x r_n)}{\eta_n}
  = \int_0^\infty \frac{e^{-w v / 2}}{\sqrt{2\pi}\,v^{3/2}}\,\PP\big(v^{1/4}\mathcal{R} > x\big)\,dv.
\end{equation}
\end{theorem}

\begin{theorem}[Supercritical percolation density]\label{thm:supercritical}
For every $L \ge L_0$, as $v \downarrow 0$,
\[
  \theta(\beta_c + v) \asymp v |\log v|^{2/7}.
\]
\end{theorem}

\begin{theorem}[Tightness of invasion height, radius, and terminal cluster]\label{thm:tightness}
For every $L \ge L_0$, consider Prim's invasion $(V_1(j))_{j \ge 1}$ from the origin, and define the maximal $b_r$-cluster volume encountered up to step $n$ by
\[
  U_{\max}(r, n) := \max\big\{|K_{b_r}(v)| : v \in V_1(n)\big\}.
\]
Then for every fixed $T > 0$ and $a > 0$,
\begin{align}
  \lim_{K \to \infty}\limsup_{r \to \infty}\PP\!\left(\sup_{j \ge \sigma_1(r)} \eta_{1,j} > \beta_c + K h_r\right) &= 0, \label{eq:tight-height-rad}\\
  \lim_{K \to \infty}\limsup_{r \to \infty}\PP\!\left(\sup_{j \ge \lfloor m_r \rfloor} \eta_{1,j} > \beta_c + K h_r\right) &= 0, \label{eq:tight-height-vol}\\
  \lim_{H \to \infty}\limsup_{r \to \infty}\PP\!\left(V_1(\lfloor T m_r \rfloor) \not\subset B_{H r}\right) &= 0, \label{eq:tight-rad-vol}\\
  \lim_{B \to \infty}\limsup_{r \to \infty}\PP\!\left(U_{\max}(r, \lfloor T m_r \rfloor) > B m_r\right) &= 0, \label{eq:tight-last-upper}\\
  \lim_{\delta \downarrow 0}\limsup_{r \to \infty}\PP\!\left(U_{\max}(r, \lfloor \delta m_r \rfloor) > a m_r\right) &= 0. \label{eq:tight-last-lower}
\end{align}
\end{theorem}

\subsection{History and related work}\label{subsec:history}

Newman and Stein~\cite{ns94,ns} related the number of components to
ground states of a highly disordered spin glass. Lyons, Peres and
Schramm~\cite[Question~6.8]{lps} asked for which dimensions the minimal
spanning forest on the nearest-neighbour lattice is a single tree.
In the plane, Alexander~\cite{Alexander1995} proved connectivity using
duality. Newman, Tassion and Wu~\cite{NewmanTassionWu2017} proved
connectivity on slabs of fixed thickness. On the cubic lattice, Bai
and Peres~\cite{bp3} obtained a polynomial bound on the probability
that two invasions remain disjoint until they leave a large box.
Theorem~\ref{thm:main} concerns the spread-out graph. The
nearest-neighbour problem in dimension six is a separate question.

Let $g(x)$ be the probability that the invasion from $0$ visits $x$.
The expected size of the intersection of two independent copies of
that invasion is $\sum_x g(x)^2$. This calculation led Newman and
Stein~\cite{ns} to suggest a critical dimension of eight. When the
invasions use the same labels, however, first contact depends on the
edges through which they enter new clusters. Jackson and Read~\cite{jr}
predicted a critical dimension of six. Bai, Gu and Peres~\cite{BaiGuPeres2026}
proved that for $d\ge7$ the nearest-neighbour forest has infinitely
many trees almost surely. In their setting $g(x)$ is of order
$|x|^{4-d}$ and the probability that $0$ and $x$ are in the same
tree is of order $|x|^{6-d}$ as $|x|\to\infty$. In particular, the
forest is disconnected in dimensions seven and eight even though
$\sum_x g(x)^2$ diverges.

A lower bound in~\cite[Section~9]{BaiGuPeres2026} comes from making
the two invasions enter a common critical cluster. In six dimensions
the power $6-d$ alone gives no information about the chance of
meeting. We work slightly below criticality, where the estimates
of the Z6 project~\cite{HutchcroftZ6} determine the logarithmic
corrections to the volume, length and contact scales. They allow
us to estimate the chance of a \emph{first} meeting in a specified
interval of volumes. In particular, we use the one-arm law
of~\cite[Theorem~1.4]{HutchcroftZ6} and the estimate
in~\cite[Proposition~13.8]{HutchcroftZ6} for clusters with
little mass near one of their vertices.

\subsection{Overview of the proof}\label{subsec:overview}

At intensity $b_r$ the correlation length is comparable to $r$ and
the relevant clusters have volume of order $m_r$. Write
\[
 q_r=\log r,\qquad \frac{r^6\pi_{\beta_c}(r)}{m_r}\asymp q_r.
\]
A box of radius $r$ contains order $q_r$ clusters on this volume scale.
If the next cluster of each invasion were chosen independently and
uniformly from a common list of $q_r$ clusters, the chance of agreement
would be $1/q_r$. In fact, contact counts can be very uneven and
both invasions depend on the same edge labels. We need two estimates
to justify this calculation.

Section~\ref{sec:one-arm} bounds the number of clusters that cross a
box yet have unusually small volume. In Section~\ref{sec:contacts-supercrit}
we compare the actual number of edges between clusters with a smoothed
overlap of their vertex measures. After a bounded number of transitions,
the resulting probability vectors are sufficiently spread out to access
many common clusters. The same estimates, used on a two-dimensional
grid of boxes, give Theorem~\ref{thm:supercritical}.

Section~\ref{sec:coarse-height} separates the clusters into two colours.
One colour provides paths to infinity while the edges between colours
remain available to the invasion. Section~\ref{sec:tightness} follows
the ancestors of an entered cluster to control the radius, height and
volume of the invasion at time $\lfloor m_r\rfloor$. Finally, in
Section~\ref{sec:proof-main} we protect the vertices already visited
by both invasions. We compare the cost of lowering labels to make the
invasions enter the same new cluster, using volume as the clock for
both processes. This gives \eqref{eq:main-rate}.

\begin{remark}[Scope of external inputs]\label{rem:Z6-scope}
The estimates in Section~\ref{subsec:Z6-inputs} suffice for all
our results. We shorten the proofs in Section~\ref{sec:one-arm}
and Lemma~\ref{lem:path-mass} by using the hitting theorem and
the estimates of~\cite[Section~13]{HutchcroftZ6}. The Lean
formalization~\cite{github} also gives proofs using only the
inputs in Section~\ref{subsec:Z6-inputs}. Constants may depend on $L$.
\end{remark}

\section{Preliminaries, notation, and external inputs}\label{sec:prelim}

We collect the formal definitions, scale conventions, external inputs from~\cite{HutchcroftZ6}, and general percolation tools used throughout the manuscript.

\subsection{Formal definitions and scale conventions}\label{subsec:defs}

\begin{definition}[Model, clusters, and Prim's invasion]\label{def:model}
Fix an integer $L \ge 1$. Let $G_6^\infty(L) := (\ZZ^6, E_L)$ with $E_L := \{\{x,y\} \subset \ZZ^6 : 0 < \|x - y\|_\infty \le L\}$ and degree $D_L := (2L+1)^6 - 1$. Let $(\omega_e)_{e \in E_L}$ be i.i.d.\ exponential random variables of rate $D_L^{-1}$, defined on a probability space $(\Omega, \mathcal{F}, \PP)$.
\begin{enumerate}[label=(\alph*)]
  \item For $\beta \ge 0$, an edge $e \in E_L$ is \emph{$\beta$-open} if $\omega_e \le \beta$ and \emph{$\beta$-closed} otherwise. The marginal probability of being $\beta$-open is $\mathfrak{p}(\beta) := 1 - e^{-\beta/D_L}$, and we write $\PP_\beta, \EE_\beta$ for the law and expectation of the $\beta$-open bond configuration.
  \item For any deterministic subgraph $G \subseteq G_6^\infty(L)$ and vertex $x \in V(G)$, let $K_\beta^G(x)$ denote the $\beta$-open connected component of $x$ in $G$, and write $\PP_\beta^G, \EE_\beta^G, \tau_\beta^G(x,y) := \PP_\beta^G(x \leftrightarrow_\beta y)$ for percolation restricted to $G$. When $G = G_6^\infty(L)$, we omit the superscript and write $K_\beta(x)$ and $\tau_\beta(x, y) = \tau_\beta(y - x)$. For a vertex set $U \subset \ZZ^6$, we write $G \setminus U$ for the induced subgraph on $V(G) \setminus U$ and superscript $U$ (such as $\PP_\beta^U, \EE_\beta^U, K_\beta^U(x)$) for percolation on $G_6^\infty(L) \setminus U$, matching~\cite{HutchcroftZ6}.
  \item For a root $x \in \ZZ^6$, \emph{Prim's invasion} $(V_x(j))_{j \ge 1}$ is defined inductively by $V_x(1) := \{x\}$ and, given $V_x(j)$, letting $e_j$ be the almost surely unique edge minimizing $\omega_e$ over the edge boundary $\partial_E V_x(j) := \{\{u,v\} \in E_L : u \in V_x(j),\, v \notin V_x(j)\}$, setting $\eta_{x,j} := \omega_{e_j}$ and $V_x(j+1) := V_x(j) \cup \{v_j\}$ where $v_j$ is the endpoint of $e_j$ outside $V_x(j)$. The \emph{parent-edge tree} of the invasion is the rooted tree on $\bigcup_{j \ge 1} V_x(j)$ with edge set $\{e_j : j \ge 1\}$, oriented away from the root $x$. The first exit time from $B_r(x)$ is $\sigma_x(r) := \min\{j \ge 1 : V_x(j) \not\subset B_r(x)\}$.
  \item For $i \in \{1, 2\}$, we set $(V_1(j), \eta_{1,j}, \sigma_1(r)) := (V_0(j), \eta_{0,j}, \sigma_0(r))$ and $(V_2(j), \eta_{2,j}, \sigma_2(r)) := (V_{e_1}(j), \eta_{e_1,j}, \sigma_{e_1}(r))$, so each exit time uses the ball centred at its own root. We define $M_j := \{V_1(j) \cap V_2(j) \neq \varnothing\}$ and $D := \bigcap_{j \ge 1} M_j^c$.
  \item The \emph{free minimal spanning forest} $\mathfrak{F}$ is the spanning subgraph of $G_6^\infty(L)$ consisting of all edges $e \in E_L$ that do not have the maximum label $\omega_e$ in any finite cycle of $G_6^\infty(L)$. Let $N(\mathfrak{F}) \in \NN \cup \{\infty\}$ be the number of connected components of $\mathfrak{F}$.
\end{enumerate}
\end{definition}

We will use the following \emph{cluster exhaustion property}. Fix
$\beta>0$. If the invasion visits a finite $\beta$-cluster $K$, it
visits all of $K$ consecutively. Indeed, all edges leaving a
$\beta$-cluster have label greater than $\beta$. Starting at the root
or just after entering a new cluster, every boundary edge of an
exhausted cluster has label greater than $\beta$. As long as a
nonempty proper subset of $K$ has been visited, some open edge
joins this subset to the rest of $K$. The next selected edge must
therefore continue in $K$. This also shows by induction that at most
one cluster can be partly visited at any time.

\begin{definition}[Six-dimensional characteristic scales and contact intensity]\label{def:scales}
For any real $r \ge e^e$, define the logarithmic and characteristic scales
\begin{align*}
  t_r &:= \log r, & u_r &:= \log t_r, & w_r &:= \log u_r, \\
  m_r &:= r^4 t_r^{-10/21}, & h_r &:= m_r^{-1/2} = r^{-2} t_r^{5/21}, & a_r &:= r^{-2} t_r^{11/21}, \\
  X_r &:= m_r a_r = r^2 t_r^{1/21}, & \tau_*(r) &:= X_r / r^6 = r^{-4} t_r^{1/21}, & H_r &:= a_r / h_r = t_r^{2/7},
\end{align*}
and the subcritical window intensity $b_r := \beta_c - h_r$. When $r$ is clear from context, we occasionally omit the subscript $r$ on $t, u, w, m, h, a, X, H, b$, while retaining the subscript whenever multiple scales interact. For any two disjoint vertex sets $A, B \subset \ZZ^6$, define the physical edge contact count and normalized contact rate by
\[
  M(A, B) := \#\big\{\{x, y\} \in E_L : x \in A,\, y \in B\big\}, \qquad
  W(A, B) := \frac{M(A, B)}{D_L}.
\]
We set $W(A,A)=0$ for a transition from a cluster to itself.
\end{definition}

Observe the exact algebraic relations satisfied by the scales of Definition~\ref{def:scales}:
\begin{equation}\label{eq:scale-identities}
  X_r h_r^2 = a_r, \qquad h_r X_r = H_r = t_r^{2/7}, \qquad \frac{a_r^2}{\tau_*(r)} = \frac{r^6 a_r}{m_r} = t_r.
\end{equation}
The quantity $q_r := t_r = r^6 a_r / m_r$ governs the multiplicity of macroscopic critical clusters in $B_r$.

\begin{table}[ht]
\centering
\caption{Summary of characteristic scales in $d = 6$ (with $r = 2^k$, $t_r = \log r \asymp k$) and their mean-field counterparts in $d = 7$.}
\label{tab:scales}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Six dimensions ($G_6^\infty(L)$) & Seven dimensions (mean field) \\
\midrule
Typical cluster volume $m_r$ & $r^4 t_r^{-10/21}$ & $r^4$ \\
Window intensity width $h_r = m_r^{-1/2}$ & $r^{-2} t_r^{5/21}$ & $r^{-2}$ \\
Critical one-arm scale $a_r$ & $r^{-2} t_r^{11/21}$ & $r^{-2}$ \\
Box susceptibility $X_r = m_r a_r$ & $r^2 t_r^{1/21}$ & $r^2$ \\
Two-point scale $\tau_*(r) = X_r / r^d$ & $r^{-4} t_r^{1/21}$ & $r^{-5}$ \\
Spanning cluster multiplicity $q_r = r^d a_r / m_r$ & $t_r \asymp k$ & $r = 2^k$ \\
Contact threshold per pair $(h_r q_r)^{-1}$ & $r^2 t_r^{-26/21}$ & $r$ \\
Single-scale meeting factor $\tau_*(r) / a_r^2 = q_r^{-1}$ & $t_r^{-1} \asymp k^{-1}$ (divergent) & $r^{-1} = 2^{-k}$ (summable) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{External inputs from Hutchcroft's six-dimensional theory}\label{subsec:Z6-inputs}

We use the notation of this paper for the following results
from~\cite{HutchcroftZ6}. The Fourier estimates use the same
normalization of the correlation length throughout.

\begin{theorem}[Main theorems of~\cite{HutchcroftZ6}]\label{thm:Z6-main}
There exists an integer $L_0 \ge 1$ such that for every fixed $L \ge L_0$, the critical intensity $\beta_c = \beta_c(L) \in (0, \infty)$ satisfies the following:
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Logarithmic corrections,~\cite[Theorem~1.1]{HutchcroftZ6}).} There exist constants $c_G, c_V, c_S > 0$ satisfying $C_4 c_V^2 / c_S^3 = 2/21$ with $C_4 := 9 / (2\pi^3)$ such that, writing $\varepsilon := \beta_c - \beta \downarrow 0$ and $\ell := \log \chi(\beta) \to \infty$,
  \begin{align*}
    \chi(\beta) &\sim \frac{|\log \varepsilon|^{2/7}}{c_G \varepsilon}, &
    \zeta(\beta) &\sim \frac{c_V}{c_G^2 \varepsilon^2}, &
    \xi(\beta) &\sim \sqrt{\frac{c_S}{c_G}}\,\varepsilon^{-1/2} |\log \varepsilon|^{5/42}, \\
    G(\beta) := \frac{\partial_\beta \chi}{\chi^2} &\sim c_G \ell^{-2/7}, &
    V(\beta) := \frac{\zeta}{\chi^2} &\sim c_V \ell^{-4/7}, &
    S(\beta) := \frac{\xi^2}{\chi} &\sim c_S \ell^{-1/21}.
  \end{align*}
  \item \emph{(Critical window and ISE limit,~\cite[Theorem~1.2]{HutchcroftZ6}).} Let $\mathcal{I}$ be unit-mass integrated super-Brownian excursion in $\RR^6$ in the tree-moment normalization of~\cite{HutchcroftZ6}
(equivalently, the mass measure of the continuum random tree coded by
twice a standard Brownian excursion, embedded by Brownian motion of
covariance $I_6/6$ per unit tree length), and let $D_a \mu$ denote the pushforward of a measure $\mu$ under $x \mapsto a x$. For integers $n \ge 2$, set
  \[
    r_n := \left(\frac{c_S}{\sqrt{c_V}}\right)^{1/2} n^{1/4} \left(\frac{1}{2}\log n\right)^{5/42}, \qquad
    \eta_n := \frac{(\frac{1}{2}\log n)^{2/7}}{\sqrt{c_V n}}, \qquad
    \mu_n := \frac{1}{n}\sum_{x \in K_{\beta_n}(0)} \delta_{x / r_n}.
  \]
  Whenever $\beta_n \le \beta_c$ satisfies $n(\beta_c - \beta_n)^2 c_G^2 / c_V \to w \in [0, \infty)$, one has for every $s > 0$, weakly as finite measures on the space of finite Borel measures on $\RR^6$,
  \[
    \eta_n^{-1}\,\PP_{\beta_n}\big(|K_{\beta_n}(0)| \ge s n,\; \mu_n \in \cdot\big)
    \;\Longrightarrow\;
    \int_s^\infty \frac{e^{-w u / 2}}{\sqrt{2\pi}\,u^{3/2}}\,\operatorname{Law}\big(u D_{u^{1/4}}\mathcal{I}\big)\,du.
  \]
  In particular, $\theta(\beta_c) = 0$ and $\PP_{\beta_c}(|K_{\beta_c}(0)| \ge n) \sim \sqrt{2 / (\pi c_V)}\,(\frac{1}{2}\log n)^{2/7} n^{-1/2}$.
  \item \emph{(Pointwise two-point function,~\cite[Theorem~1.3]{HutchcroftZ6}).} Define
  \[
    F(z) := \frac{27}{\pi^3}\int_0^\infty s^{-3} e^{-3/s - z^2 s}\,ds \quad (z \ge 0), \qquad F(0) = \frac{3}{\pi^3}.
  \]
  Then $\tau_{\beta_c}(x) \sim 3 \cdot 2^{1/21}(\pi^3 c_S)^{-1} |x|_2^{-4}(\log |x|_2)^{1/21}$ as $|x|_2 \to \infty$, and uniformly over $0 < \beta < \beta_c$,
  \[
    c_S |x|_2^4 (2 \log |x|_2)^{-1/21} \tau_\beta(x) = F\!\left(\frac{|x|_2}{\xi(\beta)}\right) + o(1) \qquad (|x|_2 \to \infty).
  \]
  Moreover, there exist constants $c, C > 0$ depending only on $L$ such that for all $|x|_2 \ge 2$ and $0 < \beta < \beta_c$,
  \begin{align*}
    c |x|_2^{-4}(\log |x|_2)^{1/21} &\le \tau_{\beta_c}(x) \le C |x|_2^{-4}(\log |x|_2)^{1/21}, \\
    \tau_\beta(x) &\le C |x|_2^{-4}(\log |x|_2)^{1/21}\left(1 + \frac{1}{\xi(\beta)}\right)^{-c |x|_2}.
  \end{align*}
\end{enumerate}
\end{theorem}

For $\beta \in (0, \beta_c)$, write $\ell := \log\chi(\beta)$, $g(\beta) := G(\beta)\chi(\beta)$, $\lambda(\beta) := C_4 V(\beta)^2 / S(\beta)^3 \sim 2 / (21\ell)$, and define the volume-biased expectation $\widehat{\EE}_\beta[f] := \chi(\beta)^{-1}\EE_\beta[|K_\beta(0)| f(K_\beta(0))]$ and the ordered merger-pair expectation
\[
  \EE_{\mathrm{p},\beta}[f] := \frac{1}{G(\beta)\chi(\beta)^2}\left\langle \sum_{A \neq B} |A|\,|B|\,W(A, B)\,f(A, B) \right\rangle_\beta,
\]
where $\langle \sum_{A \neq B} \Phi(A, B) \rangle_\beta$ denotes the translation-invariant sum per site over ordered pairs of distinct $\beta$-open clusters (equivalently $\EE_\beta[\sum_{B \neq K_\beta(0)} |K_\beta(0)|^{-1} \Phi(K_\beta(0), B)]$). For a nonempty finite vertex set $A \subset \ZZ^6$ and frequency $k \in [-\pi, \pi]^6$, define $Z_A := |A| / \zeta(\beta)$, $X_k(A) := |A|^{-1}\sum_{x \in A} e^{i k \cdot x}$, $Y(A, B) := W(A, B) / g(\beta)$, and the exterior-complement functionals
\begin{align*}
  D_1(A) &:= \frac{\EE_\beta^A\!\left[\sum_J W(A, J)\,|J|\right]}{g(\beta)\,|A|}, &
  D_2(A) &:= \frac{\EE_\beta^A\!\left[\sum_J W(A, J)\,|J|^2\right]}{g(\beta)\,\zeta(\beta)\,|A|}, \\
  F_A(k) &:= \frac{\EE_\beta^A\!\left[\sum_J W(A, J)\sum_{y \in J} e^{i k \cdot y}\right]}{g(\beta)\,|A|}, &
  R_A &:= \frac{\EE_\beta^A\!\left[\sum_J W(A, J)^2\,|J|\right]}{g(\beta)^2\,|A|},
\end{align*}
where $J$ ranges over the $\beta$-open clusters of $G_6^\infty(L) \setminus A$. Let $\psi(w) := (1 + |w|_2^2 / 12)^{-1}$ for $w \in \RR^6$. For an open cluster $K$ and $x, y \in K$, let $\Piv_\beta^G(x, y)$ denote the number of $\beta$-open edges in $G$ that are pivotal for the connection $\{x \leftrightarrow_\beta y\}$ in $G$, and set $a_\beta := D_L^{-1}(1 - \mathfrak{p}(\beta))/\mathfrak{p}(\beta) = D_L^{-1} / (e^{\beta / D_L} - 1)$.

\begin{proposition}[Quantitative subcritical estimates from~\cite{HutchcroftZ6}]\label{prop:Z6-internal}
Enlarge $L_0$ so that every $L\ge L_0$ is admissible in the sense
of~\cite[Theorem~10.5 and Definition~10.6]{HutchcroftZ6}.
There are absolute constants $\kappa\in(0,1/250)$ and $d_1>0$
such that for each $L\ge L_0$ the following estimates hold with
constants $C,c_1>0$ depending only on $L$. We take
$\beta\in[\beta_c/2,\beta_c)$ sufficiently close to $\beta_c$
and write $\ell=\log\chi(\beta)$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{(Pivotal exponential moments on arbitrary deleted graphs,~\cite[Lemma~3.8, (3.17), (3.19), and (3.20)]{HutchcroftZ6}).} For every finite vertex set $U \subset \ZZ^6$ (with $G = G_6^\infty(L) \setminus U$), every $x \in \ZZ^6 \setminus U$, and every integer $R \ge 2$,
  \begin{equation}\label{eq:Z6-317}
    \EE_\beta^U\!\left[\1_{\{|K_\beta^U(x)| \le R\}} \sum_{y \in K_\beta^U(x)} \exp\!\left(\frac{\beta a_\beta}{4\sqrt{R}}\,\Piv_\beta^U(x, y)\right)\right] \le 2 e\,\EE_\beta^U\big[|K_\beta^U(x)|\big] \le 2 e\,\chi(\beta).
  \end{equation}
  More generally, for every $\delta \in (0, 1/2]$ and integer $R \ge 1$,
  \begin{equation}\label{eq:Z6-320}
    \EE_\beta^U\!\left[\1_{\{|K_\beta^U(x)| \le R\}} \sum_{y \in K_\beta^U(x)} \exp\!\left(\frac{\beta a_\beta \sqrt{\delta}}{4}\,\Piv_\beta^U(x, y)\right)\right] \le 2 e^{2\delta R}\,\EE_\beta^U\big[|K_\beta^U(x)|\big].
  \end{equation}
  Furthermore, if for $x, y \in K_\beta^U(x)$ we let $N_{\le R}(x, y)$ denote the number of $\beta$-open pivotal edges $e$ for $\{x \leftrightarrow_\beta y\}$ in $G_6^\infty(L) \setminus U$ such that the component of $x$ after closing $e$ has cardinality at most $R$, then for all integers $n \ge 8$ and $R \ge 2$,
  \begin{equation}\label{eq:Z6-319}
    \EE_\beta^U\!\left[\sum_{y \in K_\beta^U(x)} \1_{\{N_{\le R}(x, y) \ge n\}}\right] \le C\,\chi(\beta)\left(\frac{\chi(\beta)}{n}\right)^2 \exp\!\left(-\frac{c_1 n}{\sqrt{R}}\right).
  \end{equation}
  \item \emph{(Switching identity for chains of clusters,~\cite[Lemma~2.8 and (3.13)--(3.14)]{HutchcroftZ6}).} Opening $n$ specified $\beta$-closed edges $e_1, \dots, e_n$ with $e_i$ joining $A_{i-1}$ to $A_i$ along a chain of $n+1$ distinct $\beta$-open clusters $A_0, \dots, A_n$ produces a single $\beta$-open cluster $K = \bigcup_{i=0}^n A_i$ in which $e_1, \dots, e_n$ are $\beta$-open pivotal edges for any connection between $x \in A_0$ and $y \in A_n$. For a specified chain, its probability before opening, multiplied by
$D_L^{-n}$, equals $a_\beta^n$ times the probability of its image.
Indeed, each switch has probability ratio
$(1-\mathfrak p(\beta))/\mathfrak p(\beta)$ from the open state back
to the closed state. Closing the specified edges recovers the chain.
  \item \emph{(Concentration of attachment rates and residuals,~\cite[Lemma~2.1, Propositions~5.18 and~5.21, Theorem~5.24, and Proposition~12.9(b)]{HutchcroftZ6}).} One has $D_1(A) \le G(\beta)^{-1}$ deterministically, $\widehat{\EE}_\beta[D_1] = 1$, $\widehat{\EE}_\beta[D_2] = 1 + O(\ell^{-1})$, and
  \begin{align}
    &\widehat{\EE}_\beta\big[(D_1-1)^2+
      (D_2-\widehat{\EE}_\beta[D_2])^2+R_A^2\big] \notag\\
    &\qquad+\sup_{k\in[-\pi,\pi]^6}\widehat{\EE}_\beta
      \big[|F_A(k)-r_k X_k(A)|^2\big]
       \le C\ell^{-1-\kappa}, \label{eq:Z6-conc}\\
    &\EE_{\mathrm{p},\beta}[Y^2]\le C\ell^{-1-1/250}.
       \label{eq:Z6-Y2}
  \end{align}
  where the Rayleigh quotient $r_k$, extended $2\pi$-periodically in each coordinate, satisfies $|r_k| \le G(\beta)^{-1}$ for all $k$ and $r_k = \psi(k\xi(\beta)) + O(\ell^{-1/4})$ uniformly on $|k|_2 \xi(\beta) \le \ell^{1/2000000}$.
  \item \emph{(Second-contact constant and marked Fourier profiles,~\cite[Theorem~6.30, Proposition~12.9(e), (12.14), and Lemma~12.12]{HutchcroftZ6}).} Writing $Q(k) := \widehat{\EE}_\beta[Z_A |X_k(A)|^2]$, one has
  \begin{align}
    P_2^*(\beta) := \left\langle \sum_{A \neq B} |A|\,|B|\,W(A, B)^2 \right\rangle_\beta
      &= G(\beta)^2 \chi(\beta)^3 \lambda(\beta)\,\big(1 + O(\ell^{-d_1})\big), \label{eq:Z6-P2}\\
    Q(k) &= \psi(k \xi(\beta))^2 + O(\ell^{-1/40}), \label{eq:Z6-Q}\\
    \EE_{\mathrm{p},\beta}\big[Z_A Z_B \overline{X_k(A)} X_k(B)\big]
      &= \psi(k \xi(\beta))^4 + O(\ell^{-1/700}), \label{eq:Z6-Ep}
  \end{align}
  uniformly for $|k|_2 \xi(\beta) \le \ell^{1/2000000}$, and the volume-marked kernel
  \[
    Q_0(z) := \frac{1}{\chi(\beta)\zeta(\beta)}\,\EE_\beta\big[|K_\beta(0)|\,\1_{\{z \in K_\beta(0)\}}\big]
  \]
  satisfies $\xi(\beta)^6 \sum_{z \in \ZZ^6} Q_0(z)^2 \le C$.
  \item \emph{(Logarithmic derivatives and higher normalized moments,~\cite[Corollary~2.3, Definition~2.10, Theorem~10.5, and Lemma~11.1]{HutchcroftZ6}).} With $\ell = \log\chi(\beta)$, one has $\partial_\ell \log G = O(\ell^{-1})$, $\partial_\ell \log V = O(\ell^{-1})$, and $\partial_\ell \log S = O(\ell^{-1})$. Moreover, for every fixed integer $j \ge 1$, $\limsup_{\beta \uparrow \beta_c} \widehat{\EE}_\beta[Z_A^j] < \infty$.
\end{enumerate}
\end{proposition}

\begin{remark}[Verification of~\eqref{eq:Z6-320} and~\eqref{eq:Z6-319}]\label{rem:Z6-320}
Inequality \eqref{eq:Z6-320} is obtained directly from Step~3 of the proof of~\cite[Lemma~3.8]{HutchcroftZ6}: retaining an arbitrary independent vertex-marking probability $\delta \in (0, 1/2]$ (instead of setting $\delta = 1/R$) gives
\[
  \EE_\beta^U\!\left[\sum_{y \in K_\beta^U(x)} (1 - \delta)^{|K_\beta^U(x)| - 1} a_\beta^j \binom{\Piv_\beta^U(x, y)}{j}\right]
  \le (\beta \sqrt{\delta})^{-j}\,\EE_\beta^U\big[|K_\beta^U(x)|\big] \qquad (j \ge 0).
\]
Multiplying by $(\beta \sqrt{\delta}/2)^j$, summing over $j \ge 0$, and using $1 + \beta a_\beta \sqrt{\delta}/2 \ge \exp(\beta a_\beta \sqrt{\delta}/4)$ (since $\beta a_\beta \le 1$ and $\delta \le 1/2$) together with $(1 - \delta)^{|K_\beta^U(x)| - 1} \ge (1 - \delta)^R \ge e^{-2\delta R}$ on $\{|K_\beta^U(x)| \le R\}$ yields \eqref{eq:Z6-320}. In \eqref{eq:Z6-319}, the set of edges $e$ counted by $N_{\le R}(x, y)$ forms an initial segment of the ordered pivotal edges from $x$ to $y$ (since the root-side component is nondecreasing along the pivotal chain); hence, on $\{N_{\le R}(x, y) \ge n\}$, the first $n$ consecutive pivotal edges $e_1, \dots, e_n$ enclose an intermediate connected component (obtained by closing both $e_1$ and $e_n$) contained in the root-side component of $e_n$ and therefore having cardinality at most $R$, to which~\cite[(3.19)]{HutchcroftZ6} applies.
\end{remark}

\subsection{General percolation tools}\label{subsec:tools}

We gather four reusable elementary lemmas that will be invoked across Sections~\ref{sec:one-arm}--\ref{sec:proof-main}.

\begin{lemma}[Subcritical tail sum and macroscopic multi-box clusters]\label{lem:basic-window}
Let $L \ge L_0$.
\begin{enumerate}[label=(\alph*)]
  \item For every fixed $B > 0$ and $\lambda_0 > 0$, there exist constants $C_{\lambda_0}, b_{\lambda_0} > 0$ such that for all sufficiently large $r$ and all $s \in [1, B t_r]$, setting $\delta := s^2 h_r$,
  \begin{equation}\label{eq:subcrit-scales}
    \xi(\beta_c - \delta) \asymp \frac{r}{s}, \qquad
    \chi(\beta_c - \delta) \asymp \frac{X_r}{s^2}, \qquad
    \zeta(\beta_c - \delta) \asymp \frac{m_r}{s^4},
  \end{equation}
  and
  \begin{equation}\label{eq:far-tau-sum}
    \sum_{\|x\|_\infty \ge \lambda_0 r} \tau_{\beta_c - \delta}(x) \le C_{\lambda_0} X_r e^{-b_{\lambda_0} s}.
  \end{equation}
  \item For any fixed $A \ge 0$ and any finite collection of nonempty bounded open sets $D_1, \dots, D_p \subset \RR^6$, there exist $\varepsilon_0, c_0 > 0$ such that for all sufficiently large $r$ and all $\beta \in [\beta_c - A h_r, \beta_c]$,
  \begin{equation}\label{eq:multi-box-lower}
    \PP_\beta\!\left(m_r \le |K_\beta(0)| < 2 m_r,\; |K_\beta(0) \cap r D_i| > \varepsilon_0 m_r \text{ for all } 1 \le i \le p\right) \ge c_0 a_r.
  \end{equation}
  In particular, $\pi_\beta(r) \gtrsim_A a_r$ uniformly on $\beta \in [\beta_c - A h_r, \beta_c]$.
  \item Let $Q \subset \ZZ^6$ be finite and let $(E_x)_{x \in Q}$ be increasing events such that each $E_x$ is determined by $K_\beta^G(x)$ in a subgraph $G \subseteq G_6^\infty(L)$ (with $\beta \le \beta_c$). Then $S := \sum_{x \in Q} \1_{E_x}$ satisfies
  \begin{equation}\label{eq:bk-var}
    \Var_\beta^G(S) \le \sum_{x, y \in Q} \tau_{\beta_c}(x, y).
  \end{equation}
  More generally, for increasing functions $0\le F_x(K_\beta^G(x))\le M$,
  the variance of their sum is at most $M^2$ times the same right-hand side.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), since $|\log \delta| \sim 2 t_r$ uniformly over $s \in [1, B t_r]$, Theorem~\ref{thm:Z6-main}(a) yields \eqref{eq:subcrit-scales}. Partitioning $\{x \in \ZZ^6 : \|x\|_\infty \ge \lambda_0 r\}$ into dyadic shells $2^j \lambda_0 r \le \|x\|_\infty < 2^{j+1} \lambda_0 r$ ($j \ge 0$) and applying the exponential bound of Theorem~\ref{thm:Z6-main}(c) gives
\[
  \sum_{\|x\|_\infty \ge \lambda_0 r} \tau_{\beta_c - \delta}(x)
  \le C_{\lambda_0} X_r \sum_{j = 0}^\infty 4^j (1 + j)^{1/21} e^{-c'_{\lambda_0} 2^j s}
  \le C'_{\lambda_0} X_r e^{-b_{\lambda_0} s}.
\]

For (b), take $n=\lfloor m_r\rfloor$. Then $r_n/r\to\lambda$
for some $\lambda>0$ and $\eta_n\asymp a_r$. Restrict the mixing
variable $u$ in Theorem~\ref{thm:Z6-main}(b) to a closed interval
inside $(1,2)$. Conditional on the continuum tree and $p$ sampled
leaves, the paths to those leaves have private terminal branches of
positive length almost surely. Conditional also on the increments off
these branches, their terminal increments are independent nondegenerate
Gaussians. Thus the sampled points, scaled by $\lambda u^{1/4}$,
have positive probability to fall in prescribed open balls inside
$D_1,\ldots,D_p$. In particular the scaled mass measure charges
every such ball with positive probability. Choose continuous functions
supported inside the $D_i$, between zero and one, positive on the
chosen balls. For some fixed $\varepsilon_0>0$ the limiting mixture
assigns positive measure to all the corresponding integrals exceeding
$2\varepsilon_0$. The density of the mixture on our interval has a
uniform positive lower bound for bounded $w$. Applying the open-set
lower bound along any subsequence on which the window parameter
converges proves \eqref{eq:multi-box-lower} uniformly. Choosing $D_1$
outside the closed unit cube gives the one-arm lower bound.

For (c), whenever $x, y \in Q$ lie in distinct clusters of $G$, the increasing events $E_x$ and $E_y$ occur disjointly on the edge sets of their respective clusters. By the van den Berg--Kesten (BK) inequality,
\[
  \PP_\beta^G(E_x \cap E_y)
  \le \PP_\beta^G(E_x \circ E_y) + \PP_\beta^G(x \leftrightarrow_\beta y \text{ in } G)
  \le \PP_\beta^G(E_x)\,\PP_\beta^G(E_y) + \tau_{\beta_c}(x, y).
\]
Summing over $x, y \in Q$ gives \eqref{eq:bk-var}. For bounded increasing functions apply the
covariance bound to $\{F_x>s\}$ and $\{F_y>t\}$ and integrate over
$(s,t)\in[0,M]^2$.
\end{proof}

\begin{lemma}[Exploration relative entropy and supercritical volume tail]\label{lem:entropy-tail}
Let $L \ge L_0$.
\begin{enumerate}[label=(\alph*)]
  \item Suppose a decision tree queries edges of a finite graph in a predictable order until an event $E$ is determined. Let $\PP, \mathbb{Q}$ be product Bernoulli measures whose edge probabilities lie in a compact subinterval of $(0, 1)$ and differ only on an edge set $J$, with $|\PP(\omega_e = 1) - \mathbb{Q}(\omega_e = 1)| \le \Delta$ for all $e \in J$. Letting $N_J$ be the number of distinct edges in $J$ queried, there exists a constant $C$ (depending only on the compact subinterval) such that
  \begin{equation}\label{eq:rel-ent}
    \PP(E) \le 2\mathbb{Q}(E) + C \Delta^2 \EE_{\PP}[N_J], \qquad
    \PP(E) \le 2\mathbb{Q}(E) + C \Delta^2 \EE_{\mathbb{Q}}[N_J].
  \end{equation}
  \item For every integer $j \ge 2$ and every $v \ge 0$ with $\beta_c + v \le 2\beta_c$,
  \begin{equation}\label{eq:supercrit-vol-tail}
    \PP_{\beta_c + v}\big(|K_{\beta_c + v}(0)| \ge j\big) \le C (1 + v^2 j)\,j^{-1/2} (\log j)^{2/7}.
  \end{equation}
  In particular, $\theta(\beta_c + v) \le C v |\log v|^{2/7}$ for all $v \in (0, 1/2]$, and for every fixed $A > 0$ and $|\beta - \beta_c| \le A h_r$, $\PP_\beta(|K_\beta(0)| \ge m_r) \asymp_A a_r$ and $\EE_\beta[|K_\beta(0)| \wedge m_r] \asymp_A X_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows from the chain rule for relative entropy\footnote{For this use of exploration entropy in the one-arm problem see~\cite{EngelenburgEtAl2025}.} applied to the revealed transcript $\mathcal{T}$:
\[
  D_{\mathrm{KL}}(\PP_{\mathcal{T}} \Vert \mathbb{Q}_{\mathcal{T}}) \le C \Delta^2 \EE_{\PP}[N_J].
\]
Put $p=\PP(E)$ and $q=\mathbb Q(E)$. The inequality
$p\le 2q+2(\sqrt p-\sqrt q)^2$ has the same left side in both
comparisons. The squared difference is bounded by the relative
entropy between the two Bernoulli laws in either order. By data
processing, the two orders give respectively the two bounds
in~\eqref{eq:rel-ent}.

For (b), explore $K(0)$ vertex-by-vertex until the cluster terminates or $j$ vertices are found, querying at most $D_L j$ edges. Under $\PP_{\beta_c}$, Theorem~\ref{thm:Z6-main}(b) gives $\EE_{\beta_c}[|K_{\beta_c}(0)| \wedge j] \le C \sqrt{j}\,(\log j)^{2/7}$. Applying the second inequality of \eqref{eq:rel-ent} with $\mathbb{Q} = \PP_{\beta_c}$, $\PP = \PP_{\beta_c + v}$, and $\Delta \le C v$ yields
\[
  \PP_{\beta_c + v}\big(|K_{\beta_c + v}(0)| \ge j\big)
  \le 2\PP_{\beta_c}\big(|K_{\beta_c}(0)| \ge j\big) + C v^2 \sqrt{j}\,(\log j)^{2/7}
  \le C' (1 + v^2 j)\,j^{-1/2} (\log j)^{2/7}.
\]
Minimizing over $j \asymp v^{-2}$ yields $\theta(\beta_c + v) \le C v |\log v|^{2/7}$. The remaining assertions follow from \eqref{eq:supercrit-vol-tail} and Lemma~\ref{lem:basic-window}(b).
\end{proof}

\begin{lemma}[Likelihood scores and natural-parameter Hölder interpolation]\label{lem:score-holder}
Fix a compact subinterval $[\beta_1, \beta_2] \subset (0, \infty)$ and a finite subgraph $G \subseteq G_6^\infty(L)$.
\begin{enumerate}[label=(\alph*)]
  \item Consider a predictable exploration of $G$ with a fixed rule independent of the intensity. Query each edge at most once. Let $N_J$ count the edges queried in an edge subset $J \subseteq E(G)$, and let $Y$ be a fixed bounded measurable function of the exploration transcript. Writing $\partial_J$ for the directional derivative increasing the intensity only on edges in $J$, let $S_J$ be the sum of the single-edge log-likelihood derivatives $\mathfrak{p}'(\beta)(\1_{\{\omega_e \le \beta\}} - \mathfrak{p}(\beta))/(\mathfrak{p}(\beta)(1 - \mathfrak{p}(\beta)))$ over all queried edges $e \in J$. Then
  \begin{equation}\label{eq:score-moments}
    \partial_J \EE_\beta^G[Y] = \EE_\beta^G[Y S_J], \qquad
    \EE_\beta^G[S_J^2] \le C \EE_\beta^G[N_J], \qquad
    \EE_\beta^G[S_J^4] \le C \EE_\beta^G[N_J^2].
  \end{equation}
  Moreover, if $0 \le Y \le |K_\beta^G(x)|$ and the exploration discovers only edges incident to $K_\beta^G(x)$, then $|\partial_\beta^2 \EE_\beta^G[Y]| \le C \EE_\beta^G[|K_\beta^G(x)|^2]$.
  \item Define the Bernoulli natural parameter $\phi(\beta) := \log(\mathfrak{p}(\beta)/(1 - \mathfrak{p}(\beta)))$. If $\beta, \beta_-, \beta_+ \in [\beta_1, \beta_2]$ satisfy $\phi(\beta) = (1 - \varepsilon)\phi(\beta_-) + \varepsilon\phi(\beta_+)$ with $\varepsilon \in (0, 1)$, and $Y \ge 0$ is a fixed function of an intensity-independent exploration querying at most $N_0$ edges, then
  \begin{equation}\label{eq:nat-holder}
    \EE_\beta^G[Y] \le \exp\!\Big(C N_0 \big(\varepsilon(1 - \varepsilon)(\beta_+ - \beta_-)^2\big)\Big)\,
      \EE_{\beta_-}^G[Y]^{1 - \varepsilon}\,\EE_{\beta_+}^G[Y]^{\varepsilon}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
In (a), differentiating the product probability of each finite transcript directly yields $\partial_J \EE_\beta^G[Y] = \EE_\beta^G[Y S_J]$. The martingale increments of $S_J$ have uniformly bounded conditional variance and fourth moment on $[\beta_1, \beta_2]$, so orthogonality and the Burkholder--Davis--Gundy inequality give $\EE_\beta^G[S_J^2] \le C \EE_\beta^G[N_J]$ and $\EE_\beta^G[S_J^4] \le C \EE_\beta^G[N_J^2]$. Differentiating a second time yields $\partial_\beta^2 \EE_\beta^G[Y] = \EE_\beta^G[Y (S^2 + S')]$ with $|S'| \le C N$. Cauchy--Schwarz bounds $\EE[|Y|S^2]$ by
$\EE[Y^2]^{1/2}\EE[S^4]^{1/2}$. Since $N\le D_L |K_\beta^G(x)|$,
we get $|\partial_\beta^2 \EE_\beta^G[Y]| \le C \EE_\beta^G[|K_\beta^G(x)|^2]$.

In (b), the log-partition function $\Lambda(\phi) := \log(1 + e^\phi)$ has bounded second derivative on compact intervals, so for every transcript $\omega_{\mathrm{obs}}$ of length $n \le N_0$,
\[
  \PP_\beta^G(\omega_{\mathrm{obs}})
  = \PP_{\beta_-}^G(\omega_{\mathrm{obs}})^{1 - \varepsilon}\,\PP_{\beta_+}^G(\omega_{\mathrm{obs}})^{\varepsilon}\,
    \exp\!\Big(n\big((1 - \varepsilon)\Lambda(\phi_-) + \varepsilon\Lambda(\phi_+) - \Lambda(\phi)\big)\Big)
\]
with exponent bounded above by $C N_0 \varepsilon(1 - \varepsilon)(\beta_+ - \beta_-)^2$. Applying Hölder's inequality yields \eqref{eq:nat-holder}.
\end{proof}

\begin{lemma}[One-sided exponential bounds for external cluster sums]\label{lem:exp-cluster-sums}
Let $G$ be a finite subgraph of $G_6^\infty(L)$, let $\beta \ge 0$, and let $\mathcal{C}(G)$ denote the set of $\beta$-open clusters of $G$.
\begin{enumerate}[label=(\alph*)]
  \item Suppose $z$ assigns to each vertex subset $J \subseteq V(G)$ a number $z(J) \ge 0$ with $z(\varnothing) = 0$ such that $z$ is nondecreasing under set inclusion and $Z(G) := \sum_{J \in \mathcal{C}(G)} z(J)$ is stochastically nondecreasing with respect to adding vertices or edges to $G$ (for instance, when $z$ is superadditive on disjoint unions). Then for every $\theta \ge 0$,
  \begin{equation}\label{eq:lower-exp-sum}
    \EE_\beta^G\big[e^{-\theta Z(G)}\big]
    \le \exp\!\left(-\theta\,\EE_\beta^G[Z(G)] + \frac{\theta^2}{2}\,\EE_\beta^G\!\left[\sum_{J \in \mathcal{C}(G)} z(J)^2\right]\right).
  \end{equation}
  \item Suppose $b_0 > 0$ and $y(J) \in [0, b_0]$ is nondecreasing under set inclusion and satisfies
  \[
    \sup_{H \subseteq G} \EE_\beta^H\!\left[\sum_{J \in \mathcal{C}(H)} y(J)\right] \le M_0.
  \]
  Then for every $\theta \ge 0$,
  \begin{equation}\label{eq:upper-exp-sum}
    \EE_\beta^G\!\left[\exp\!\left(\theta \sum_{J \in \mathcal{C}(G)} y(J)\right)\right]
    \le \exp\!\left(\frac{e^{\theta b_0} - 1}{b_0}\,M_0\right).
  \end{equation}
  (When $b_0 = 0$, $y \equiv 0$ and \eqref{eq:upper-exp-sum} holds trivially with right-hand side $1$.)
\end{enumerate}
The same assertions hold on $G_6^\infty(L)\setminus A$ for finite $A$
when the measurable weights vanish on clusters avoiding the finite
neighbourhood of $A$. In (a) assume the displayed moments are finite
and stochastic monotonicity holds also after deletion of an arbitrary
vertex set. In (b) the supremum includes every induced subgraph.
\end{lemma}

\begin{proof}
For (a), conditioning on the event $\{J \in \mathcal{C}(G)\}$ leaves the configuration on $G \setminus J$ distributed as $\PP_\beta^{G \setminus J}$. Since $Z(G \setminus J)$ is stochastically dominated by $Z(G)$, we have
\begin{align*}
 -\frac{d}{d\theta}\log\EE_\beta^G[e^{-\theta Z(G)}]
 &=\frac{\sum_J\PP_\beta^G(J\in\mathcal C(G))\,z(J)e^{-\theta z(J)}
             \,\EE_\beta^{G\setminus J}[e^{-\theta Z(G\setminus J)}]}
            {\EE_\beta^G[e^{-\theta Z(G)}]}\\
 &\ge\EE_\beta^G\left[\sum_{J\in\mathcal C(G)}
              z(J)e^{-\theta z(J)}\right].
\end{align*}
Using $e^{-x} \ge 1 - x$ and integrating from $0$ to $\theta$ yields \eqref{eq:lower-exp-sum}.

For (b), expanding $\prod_{J \in \mathcal{C}(G)} (1 + (e^{\theta y(J)} - 1))$ into sums over ordered tuples $(J_1, \dots, J_k)$ of distinct clusters and using $e^{\theta y} - 1 \le ((e^{\theta b_0} - 1)/b_0)\,y$ on $[0, b_0]$, conditioning sequentially on $J_1, \dots, J_k$ gives
\begin{align*}
  \EE_\beta^G\!\left[\exp\!\left(\theta \sum_{J \in \mathcal{C}(G)} y(J)\right)\right]
  &\le \sum_{k = 0}^\infty \frac{1}{k!}\left(\frac{e^{\theta b_0} - 1}{b_0}\right)^k
      \EE_\beta^G\!\left[\sum_{J_1, \dots, J_k \text{ distinct}} \prod_{i=1}^k y(J_i)\right] \\
  &\le \sum_{k = 0}^\infty \frac{1}{k!}\left(\frac{e^{\theta b_0} - 1}{b_0}\,M_0\right)^k,
\end{align*}
which proves \eqref{eq:upper-exp-sum}.

For the infinite graph, order the finite neighbourhood of $A$ and
count each contributing cluster at its first vertex in this order.
For each potential representative, explore its cluster alone, testing
whether that vertex is its representative. Conditional on this
exploration the edges with both endpoints in the complement retain
their product law. Indeed, for any fixed finite set of edges in the
complement the claim follows by deferred decisions at finite stages
and passage to the limit. These cylinder events determine the law,
even when the explored cluster is infinite. This gives the same
logarithmic derivative inequality by summing over representatives.
For the factorial moments in (b), repeat in the remaining graph.
There are only finitely many representatives, and the moment
assumptions justify differentiation in (a).
\end{proof}

\section{One-arm probabilities and crossing counts}\label{sec:one-arm}

\begin{proof}[Proof of Theorem~\ref{thm:one-arm}]
Take $A=\{z\in\RR^6:\|z\|_\infty\ge1\}$. This closed set is a
target in the sense of~\cite{HutchcroftZ6}, since $0\notin A$ and
$aA\subset\operatorname{int}A$ for $a>1$. The lattice cluster
leaves $B_r$ precisely when it hits $(\lfloor r\rfloor+1)A$.
For $r=xr_n$ we have $(\lfloor xr_n\rfloor+1)/r_n\to x$.
By~\cite[Theorem~1.4(a)]{HutchcroftZ6} we have
$\pi_{\beta_n}(xr_n)/\eta_n\to\Theta_w(xA)$. In the defining
integral, $\mathcal I$ charges $v^{-1/4}\operatorname{int}(xA)$
precisely when its support meets this open set, that is, when
$v^{1/4}\mathcal R>x$. This gives \eqref{eq:window-one-arm}.

The identity in~\cite[Corollary~13.17]{HutchcroftZ6} holds for
every norm and gives
\[
 0<\Theta_0(A)=\sqrt{2/\pi}\,\EE[\mathcal R^2]<\infty.
\]
This follows by integrating first over $v>\mathcal R^{-4}$,
with an empty range when $\mathcal R=0$. The bounds follow from~\cite[Theorem~1.4(a)]{HutchcroftZ6}.
Applying part~(b) of that theorem at $\lfloor r\rfloor+1\sim r$
gives \eqref{eq:sharp-one-arm}.
\end{proof}

We next count crossings after deterministic deletions. Write
$t_r=\log r$, $m_r=r^4t_r^{-10/21}$, $a_r=r^{-2}t_r^{11/21}$
and $X_r=m_ra_r$. The identity $r^6X_r/m_r^2=t_r$ determines the
order of the crossing count.

For any deterministic subgraph $G \subseteq G_6^\infty(L)$, vertex $z \in \ZZ^6$, radius $r \ge e^e$, and parameter $s \in (0, \infty]$, let $\mathcal{N}_G(z, r, s)$ denote the number of distinct open clusters $K$ of $G$ satisfying
\[
  |K| \le s m_r \qquad \text{and} \qquad \exists\, x, y \in K \cap B_{2r}(z) \text{ with } \|x - y\|_\infty \ge r.
\]
The first step bounds the distant mass of small clusters uniformly over all subgraphs $G$ and all $1 \le j \le m_r$.

\begin{lemma}[Distant mass of small clusters in arbitrary subgraphs]\label{lem:small-far-mass}
There exist constants $C, c_0 > 0$ such that for all sufficiently large $r$, all deterministic subgraphs $G \subseteq G_6^\infty(L)$, all $x \in V(G)$, all $\beta \in [0, \beta_c]$, and all integers $1 \le j \le m_r$,
\begin{equation}\label{eq:small-far-mass}
  \EE_\beta^G\!\left[\1_{\{|K_\beta^G(x)| \le j\}}\,|K_\beta^G(x) \setminus B_{r/2}(x)|\right]
  \le C X_r \exp\!\left(-c_0 \left(\frac{m_r}{j}\right)^{1/4}\right).
\end{equation}
\end{lemma}

\begin{proof}
Use the scales $\mathsf e(j)=j^{-1/2}\log(2j)^{2/7}$ and
$\mathsf f(j)=j^{1/4}\log(2j)^{5/42}$ of~\cite[Section~13]{HutchcroftZ6}.
For real $j\ge1$ and $a\ge0$ let $Y$ count the vertices of the
cluster of $x$ at Euclidean distance at least $a$ from $x$, setting
$Y=0$ if the cluster has more than $j$ vertices. By
\cite[Lemma~13.6]{HutchcroftZ6},
\[
 \EE_\beta^G Y\le Cj\mathsf e(j)e^{-ca/\mathsf f(j)}.
\]
The lemma is stated for induced subgraphs. For arbitrary deterministic
edge deletions, put $\beta_j^-=\beta_c(1-j^{-1/2}/4)$. If
$\beta\le\beta_j^-$, bound $Y$ by the unrestricted distant mass on
the full lattice at $\beta_j^-$ and use~\cite[Lemma~13.5]{HutchcroftZ6}.
Otherwise query retained edges from discovered to undiscovered
vertices until exhaustion or discovery of $\lfloor j\rfloor+1$
vertices. The transcript determines $Y$ and contains at most
$\lfloor j\rfloor$ open edges. For $\delta=\beta-\beta_j^-$ we have
$\delta\le\beta/2$ and $4j\delta^2/\beta^2\le4/9$. Thus
\cite[Lemma~13.3]{HutchcroftZ6} gives
\[
 \EE_\beta^G Y\le 2\big(\EE_{\beta_j^-}^G Y\,
                         \EE_{2\beta-\beta_j^-}^G Y\big)^{1/2}.
\]
Use the preceding case for the first factor and the full-lattice
capped mean in~\cite[Lemma~13.4]{HutchcroftZ6} for the second.
This proves the displayed estimate with a possibly smaller $c$.

Now take $a=r/2$. Euclidean distance dominates the sup distance,
and for $j\le m_r$ we have $j\mathsf e(j)\le C X_r$ and
$\mathsf f(j)\le Cr(j/m_r)^{1/4}$.
\end{proof}

The next estimate counts clusters even when some crossing points
have very little mass nearby.

\begin{proposition}[Thin clusters and crossing counts]\label{prop:thin-recursion}
Define the worst-case expected crossing count
\[
  N(r, s) := \sup_{G, z,\, 0 \le \beta \le \beta_c} \EE_\beta^G\big[\mathcal{N}_G(z, r, s)\big].
\]
\begin{enumerate}[label=(\alph*)]
  \item There exist constants $s_0, c_3, C > 0$ such that for all sufficiently large $r$ and all $s \in (0, s_0]$,
  \begin{equation}\label{eq:thin-count}
    N(r, s) \le C t_r \exp\big(-c_3 s^{-1/4}\big).
  \end{equation}
  \item Writing $d_\beta := \log(1 + \xi(\beta)^{-1})$ for $0<\beta < \beta_c$ and $d_{\beta_c} := 0$, there exist $c_4, C > 0$ such that for all $\beta \in [\beta_c / 2, \beta_c]$, all deterministic subgraphs $G \subseteq G_6^\infty(L)$, all $z \in \ZZ^6$, and all sufficiently large $r$,
  \begin{equation}\label{eq:unrestricted-crossing}
    \EE_\beta^G\big[\mathcal{N}_G(z, r, \infty)\big] \le C t_r \exp\big(-c_4 r d_\beta\big).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Fix $D,\lambda>0$ and put $\ell=\lambda r$, $n=s m_r$.
Let $N_{\rm loc}$ count clusters of Euclidean diameter greater
than $2\ell$ containing a vertex $v\in B_{Dr}(z)$ whose cluster
inside the closed Euclidean ball of radius $\ell$ about $v$ has at
most $n$ vertices. Uniformly for $0\le\beta\le\beta_c$ and
$0<s\le1$, we claim that
\begin{equation}\label{eq:local-count}
 \EE_\beta^G N_{\rm loc}\le C_{D,\lambda}\,t_r
                         \exp(-c_\lambda s^{-1/4}).
\end{equation}
For bounded $n$ the count vanishes for large $r$, since a path
from $v$ out of its ball has at least $\ell/(\sqrt6 L)$ vertices
inside. For larger $n$ we have $\mathsf f(n)\le Crs^{1/4}$, so
$\ell\ge c_\lambda\mathsf f(n)$. We can therefore apply
\cite[Proposition~13.8, (13.4)]{HutchcroftZ6} with
$W=B_{Dr}(z)\cap V(G)$. The $2\ell$-neighbourhood of $W$ contains
$O_{D,\lambda}(r^6)$ sites, giving the bound
\[
 C_{D,\lambda}r^6 \frac{\mathsf e(n)}n e^{-c\ell/\mathsf f(n)}
 \le C'_{D,\lambda}t_r s^{-3/2}e^{-c'_\lambda s^{-1/4}}.
\]
To justify arbitrary edge deletions here, the witness construction
of~\cite[Lemma~13.7]{HutchcroftZ6} works on any graph of edge lengths
at most $\sqrt6 L$. Each $F_u^{(i)}$ in that proof is exactly the
variable $Y$ above in a ball, with $j=16^{-8i}n$ and
$a=16^{-i}\ell/8$. Hence its expectation has the same uniform
bound. The witnesses for distinct clusters occupy disjoint vertex
sets, so the summation in~\cite[Proposition~13.8]{HutchcroftZ6}
is unchanged.
Absorbing $s^{-3/2}$ in the exponential proves
\eqref{eq:local-count}.

For (a) take $D=2$ and $\lambda=1/8$. Every crossing cluster
of size at most $n$ is counted by $N_{\rm loc}$. For (b) use the
same $D,\lambda$ and set $s=(1+r d_\beta)^{-4}$. A crossing
cluster missed by $N_{\rm loc}$ has more than $n$ vertices near
each of the two crossing points. Thus it contributes at least
$n^2$ ordered pairs in $B_{3r}(z)$ separated by at least $3r/4$
in the $\ell^\infty$ norm. By Theorem~\ref{thm:Z6-main}(c) the
expected number of such connected pairs is at most
$Cr^6 X_r e^{-c r d_\beta}$. Divide by $n^2$, absorb the factor
$(1+r d_\beta)^8$ into the exponential and add
\eqref{eq:local-count}.
\end{proof}

\begin{corollary}[Sharp one-arm bounds and subcritical exponential decay]\label{cor:one-arm-bounds}
There exist constants $C, c_6, s_0 > 0$ such that for all sufficiently large $r$, all $\beta \in [\beta_c / 2, \beta_c]$, and all $s \in (0, s_0]$,
\begin{equation}\label{eq:one-arm-exp}
  \pi_\beta(r) \le C a_r \exp\big(-c_6 r d_\beta\big), \qquad
  \PP_\beta\big(0 \leftrightarrow_\beta B_r^c,\; |K_\beta(0)| \le s m_r\big) \le C a_r s \exp\big(-c_3 s^{-1/4}\big).
\end{equation}
Moreover, for every $v \in [0, \beta_c / 2]$, $\pi_{\beta_c + v}(r) \le C (a_r + v^2 X_r)$, and for every fixed $A > 0$, $\pi_\beta(r) \asymp_A a_r$ uniformly on $|\beta - \beta_c| \le A h_r$.
\end{corollary}

\begin{proof}
Let $Q=B_{r/4}$. If a cluster starting from $x\in Q$ exits $B_r(x)$,
its first exit vertex lies in $B_{2r}$ for large $r$. Write
$M_K=|K\cap Q|$. By translation invariance and Cauchy--Schwarz,
\[
 |Q|\pi_\beta(r)\le\EE_\beta\sum_{K\ {\rm crossing}} M_K
 \le\left(\EE_\beta\mathcal N_{G_6^\infty(L)}(0,r,\infty)
                 \,\EE_\beta\sum_K M_K^2\right)^{1/2}.
\]
The second expectation is at most
$\sum_{x,y\in Q}\tau_{\beta_c}(x,y)\le Cr^6 X_r$.
For the event with a volume cut, use $M_K\le s m_r$ and
\eqref{eq:thin-count}. This proves \eqref{eq:one-arm-exp}, since
$t_r X_r/r^6=a_r^2$ and $t_r m_r/r^6=a_r$.

Exploring up to the first exit or exhaustion queries at most
$D_L|K(0)\cap B_r|$ edges. Under $\PP_{\beta_c}$ its expectation is
$O(X_r)$, so Lemma~\ref{lem:entropy-tail}(a) gives
$\pi_{\beta_c+v}(r)\le2\pi_{\beta_c}(r)+Cv^2X_r$.
Use $h_r^2X_r=a_r$ and Lemma~\ref{lem:basic-window}(b) for the
two-sided bound.
\end{proof}

The same argument controls the mass near the first exit point.
This is the estimate used in the independent proof of
Theorem~\ref{thm:one-arm} in~\cite{github}.

\begin{lemma}[Local mass near distant cluster points]\label{lem:visible-mass}
Fix $0 < d < D < \infty$ and $\varepsilon \in (0, d/4)$. Let $E_{r, \delta}$ be the event that there exists $y \in K_\beta(0)$ with $d r \le \|y\|_\infty \le D r$ and $|K_\beta(0) \cap B_{\varepsilon r}(y)| < \delta m_r$. Then for all sufficiently small $\delta > 0$, all sufficiently large $r$, and all $\beta \in [\beta_c / 2, \beta_c]$,
\begin{equation}\label{eq:visible-mass}
  \PP_\beta(E_{r, \delta}) \le C_{\varepsilon, d, D} a_r \exp\big(-c_{\varepsilon, d, D} \delta^{-1/4}\big).
\end{equation}
\end{lemma}

\begin{proof}
If $x\in B_r$ satisfies the translate of $E_{r,\delta}$, the
witness $y$ belongs to $B_{(D+1)r}$ and its cluster inside the
Euclidean ball of radius $\varepsilon r$ has fewer than $\delta m_r$
vertices. The full cluster has diameter at least $dr>2\varepsilon r$.
Apply \eqref{eq:local-count} with $D+1,\varepsilon,\delta$ in place
of $D,\lambda,s$, and use the Cauchy--Schwarz bound of
Corollary~\ref{cor:one-arm-bounds} with $Q=B_r$.
\end{proof}

\section{Physical contacts, mixing matrices, and supercritical density}\label{sec:contacts-supercrit}

In this section we establish the subcritical contact-matrix estimates at intensity $b_r = \beta_c - h_r$ (using Proposition~\ref{prop:Z6-internal}) and prove Theorem~\ref{thm:supercritical}. Recall from Definition~\ref{def:scales} and Section~\ref{subsec:Z6-inputs} that $t_r := \log r$, $u_r := \log t_r$, $m_r := r^4 t_r^{-10/21}$, $h_r := m_r^{-1/2}$, $b_r := \beta_c - h_r$, $W(A, B) := M(A, B) / D_L$, $\ell(\beta) := \log\chi(\beta)$, $g(\beta) := G(\beta)\chi(\beta)$, and $\lambda(\beta) := C_4 V(\beta)^2 / S(\beta)^3$, together with the volume-biased functionals $D_1(A), D_2(A), F_A(k), R_A$ and $\widehat{\EE}_\beta, \EE_{\mathrm{p},\beta}$. Throughout this section we set $q := t_r$, $j_r := (h_r q)^{-1} = r^2 t_r^{-26/21}$, and $g := G(b_r)\chi(b_r) \asymp h_r^{-1}$.

\subsection{\texorpdfstring{$L^2$}{L2} approximation of physical contacts by smoothed overlaps}\label{subsec:contact-L2}

Fix an even, nonnegative Schwartz probability density $\rho$ on $\RR^6$ with $\rho(0) > 0$ whose Fourier transform $\widehat{\rho}$ is smooth, supported in the unit Euclidean ball, and takes values in $[0, 1]$ (constructed by taking a smooth, even, nonnegative, nonzero function supported in the Euclidean ball of radius $1/2$, taking its inverse Fourier transform, squaring, and normalizing). To distinguish the spatial smoothing scale from $\ell(\beta) = \log\chi(\beta)$, we set
\[
  R := t_r^{1/4000000}, \qquad \ell_* := \frac{\xi(b_r)}{R}, \qquad \rho_{\ell_*}(z) := \ell_*^{-6}\rho\!\left(\frac{z}{\ell_*}\right) \quad (z \in \ZZ^6),
\]
and define the smoothed overlap of two finite sets $A, B \subset \ZZ^6$ by
\[
  D_{\ell_*}(A, B) := \sum_{x \in A}\sum_{y \in B} \rho_{\ell_*}(y - x).
\]

\begin{proposition}[$L^2$ comparison of physical and smoothed contacts]\label{prop:contact-L2}
Fix $0 < s_1 \le s_2 < \infty$ and let $b := \beta_c - s h_r$ with $s \in [s_1, s_2]$. There exist constants $\eta, C > 0$ (independent of $r$ and $s \in [s_1, s_2]$) such that
\begin{equation}\label{eq:contact-L2}
  \left\langle \sum_{A \neq B} |A|\,|B|\,\big(W(A, B) - G(b) D_{\ell_*}(A, B)\big)^2 \right\rangle_b
  \le C\,G(b)^2 \chi(b)^3 \lambda(b)\,t_r^{-\eta}.
\end{equation}
\end{proposition}

\begin{proof}
We follow the strategy of~\cite[Lemma~12.21]{HutchcroftZ6}, replacing the Gaussian kernel by the band-limited Schwartz kernel $\rho_{\ell_*}$. Set $R_b := \xi(b) / \ell_* = R\,\xi(b) / \xi(b_r)$. Since $s \in [s_1, s_2]$, Theorem~\ref{thm:Z6-main}(a) gives $\xi(b)/\xi(b_r) \sim s^{-1/2} \in [s_2^{-1/2}, s_1^{-1/2}]$, so $R_b \asymp_{s_1, s_2} R = t_r^{1/4000000}$ and the Fourier integrals are strictly supported inside the window $|k|_2 \xi(b) \le R_b \le \ell(b)^{1/2000000}$ where Proposition~\ref{prop:Z6-internal}(d) applies for all sufficiently large $r$.\footnote{By Poisson summation, the discrete Fourier transform of $\rho_{\ell_*}$ on $[-\pi, \pi]^6$ equals $\widehat{\rho}(\ell_* k)$ without aliasing for all sufficiently large $r$. The same calculation with $R_b = R$ also gives \eqref{eq:contact-L2} if $\ell_*$ is replaced by the current-intensity smoothing scale $\xi(b)/R$.}

Expand the square on the left-hand side of \eqref{eq:contact-L2} and divide by $G^2 \chi^3 \lambda$ (suppressing the argument $b$). By \eqref{eq:Z6-P2}, the first term equals $1 + O(t_r^{-d_1})$. For the cross term, using $\chi \lambda = C_4 \zeta^2 / \xi^6$, the change of variable $w := \xi(b) k$ (so $\ell_* k = w / R_b$), and Parseval's identity,
\begin{align*}
  &\frac{1}{G^2 \chi^3 \lambda}\left\langle \sum_{A \neq B} |A|\,|B|\,W(A, B)\,G D_{\ell_*}(A, B) \right\rangle_b \\
  &\qquad = \frac{1}{C_4}\int_{|w|_2 \le R_b} \widehat{\rho}\!\left(\frac{w}{R_b}\right) \EE_{\mathrm{p},b}\big[Z_A Z_B \overline{X_{w/\xi}(A)} X_{w/\xi}(B)\big]\,\frac{dw}{(2\pi)^6}.
\end{align*}
For the third term, expand $|A|\,|B|\,D_{\ell_*}(A, B)^2$ in real space into sums over triples of vertices $(x, x_1, x_2) \in A^3$ and $(y, y_1, y_2) \in B^3$ weighted by the nonnegative kernel $\rho_{\ell_*}(y_1 - x_1)\rho_{\ell_*}(y_2 - x_2)$. Since $A$ and $B$ are distinct clusters, the two internal three-point connection events occur disjointly; applying the BK inequality to pass to two independent copies and then applying Parseval's identity gives
\[
  \frac{1}{G^2 \chi^3 \lambda}\left\langle \sum_{A \neq B} |A|\,|B|\,\big(G D_{\ell_*}(A, B)\big)^2 \right\rangle_b
  \le \frac{1}{C_4}\int_{|w|_2 \le R_b} \left|\widehat{\rho}\!\left(\frac{w}{R_b}\right)\right|^2 Q\!\left(\frac{w}{\xi}\right)^2 \frac{dw}{(2\pi)^6}.
\]
Substituting \eqref{eq:Z6-Q} and \eqref{eq:Z6-Ep} into the cross and third terms incurs an error of at most $C R_b^6 t_r^{-1/700}$. Since $C_4 = \int_{\RR^6} \psi(w)^4 \,dw / (2\pi)^6$ (by~\cite[(2.17)]{HutchcroftZ6}), the main terms combine into
\begin{align*}
  &1 - \frac{2}{C_4}\int_{|w|_2 \le R_b} \widehat{\rho}\!\left(\frac{w}{R_b}\right)\psi(w)^4 \frac{dw}{(2\pi)^6}
     + \frac{1}{C_4}\int_{|w|_2 \le R_b} \left|\widehat{\rho}\!\left(\frac{w}{R_b}\right)\right|^2 \psi(w)^4 \frac{dw}{(2\pi)^6} \\
  &\qquad = \frac{1}{C_4}\int_{\RR^6} \left(1 - \widehat{\rho}\!\left(\frac{w}{R_b}\right)\right)^2 \psi(w)^4 \frac{dw}{(2\pi)^6}.
\end{align*}
Since $1 - \widehat{\rho}(v) = O(|v|_2^2)$ near $0$ and $\psi(w)^4 = O(|w|_2^{-8})$ as $|w|_2 \to \infty$, the last integral is $O(R_b^{-2}) = O_{s_1, s_2}(R^{-2})$. Choosing $\eta > 0$ strictly smaller than $\min(d_1, 1/700 - 6/4000000, 1/2000000)$ yields \eqref{eq:contact-L2}.
\end{proof}

\subsection{Uniform row lower bounds for all macroscopic clusters}\label{subsec:uniform-rows}

We next show that with probability $1 - O(t_r^{-\sigma})$, every $b_r$-cluster of volume at least $t_r^{-\gamma} m_r$ with a fixed fraction of its mass inside $B_{C_0 r}$ has total normalized contact rate at least $c_* |A|/m_r$ to macroscopic clusters in a fixed box, without requiring an upper cap on $|A|$.

\begin{proposition}[Simultaneous row lower bounds]\label{prop:uniform-rows}
Fix constants $C_0 > 0$ and $d_0 \in (0, 1]$, and let $b := b_r$. There exist absolute small constants $\gamma_0, \sigma_0 > 0$ such that for every fixed $\gamma \in (0, \gamma_0]$, there exist constants $\gamma' > \gamma$ and $c_*, d_*, B_*, C_* > 0$ for which the family
\[
  \mathcal{A}_0^+ := \big\{A : A \text{ is a } b\text{-cluster},\; |A| \ge t_r^{-\gamma} m_r,\; |A \cap B_{C_0 r}| \ge d_0 |A|\big\}
\]
satisfies, with $\PP_b$-probability at least $1 - O(t_r^{-\sigma_0})$, simultaneously for every $A \in \mathcal{A}_0^+$,
\begin{equation}\label{eq:uniform-rows}
  \sum_{\substack{J \neq A:\; |J| \le B_* m_r \\ |J \cap B_{C_* r}| \ge d_* m_r}} h_r W(A, J) \ge c_* \frac{|A|}{m_r}
  \qquad \text{and} \qquad
  \max_{\substack{J \neq A:\; |J| \ge d_* m_r}} h_r W(A, J) \le t_r^{-\gamma'}.
\end{equation}
The same conclusion holds (with $d_0$ omitted and $B_{C_0 r}$ replaced by any box $B_{C_0 r u_r}$ of radius $O(r u_r)$) when $\mathcal{A}_0^+$ is replaced by all $b$-clusters intersecting $B_{C_0 r u_r}$ of volume at least $t_r^{-\gamma} m_r$, requiring only $|J| \in [d_* m_r, B_* m_r]$ for the target clusters.
\end{proposition}

\begin{proof}
Recall from Section~\ref{subsec:Z6-inputs} the exterior functionals $D_1(A), D_2(A), F_A(k), R_A$ and the volume-biased law $\widehat{\PP}_b$. For any translation-invariant event $E$ of cluster shapes with $\widehat{\PP}_b(E) = p$, counting vertices in $B_{C_0 r}$ belonging to clusters $A \in \mathcal{A}_0^+$ with $A \in E$ (each such cluster has at least $d_0 |A| \ge d_0 t_r^{-\gamma} m_r$ vertices in $B_{C_0 r}$) yields
\begin{equation}\label{eq:shape-count}
  \EE_b\big[\#\{A \in \mathcal{A}_0^+ : A \in E\}\big]
  \le \frac{|B_{C_0 r}|}{d_0 (t_r^{-\gamma} m_r)^2}\,\EE_b\big[|K_b(0)|\,\1_{\{K_b(0) \in E\}}\big]
  \le C_{C_0, d_0}\,t_r^{1 + 2\gamma}\,p.
\end{equation}
First, fix a small constant $\omega > 0$ (chosen below). By Proposition~\ref{prop:Z6-internal}(e), $\widehat{\EE}_b[Z_A^j] \le C_j$ for every fixed integer $j \ge 1$; picking $j > (3 + 2\gamma)/\omega$ and applying Markov's inequality with \eqref{eq:shape-count} shows that with probability $1 - O(t_r^{-2})$, every $A \in \mathcal{A}_0^+$ satisfies $|A| \le t_r^\omega m_r$.

Next, fix a smooth compactly supported function $f : \RR^6 \to [0, 1]$ equal to $1$ on $[-(C_0 + 1), C_0 + 1]^6$ and supported in $[-C_*, C_*]^6$ (with $C_* > C_0 + 2$). For a finite set $A \subset \ZZ^6$ and $\beta \in (0, \beta_c)$, set
\[
  \Phi(A, \beta) := \EE_\beta^A\!\left[\sum_J W(A, J) \sum_{y \in J} f(y / r)\right].
\]
We claim that with probability $1 - O(t_r^{-\sigma_0})$, simultaneously for every $A \in \mathcal{A}_0^+$ with $|A| \le t_r^\omega m_r$,
\begin{equation}\label{eq:ext-deriv-lower}
  D_1(A) \le 2, \qquad D_2(A) \le 2, \qquad R_A \le t_r^{-\kappa / 4}, \qquad \partial_\beta \Phi(A, b) \ge c_1 g(b)^2 |A|.
\end{equation}
The first three inequalities in \eqref{eq:ext-deriv-lower} follow immediately from \eqref{eq:Z6-conc} and \eqref{eq:shape-count} provided $2\gamma < \kappa / 2$. To establish the derivative lower bound in \eqref{eq:ext-deriv-lower}, set $v := t_r^{-\omega}$ and $b_- := b - v / g(b)$. By Fourier inversion, \eqref{eq:Z6-conc}, and Proposition~\ref{prop:Z6-internal}(c), for each $\beta \in \{b_-, b\}$, letting $\mathcal{G}_{\xi(\beta)/r}$ be the probability law on $\RR^6$ with characteristic function $\psi(w \xi(\beta) / r)$, the translation-invariant shape error
\[
  \mathcal{E}_\beta(A) := \int_{\RR^6} |\widehat{f}(w)|\,\big|F_{A,\beta}(w/r) - r_{w/r, \beta} X_{w/r}(A)\big|\,\frac{dw}{(2\pi)^6}
\]
satisfies $\|\mathcal{E}_\beta\|_{L^2(\widehat{\PP}_\beta)} \le C t_r^{-(1 + \kappa)/2}$, and
\[
  \left|\frac{\Phi(A, \beta)}{g(\beta)|A|} - \frac{1}{|A|}\sum_{x \in A} (f * \mathcal{G}_{\xi(\beta)/r})(x / r)\right|
  \le \mathcal{E}_\beta(A) + C t_r^{-1/4}.
\]
To control $\mathcal{E}_{b_-}(A)$ under $\PP_b$ simultaneously over $|A| \le t_r^\omega m_r$, apply Lemma~\ref{lem:score-holder}(b) writing $\phi(b) = (1 - \varepsilon)\phi(b_-) + \varepsilon\phi(b_+)$ with $b_+ \in (b, \beta_c)$: exploring up to $\lfloor t_r^\omega m_r \rfloor + 1$ vertices incurs a factor $\exp(C t_r^\omega m_r (v / g(b))^2) = \exp(O(t_r^{-\omega})) = O(1)$, so choosing $\omega, \gamma, \varepsilon > 0$ small enough that $(1 - \varepsilon)(1 + \kappa - 4\omega) > 1 + 2\gamma$ and $2\omega < 1/4$, \eqref{eq:shape-count} yields $\max(\mathcal{E}_b(A), \mathcal{E}_{b_-}(A)) \le v^2$ for all $A \in \mathcal{A}_0^+$ simultaneously with probability $1 - O(t_r^{-\sigma_0})$.

Using Proposition~\ref{prop:Z6-internal}(e) ($\partial_\ell \log G = O(\ell^{-1})$, $\partial_\ell \log S = O(\ell^{-1})$, $d\ell/d\beta = g(\beta)$), we have $\partial_\beta[g(\beta)\psi(w\xi(\beta)/r)] = g(\beta)^2(\psi(w\xi(\beta)/r)^2 + O(t_r^{-1}))$ uniformly in $w$. Integrating from $b_-$ to $b$ and applying Fourier inversion shows that
\[
  \frac{\Phi(A, b) - \Phi(A, b_-)}{(b - b_-) g(b)^2 |A|}
  = \frac{1}{|A|}\sum_{x \in A} (f * \mathcal{G}_{\xi(b)/r} * \mathcal{G}_{\xi(b)/r})(x / r) + O(v) \ge 2 c_1 > 0,
\]
since $\mathcal G_{\xi(b)/r}$ has strictly positive density and
$|A\cap B_{C_0r}|\ge d_0|A|$. For the second derivative, first
explore each exterior cluster in increasing finite boxes. The number
of fresh queries is at most $D_L$ times its size. Coupling all
intensities in $[b_-,b]$ to the configuration at $b$ dominates
the sizes by $|K_b^A(x)|$. All its fixed moments are finite by
Proposition~\ref{prop:Z6-internal}(e). The scores and their derivatives
are bounded by a constant times the number of queries. Thus the
expectations and the two differentiated expressions converge uniformly
on this interval, since they stabilize when the box contains the
cluster at $b$ and its neighbours. Lemma~\ref{lem:score-holder}(a),
summed with the contact weights, now gives
\[
  \sup_{\beta \in [b_-, b]} |\partial_\beta^2 \Phi(A, \beta)|
  \le C \EE_b^A\!\left[\sum_J W(A, J)\,|J|^2\right]
  = C g(b)\zeta(b)|A| D_2(A) \le C' g(b)^3 |A|.
\]
By Taylor's theorem, the difference between the difference quotient and $\partial_\beta \Phi(A, b)$ is at most $O(v g(b)^2 |A|)$, proving \eqref{eq:ext-deriv-lower}.

Now fix a deterministic set $A \in \mathcal{A}_0^+$ satisfying \eqref{eq:ext-deriv-lower}. Let $\mathcal{E}$ denote the unnormalized integral over exterior neighbors $x$ of $A$ weighted by the boundary edge count $M(A, \{x\})/D_L$ times $\EE_b^A$. Writing $U := |K_b^A(x)|$, $Y_f := \sum_{y \in K_b^A(x)} f(y/r)$, and $S_x$ for the exploration score of Lemma~\ref{lem:score-holder}(a) on $G_6^\infty(L) \setminus A$, \eqref{eq:score-moments} and \eqref{eq:ext-deriv-lower} give
\[
  \mathcal{E}[U] + \mathcal{E}[S_x^2] \le C g|A|, \qquad
  \mathcal{E}[U^2] + \mathcal{E}[S_x^4] \le C g m_r |A|, \qquad
  \mathcal{E}[Y_f S_x] = \partial_\beta \Phi(A, b) \ge c_1 g^2 |A|.
\]
On $\{U < d_1 m_r\}$, Cauchy--Schwarz and $Y_f^2 \le d_1 m_r U$ yield $|\mathcal{E}[Y_f S_x \1_{\{U < d_1 m_r\}}]| \le C \sqrt{d_1}\,g^2 |A|$. On $\{U > B_* m_r\}$, Hölder's inequality with exponents $(2, 4, 4)$ and $\mathcal{E}[\1_{\{U > B_* m_r\}}] \le \mathcal{E}[U^2]/(B_* m_r)^2$ yield $|\mathcal{E}[Y_f S_x \1_{\{U > B_* m_r\}}]| \le C B_*^{-1/2} g^2 |A|$. Choosing $d_1 > 0$ small and a first fixed upper cutoff $B_*$ large leaves at least $\frac{1}{2} c_1 g^2 |A|$ on the middle window $I := \{d_1 m_r \le U \le B_* m_r\}$. Hence
\[
  \left(\frac{c_1}{2} g^2 |A|\right)^2
  \le \mathcal{E}[Y_f^2 \1_I]\,\mathcal{E}[S_x^2]
  \le B_* m_r\,\mathcal{E}[Y_f \1_I] \cdot C g |A|,
\]
so $\mathcal{E}[Y_f \1_I] \ge c_2 g |A|$. Since the contribution to $\mathcal{E}[Y_f \1_I]$ from clusters with $|J \cap B_{C_* r}| < d_* m_r$ is at most $(d_* / d_1) \mathcal{E}[U] \le C (d_* / d_1) g |A|$, choosing $d_* \in (0, d_1)$ sufficiently small gives
\[
  \EE_b^A\!\left[\sum_{J \in \mathcal{I}_{\mathrm{good}}} W(A, J)\,\min(f_J, B_* m_r)\right] \ge \frac{c_2}{2}\,g |A|,
\]
where $f_J := \sum_{y \in J} f(y/r)$ and $\mathcal{I}_{\mathrm{good}} := \{J : d_1 m_r \le |J| \le B_* m_r,\; |J \cap B_{C_* r}| \ge d_* m_r\}$.
Fix the resulting $c_2$ and $d_*$. We may now increase $B_*$ while
keeping this lower bound, by retaining the original middle window
in the expectation.

To pass from the conditional expectation to the realized configuration on $G_6^\infty(L) \setminus A$, set
\[
  z(J) := \frac{W(A, J)}{g |A|}\,\min(f_J, B_* m_r)\,\1_{\{|J| \ge d_1 m_r,\; |J \cap B_{C_* r}| \ge d_* m_r\}}.
\]
Since $W(A, \cdot)$ is additive on disjoint unions and the remaining factors are nondecreasing, $Z := \sum_J z(J)$ satisfies the hypotheses of Lemma~\ref{lem:exp-cluster-sums}(a), with $\EE_b^A[Z] \ge c_2 / 2$ and
\[
  \EE_b^A\!\left[\sum_J z(J)^2\right]
  \le \frac{B_* m_r}{|A|}\,R_A \le C t_r^{\gamma - \kappa / 4}.
\]
Applying \eqref{eq:lower-exp-sum} with $\theta = c_3 t_r^{\kappa / 4 - \gamma}$ gives $\PP_b^A(Z < c_2 / 4) \le \exp(-c_4 t_r^{\kappa / 4 - \gamma})$. To remove clusters with $|J| > B_* m_r$ from $Z$, define $y(J) := \min(t_r^{-\rho}, z(J)\1_{\{|J| > B_* m_r\}})$ with $\rho > 0$ small. In every deleted subgraph $H \subseteq G_6^\infty(L) \setminus A$, the untruncated expectation of $\sum_J z(J)\1_{\{|J| > B_* m_r\}}$ is at most $\EE_b^A[\sum_J W(A, J) |J|^2 / (g |A| B_* m_r)] \le 2\zeta(b)/(B_* m_r) \le c_2 / 16$ (for $B_*$ enlarged). Applying Lemma~\ref{lem:exp-cluster-sums}(b) with $\theta = t_r^\rho$ gives $\PP_b^A(\sum_J y(J) > c_2 / 8) \le \exp(-c_5 t_r^\rho)$.

Finally, we check unconditionally that the truncation at $t_r^{-\rho}$ is inactive with high probability. By \eqref{eq:Z6-Y2}, summing over $A \in \mathcal{A}_0^+$ anchored in $B_{C_0 r}$ gives
\[
  \EE_b\!\left[\sum_{A \in \mathcal{A}_0^+,\, J \neq A,\, |J| \ge d_* m_r} (h_r W(A, J))^3\right]
  \le C \frac{r^6 t_r^\gamma}{m_r^2}\,h_r^3\,G(b)\chi(b)^2 g(b)^2\,t_r^{-1 - 1/250}
  \le C' t_r^{\gamma - 1/250}.
\]
Choosing $\gamma' > \rho + \gamma$ with $3\gamma' + \gamma < 1/250$ and $\gamma < \kappa / 8$, Markov's inequality yields the second inequality of \eqref{eq:uniform-rows} with probability $1 - O(t_r^{-\sigma_0})$, which in turn ensures $z(J) \le C t_r^{\gamma - \gamma'} < t_r^{-\rho}$ on all clusters with $|J| \ge d_* m_r$. For each possible
set $A$, multiply its conditional failure bound by the probability
that $A$ is a cluster and sum over the admissible shapes and positions.
The expected number of terms is bounded by~\eqref{eq:shape-count}
with $p=1$. The exponential errors therefore remain negligible.
On the complementary event the contribution above $B_*m_r$ is at most
$c_2/8$, so the remaining terms in $Z$ sum to at least $c_2/8$.
Since $h_rg\asymp1$ and $f_J\le B_*m_r$ there, this proves the first
bound in~\eqref{eq:uniform-rows}.

For the larger box, first confine all clusters meeting $B_{C_0ru_r}$
to $B_{(C_0+C)ru_r}$. Failure gives a crossing counted by
Proposition~\ref{prop:thin-recursion}(b) at a fixed multiple of $Cru_r$,
using a bounded cover and stopping the path before it exits the
corresponding doubled box. Since $d_b\asymp r^{-1}$, taking $C$
large gives failure $O(t_r^{-M})$ for any prescribed $M$. Count
\emph{all} vertices of each such cluster in the enlarged box.
This costs a factor $O(u_r^6)$ in the shape and pair estimates.
Use $f\equiv1$ in the derivative argument, so only the zero frequency
is needed. The extra logarithmic factors are absorbed by decreasing
$\sigma_0$.
\end{proof}

\subsection{Finite-step mixing and common truncated intermediaries}\label{subsec:mixing}

Iterating Proposition~\ref{prop:uniform-rows} produces a fixed finite sequence of cluster families $\mathcal{A}_0, \mathcal{A}_1, \dots, \mathcal{A}_{k_{\mathrm{mix}}}$ at intensity $b = b_r$, where $\mathcal{A}_0$ consists of $b$-clusters satisfying $|A| \ge t_r^{-\gamma} m_r$ and $|A \cap B_{C_0 r}| \ge d_0 |A|$ (with optional upper cap $|A| \le B_0 m_r$), and each positive layer $\mathcal{A}_i$ ($1 \le i \le k_{\mathrm{mix}}$) is the output target family $\{J : |J| \le B_i m_r,\; |J \cap B_{C_i r}| \ge d_i m_r\}$ of Proposition~\ref{prop:uniform-rows} applied to $\mathcal{A}_{i-1}$. Embed all positive layers into a single macroscopic family
\[
  \mathcal{T} := \big\{J : |J| \le B_{\mathcal{T}} m_r,\; |J \cap B_{C_{\mathcal{T}} r}| \ge d_{\mathcal{T}} m_r\big\}.
\]
For $0 \le i < k_{\mathrm{mix}}$, define the row-normalized physical transition matrix $P_i$ from $\mathcal{A}_i$ to $\mathcal{A}_{i+1}$ by
\[
  (P_i)_{A, B} := \frac{\1_{\{A \neq B\}} h_r W(A, B)}{s_i(A)}, \qquad
  s_i(A) := \sum_{B' \in \mathcal{A}_{i+1},\, B' \neq A} h_r W(A, B'),
\]
and define the smoothed comparison matrix $F_i$ using the \emph{same} row denominators $s_i(A)$ (retaining the diagonal term):
\[
  (F_i)_{A, B} := \frac{h_r G(b_r) D_{\ell_*}(A, B)}{s_i(A)}.
\]

\begin{proposition}[Finite-step matrix mixing and common intermediaries]\label{prop:mixing}
Fix the layer geometry parameters and let $\gamma \in (0, \gamma_0]$ be sufficiently small (chosen relative to $\eta$ from Proposition~\ref{prop:contact-L2} and $\kappa$ from Proposition~\ref{prop:Z6-internal}).
\begin{enumerate}[label=(\alph*)]
  \item There exist a fixed integer $k_{\mathrm{mix}} \ge 5$, constants $e, C_{\mathrm{mix}}, \sigma > 0$, and an event $\mathcal{B}_{\mathrm{mix}}$ depending only on the $b_r$-open configuration with $\PP_{b_r}(\mathcal{B}_{\mathrm{mix}}^c) = O(t_r^{-\sigma})$ on which \eqref{eq:uniform-rows} holds for every layer, $|\mathcal{T}| \le C_{\mathrm{mix}} q$,
  \begin{equation}\label{eq:matrix-ops}
    \|P_i - F_i\|_{2 \to 2} \le t_r^{-e} \quad (0 \le i < k_{\mathrm{mix}}), \qquad
    \|P_i\|_{2 \to 2} + \|F_i\|_{2 \to 2} \le C_{\mathrm{mix}} \quad (1 \le i < k_{\mathrm{mix}}),
  \end{equation}
  and every initial row $A \in \mathcal{A}_0$ satisfies the $\ell^2$-dispersion bound
  \begin{equation}\label{eq:l2-dispersion}
    \max_{A \in \mathcal{A}_0} \big\|(P_0 P_1 \cdots P_{k_{\mathrm{mix}} - 1})(A, \cdot)\big\|_2 \le \frac{C_{\mathrm{mix}}}{\sqrt{q}}.
  \end{equation}
  \item There exist constants $B', C', d' > 0$ (with $C' > C_{\mathcal{T}} + 1$), $c_{\mathrm{int}}, C_{\mathrm{int}} > 0$, and $\sigma' > 0$ such that, defining the intermediary family
  \[
    \mathcal{K} := \big\{K : |K| \le B' m_r,\; |K \cap B_{C' r}| \ge d' m_r\big\}
  \]
  and $w_{A, K} := \1_{\{A \neq K\}} q h_r W(A, K)$, with $\PP_{b_r}$-probability at least $1 - O(t_r^{-\sigma'})$ we have $|\mathcal{K}| \le C_{\mathrm{int}} q$ and simultaneously for all pairs of probability vectors $x, y$ on $\mathcal{T}$ with $\|x\|_2, \|y\|_2 \le C_{\mathrm{mix}} / \sqrt{q}$,
  \begin{equation}\label{eq:common-intermediary}
    \frac{1}{q}\sum_{K \in \mathcal{K}} \left(\sum_{A \in \mathcal{T}} x_A \min(1, w_{A, K})\right)\left(\sum_{B \in \mathcal{T}} y_B \min(1, w_{B, K})\right) \ge c_{\mathrm{int}}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Write $t=t_r$, $u=u_r$, $q=t$, $m=m_r$ and $b=b_r$. Matrix
norms on cluster families use counting measure. The lower bound
on $s_i(A)$ is $c|A|/m$ by Proposition~\ref{prop:uniform-rows}.
We choose the number of layers at the end of (a). The exponents in
the row and contact bounds are independent of the fixed box and size
constants at those layers.

\emph{Proof of (a).}
For each layer a fixed fraction of $A$ lies in its defining box,
and $|B|\ge d_{\mathcal T}m$ on the target layer. To apply
Proposition~\ref{prop:contact-L2}, give each vertex of $A$ in this
box an equal share of its row. Relative to the per-site sum weighted
by $|A|\,|B|$, this costs at most
$C r^6h_r^2t^{3\gamma}/m^2$, including the squared denominator.
Since $r^6h_r^2G(b)^2\chi(b)^3\lambda(b)/m^2\asymp1$, we obtain
\[
  \EE_{b_r}\!\left[\sum_{A \in \mathcal{A}_i,\, B \in \mathcal{A}_{i+1},\, A \neq B} \big((P_i)_{A, B} - (F_i)_{A, B}\big)^2 \1_{\{\eqref{eq:uniform-rows}\}}\right]
  \le C t_r^{3\gamma - \eta}.
\]
A cluster contributing a diagonal entry belongs to the target layer,
so $(F_i)_{A,A}\le CR^6/q$. Also $|\mathcal T|\le Cq$ except with
probability $O(q^{-1})$. Indeed, count vertices in the defining box
whose cluster has size at least $d_{\mathcal T}m$. Their expected
number is $O(qm)$ by the critical tail, and the variance is at most
$Cr^6 X_r=Cqm^2$ by Lemma~\ref{lem:basic-window}(c) and the
critical two-point bound. Divide by $d_{\mathcal T}m$. The total
squared diagonal contribution is therefore $O(R^{12}/q)$. Taking
$3\gamma<\eta/2$ and $e=\min(\eta/10,1/10)$ and using Markov's
inequality gives the asserted error norm outside an event of
probability $O(t^{-\sigma})$.

For the smoothed operator $F_i$, define the rescaled measure $\mu_A := m_r^{-1} \sum_{x \in A} \delta_{x/r}$ and normalized measure $\nu_A := \mu_A / \mu_A(1)$. By Proposition~\ref{prop:thin-recursion}(b), with probability $1 - O(t_r^{-\sigma})$ every cluster in $\mathcal{A}_0 \cup \mathcal{T}$ is contained in $B_{C_g r u_r}$ for a fixed large $C_g$. Partitioning $B_{C_1 r u_r} / r$ into half-open grid cubes of side $\Delta\asymp R^{-1}$ centred at $z$, write $\mu_A(z),\nu_A(z)$
for their cell masses. Denote by $Q_z$ the corresponding set of lattice
vertices. Schwartz decay of $\rho$ yields
\begin{equation}\label{eq:F-grid}
  (F_i)_{A, B} \le \frac{C}{q} \sum_{z, w} \nu_A(z)\,k_\Delta(z - w)\,\mu_B(w), \qquad
  k_\Delta(x) := \Delta^{-6}(1 + |x|_2 / \Delta)^{-24}.
\end{equation}
We claim that, outside an event of probability
$O(u^{72}\Delta^{-36}/q)=O(t^{-\sigma})$, simultaneously for the
grid cells in this box,
\begin{equation}\label{eq:T-grid-moments}
  \frac{1}{q}\sum_{A \in \mathcal{T}} \mu_A(z) \le C \Delta^6, \qquad
  \frac{1}{q}\sum_{A \in \mathcal{T}} \mu_A(z)\mu_A(w) \le C \Delta^{12} b_\Delta(z - w),
\end{equation}
where
\[
 b_\Delta(x)=(|x|_2+\Delta)^{-4}e^{-c|x|_2}
                +u^{-30}\1_{\{|x|_2\le C u\}} .
\]
To prove the claim, put $K(a)=K_b(a)$. The two left sides of
\eqref{eq:T-grid-moments} are bounded respectively by
\[
 \frac1{qm}\sum_{a\in Q_z}\1_{\{|K(a)|\ge d_{\mathcal T}m\}},
 \qquad
 \frac1{qm^2}\sum_{a\in Q_z}
       \big(|K(a)\cap Q_w|\wedge B_{\mathcal T}m\big).
\]
These are sums of bounded increasing functions of the rooted clusters.
Both variances are $O(q^{-1})$ by Lemma~\ref{lem:basic-window}(c).
The first expectation is $O(\Delta^6)$ by the critical tail. For the
second, drop the cap and sum $\tau_b(a,a')$ over
$Q_z\times Q_w$. For separated cells, Theorem~\ref{thm:Z6-main}(c)
gives the first term of $C\Delta^{12}b_\Delta(z-w)$ after division
by $qm^2$. For cells within $O(\Delta)$ of each other, summing over
shells about each $a$ gives $O((r\Delta)^2 t^{1/21})$ per vertex,
hence $O(\Delta^8)$ after normalization. Chebyshev's inequality with
tolerance $\Delta^{12}u^{-30}$ and a union bound over
$O(u^{12}\Delta^{-12})$ pairs give the claim.

Give each point of the grid mass $\Delta^6$. Both kernels have
bounded $L^1$ norm, and $\|b_\Delta\|_{4/3}\le C$ since
$4\cdot4/3<6$. The first bound in~\eqref{eq:T-grid-moments} gives
bounded row sums for $F_i$ and bounded column sums for $i\ge1$,
using $\nu_A\le C\mu_A$ on positive layers. The Schur bound now
proves \eqref{eq:matrix-ops}. In a product of five consecutive
$F_i$'s, each of the four intermediate sums uses the second bound
in~\eqref{eq:T-grid-moments}. Each factor $\Delta^{12}$ supplies
the measures of the two adjacent grid variables. Young's inequality
with four $L^{4/3}$ and five $L^1$ factors bounds the resulting
convolution in $L^\infty$. Each entry is therefore at most $C/q$.

Choose an integer $a_0$ with $a_0e>1$ and put
$k_{\mathrm{mix}}=5(a_0+1)$. Expand the product of the $P_i$'s
using $P_i=F_i+(P_i-F_i)$. Every factor has bounded absolute row
sums, since $|P_i-F_i|\le P_i+F_i$ entrywise. Thus in a term
containing five consecutive $F_i$'s, a unit row has bounded
$\ell^1$ norm just before that run and entries at most $C/q$ in
absolute value just after it. Its $\ell^2$ norm there is at most
$C/\sqrt q$, and the remaining factors have bounded operator norm.
Every other term has at least $a_0$ error factors even after omitting
the first factor, whose row norm is bounded. It contributes at most
$Ct^{-a_0 e}$. Summing the fixed number of terms proves
\eqref{eq:l2-dispersion}.

\emph{Proof of (b).} We may use any fixed upper bound
$C_{\mathrm{mix}}/\sqrt q$ on the two norms. Discard coordinates
above $C_x/q$, where $C_x\ge4C_{\mathrm{mix}}^2$. For example,
$\sum_{x_A>C_x/q}x_A\le q\|x\|_2^2/C_x\le1/4$. Retain the notation
$x,y$ for the remaining subprobabilities. Choose an integer
$C'>C_{\mathcal T}+1$ and put $Q=B_{C'r}$. Partition the rescaled
cube $[-C',C']^6$ into cells of side
$\Delta=1/\lceil R/c_0\rceil$, with outer faces included. There are
$(2C')^6H$ cells, where $H=\Delta^{-6}\asymp R^6$. Write $Q_z$
for the vertices in a cell. Uniformly in $z$, $|Q_z|\asymp r^6/H$.
Taking $c_0>0$ small makes
$\rho_{\ell_*}(a'-a)\ge c_1 H r^{-6}$ whenever $a,a'\in Q_z$,
since $\rho(0)>0$ and $\ell_*\asymp r/R$.
For $f_A(z)=H|A\cap Q_z|/m$ and
$\mathcal F\in\{\mathcal T,\mathcal K\}$ put
\[
  \Gamma_{\mathcal{F}}(z, w) := \frac{1}{q}\sum_{A \in \mathcal{F}} f_A(z) f_A(w).
\]
Each family lies in a fixed size interval $[d m,Bm]$, with
constants depending on the family. The first moment
$q^{-1}\sum_{A\in\mathcal F}f_A(z)$ is at most
$H(qm)^{-1}\sum_{a\in Q_z}\1_{\{|K(a)|\ge dm\}}$.
Its expectation is bounded and its variance as an upper estimate is
$O(H^2/q)$. For the Gram entry use the increasing upper estimate
\[
 T_{zw}=\frac{H^2}{qm^2}\sum_{a\in Q_z}
 \1_{\{|K(a)|\ge dm\}}\big(|K(a)\cap Q_w|\wedge Bm\big).
\]
Its variance is $O_B(H^4/q)$ by Lemma~\ref{lem:basic-window}(c).
Bounding the indicator by $|K(a)|/(dm)$ gives
\[
 \EE_b T_{zw}\le \frac{C H^2}{r^6}
       \sum_{a\in Q_z,\ a'\in Q_w} Q_0(a'-a),
\]
since $\chi(b)\zeta(b)/(qm^3)\asymp r^{-6}$. By Cauchy--Schwarz,
\[
 \sum_w(\EE_b T_{zw})^2
 \le C H^2\sum_{a\in Q_z}\sum_{a'\in\ZZ^6}Q_0(a'-a)^2
 \le C H
\]
by Proposition~\ref{prop:Z6-internal}(d). A union bound with a fixed
error for each entry gives, except with probability $O(H^6/q)$,
\[
  \frac{1}{q}\sum_{A \in \mathcal{F}} f_A(z) \le C, \qquad
  \sum_{w} \Gamma_{\mathcal{F}}(z, w)^2 \le C H \qquad (\mathcal{F} \in \{\mathcal{T}, \mathcal{K}\})
\]
simultaneously for all $z$. The first estimate, summed over the
cells, also gives $|\mathcal K|\le C q$. The constants for
$\mathcal T$ are independent of $B'$ and $d'$.

Set $p_{A, K} := q h_r G(b_r) D_{\ell_*}(A, K)$ and define the same-cell smoothed lower-bound kernel
\[
  P_{A, K} := \frac{c_2}{H}\sum_{z} f_A(z) f_K(z),
\]
where $c_2 > 0$ is chosen (using $q h_r G(b_r) m_r^2 / r^6 \asymp 1$ and $\rho_{\ell_*}(b - a) \ge c_1 H r^{-6}$ within each cell) so that $0 \le P_{A, K} \le p_{A, K}$ for all $A \in \mathcal{T}$ and $K \in \mathcal{K}$. Expanding the squared Frobenius norm yields
\[
  \sum_{A \in \mathcal{T}} \sum_{K \in \mathcal{K}} P_{A, K}^2
  = \frac{c_2^2 q^2}{H^2}\sum_{z, w} \Gamma_{\mathcal{T}}(z, w)\,\Gamma_{\mathcal{K}}(z, w)
  \le \frac{c_2^2 q^2}{2 H^2}\sum_{z, w} \big(\Gamma_{\mathcal{T}}(z, w)^2 + \Gamma_{\mathcal{K}}(z, w)^2\big)
  \le C_1 q^2.
\]
For the truncated vectors $x, y$, set
\[
  u(z) := \sum_{A \in \mathcal{T}} x_A f_A(z), \quad
  v(z) := \sum_{B \in \mathcal{T}} y_B f_B(z), \quad
  X_K := \sum_{A \in \mathcal{T}} x_A P_{A, K}, \quad
  Y_K := \sum_{B \in \mathcal{T}} y_B P_{B, K}.
\]
Since $x_A, y_B \le C_x / q$ and $q^{-1}\sum_{A \in \mathcal{T}} f_A(z) \le C$, we have $0 \le u(z), v(z) \le C_3$, $\sum_z u(z), \sum_z v(z) \ge \frac{1}{2} d_{\mathcal{T}} H$, and $0 \le X_K, Y_K \le c_2 C_3 B' =: M$ uniformly. Moreover,
\[
  \frac{1}{q}\sum_{K \in \mathcal{K}} X_K Y_K
  = \frac{c_2^2}{H^2}\sum_{z, w} u(z) v(w)\,\Gamma_{\mathcal{K}}(z, w).
\]
We prove the following lower estimate. There is a fixed $c_4>0$
such that for each $\varepsilon>0$ we can choose $B'$ large and
$d'>0$ small so that, except with probability $O(t^{-\sigma'})$,
\begin{equation}\label{eq:gram-floor}
 \sum_w(c_4-\Gamma_{\mathcal K}(z,w))_+\le\varepsilon H
 \qquad\text{for every }z .
\end{equation}
First include all clusters. The expectation of the resulting entry is
\[
 \frac{H^2}{qm^2}\sum_{a\in Q_z,\ a'\in Q_w}\tau_b(a,a')\ge 2c_4 .
\]
Indeed, for each $a$ at most $O(r^3)=o(r^6/H)$ possible $a'$ have
$|a-a'|_2<\sqrt r$. All remaining distances are between $\sqrt r$
and $C r$. Theorem~\ref{thm:Z6-main}(c), positivity of its limiting
profile on compact intervals and $\xi(b)\asymp r$ give the lower
bound $c\tau_*(r)$ there. This argument applies also when $z=w$.

To impose $|K|\le B'm$, replace $|K(a)\cap Q_w|$ in the full entry
by its minimum with $B'm$, then subtract this same minimum times
$\1_{\{|K(a)|>B'm\}}$. Both terms are increasing statistics with the
variance bound just proved. The expected loss, summed over $w$, is
at most
\[
 \frac{C H}{X_r}\EE_b[|K(0)|\1_{\{|K(0)|>B'm\}}]\le C H/B',
\]
using $\EE_b|K(0)|^2=\chi(b)\zeta(b)\asymp X_r m$. The further
loss in a row on deleting clusters with $|K\cap Q|<d'm$ is bounded
by the increasing statistic
\[
 \frac{H^2}{q m^2}\sum_{a\in Q_z}(|K(a)|\wedge d'm).
\]
Its expectation is at most $C H\sqrt{d'}$ by summing the critical
volume tail, and its variance is $O(H^4/q)$. Choose $B',d'$ to
make the total expected row loss less than $\varepsilon H/2$.
Concentrate the first two statistics to a sufficiently small
fixed error in each entry and the last one to error
$\varepsilon H/4$ in each row. This proves \eqref{eq:gram-floor}
with failure $O_{\varepsilon,B',d'}(H^6/q)$.

We will also need a local version. In the preceding difference
subtract the capped count on the increasing event that $|K(a)|>B'm$
\emph{or} $K(a)$ leaves $B_{C_{\mathrm{loc}}r-L}$. The extra expected
row loss is at most
\[
 \frac{C H}{X_r}(\EE_b|K(0)|^2)^{1/2}
       \pi_b((C_{\mathrm{loc}}-C'-1)r)^{1/2}
 \le C H e^{-c(C_{\mathrm{loc}}-C')}.
\]
Here we used Corollary~\ref{cor:one-arm-bounds}. A sufficiently
large fixed $C_{\mathrm{loc}}$ gives \eqref{eq:gram-floor} for
this smaller intermediary family too, by reserving half the error
in the preceding choices. Clusters contained in the smaller ball
can be certified by inspecting the edges in $B_{C_{\mathrm{loc}}r}$.

In either version the defect in the bilinear sum is at most
$C_3^2(2C')^6\varepsilon H^2$ before multiplication by $c_2^2/H^2$.
The constant part contributes at least $c_4 d_{\mathcal T}^2H^2/4$.
We can choose $\varepsilon$ first, since $C_3$ depends only on the
source family and the norm bound. It follows that
$q^{-1}\sum_K X_KY_K\ge c_5>0$ uniformly in $x,y$.

Finally, to pass directly from $P_{A, K}$ to $\min(1, w_{A, K})$, fix a constant $\lambda_0 \ge 1$ (chosen below) and define $R_{A, K} := P_{A, K}^2 + 1 + \lambda_0^2 (w_{A, K} - p_{A, K})^2$. Because $0 \le P_{A, K} \le p_{A, K}$ and $w_{A, K} \ge 0$, checking the cases $w_{A, K} \ge 1$ (via $\lambda_0 + P_{A, K}^2 / \lambda_0 \ge 2 P_{A, K}$) and $w_{A, K} < 1$ (via $\lambda_0(p_{A, K} - w_{A, K}) \le 1 + \lambda_0^2(w_{A, K} - p_{A, K})^2$) yields
\begin{equation}\label{eq:cap-transfer}
  P_{A, K} \le \lambda_0 \min(1, w_{A, K}) + \frac{R_{A, K}}{\lambda_0} \qquad (A \in \mathcal{T},\; K \in \mathcal{K}).
\end{equation}
As in (a), Proposition~\ref{prop:contact-L2} gives a bound
$Cq^2t^{-\eta}$ for the expectation of the off-diagonal sum of
$(w_{A,K}-p_{A,K})^2$. The diagonal costs at most $CqR^{12}=o(q^2)$
on the count event. For any fixed $\lambda_0$ we therefore have,
except with probability $O(t^{-\sigma'})$,
\[
 \sum_{A,K} R_{A,K}\le
 C_1q^2+|\mathcal T|\,|\mathcal K|
          +\lambda_0^2\sum_{A,K}(w_{A,K}-p_{A,K})^2
 \le (C_1+C_2+1)q^2=:C_6q^2,
\]
where $C_2$ bounds $|\mathcal T|\,|\mathcal K|/q^2$.
Set
\[
  U_K := \sum_{A \in \mathcal{T}} x_A \min(1, w_{A, K}), \qquad
  r_K := \sum_{A \in \mathcal{T}} x_A R_{A, K},
\]
and define $V_K, s_K$ analogously with $y$ in place of $x$. By \eqref{eq:cap-transfer}, $X_K \le \min(X_K, \lambda_0 U_K) + r_K / \lambda_0$ and $Y_K \le \lambda_0 V_K + s_K / \lambda_0$. Since $X_K, Y_K \in [0, M]$, multiplying gives
\[
  X_K Y_K \le \lambda_0^2 U_K V_K + \frac{M (r_K + s_K)}{\lambda_0},
\]
and since $x_A, y_B \le C_x / q$ we have $\sum_{K \in \mathcal{K}} (r_K + s_K) \le 2 C_x C_6 q$. Summing over $K \in \mathcal{K}$ and dividing by $q$ yields
\[
  c_5 \le \frac{\lambda_0^2}{q}\sum_{K \in \mathcal{K}} U_K V_K + \frac{2 M C_x C_6}{\lambda_0}.
\]
Taking $\lambda_0 := \max(1, 4 M C_x C_6 / c_5)$ proves \eqref{eq:common-intermediary} with $c_{\mathrm{int}} := c_5 / (2 \lambda_0^2)$. Restoring the discarded coordinates
can only increase the left side. The proof used just the two fixed
volume bounds and a fixed minimum mass inside the source box. Thus
the conclusion applies also to any subfamily satisfying these
bounds, including locally certified sources.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:supercritical}}{Theorem 1.3}}\label{subsec:proof-supercrit}

\begin{proof}[Proof of Theorem~\ref{thm:supercritical}]
The upper bound $\theta(\beta_c + v) \le C v |\log v|^{2/7}$ was already established in Lemma~\ref{lem:entropy-tail}(b). For the matching lower bound, we construct a two-dimensional coarse-grid infinite cluster at intensity $\beta_c + (n - 1) h_r$ for a fixed integer $n \ge 2$ using finite rounds of independent edge additions on top of the $b_r$-open clusters.

For each center $z \in 3\lceil r \rceil \ZZ^6$, let $Q_z := B_r(z)$ and define $\mathcal{S}_z$ to be the family of full-lattice $b_r$-clusters $K$ satisfying $m_r \le |K| \le 2 m_r$, $|K \cap Q_z| \ge d m_r$, and $K \subset B_{C r}(z)$. By Lemma~\ref{lem:basic-window}(b),(c) and Corollary~\ref{cor:one-arm-bounds}, choosing $d > 0$ small and $C$ large yields fixed constants $0 < c_0 < C_0 < \infty$ such that
\begin{equation}\label{eq:local-S-count}
  \PP_{b_r}\big(c_0 q \le |\mathcal{S}_z| \le C_0 q\big) = 1 - O(t_r^{-\sigma}).
\end{equation}
Indeed, count vertices $x\in B_{r/4}(z)$ in clusters of size at
least $m_r$ having at least $d m_r$ vertices in $Q_z$. Subtract
the count with the same local condition and size greater than $2m_r$.
By Lemma~\ref{lem:basic-window}(b) the expected difference is
at least $c q m_r$, using a fixed open ball about $x$ of radius
$r/2$. Both counts have variance $O(qm_r^2)$. The number of such
vertices whose cluster leaves $B_{Cr}(z)$ is bounded by the number
of arms from $x$ to distance $(C-1)r$. This increasing count has
the same variance bound and mean at most $C_1e^{-c_1C}qm_r$.
Choose $C$ large and divide the remaining count by $2m_r$ for the
lower bound. For the upper bound count vertices in $Q_z$ in clusters
of size at least $m_r$ and divide by $dm_r$.

Take two adjacent coarse centres $z,z'$ and put
$\mathcal S=\mathcal S_z\cup\mathcal S_{z'}$. Fix
$0<\alpha<c_0/10$. Both lists lie in a fixed enlarged source box.
Use the local version of Proposition~\ref{prop:mixing}(b) with norm
bound $\alpha^{-1/2}/\sqrt q$. Its conclusion holds for the uniform
measures on all disjoint $I,J\subset\mathcal S$ of size at least
$\alpha q$, except with probability $O(t_r^{-\sigma})$ after reducing
$\sigma$. Take $C_{\mathrm{loc}}$ large enough to include the source
lists with a layer of width $L$ to spare. The conclusion itself,
including all contacts with the certified intermediaries, is
measurable inside $B_{C_{\mathrm{loc}}r}(z)$.

Condition on the local $b_r$-configuration satisfying these tests
and add an independent round of edges of intensity $h_r$.
Write $u_K$ and $v_K$ for the averages of $\min(1,w_{A,K})$ over
$I$ and $J$, respectively. For an intermediary $K\notin I\cup J$,
the probability of a new edge to $I$ is
\[
 1-\exp\left(-h_r\sum_{A\in I}W(A,K)\right)
 \ \ge\ 1-e^{-\alpha u_K}\ \ge\ (1-e^{-\alpha})u_K .
\]
The analogous estimate holds for $J$. These events for both sides
and all outside intermediaries use disjoint edge sets. Direct edges
between $I$ and $J$ are independent of them. For the remaining terms,
\[
 \sum_{K\in I\cup J}u_Kv_K
 \le (|I|^{-1}+|J|^{-1}) q h_r\sum_{A\in I,B\in J}W(A,B).
\]
Thus the probability that no path using at most two new edges
connects the two sets is at most
$\exp(-c_\alpha\sum_K u_Kv_K)\le\exp(-c q)$.

The union of $n$ independent rounds has intensity
$b_r+nh_r=\beta_c+(n-1)h_r$. There are at most $3^{2C_0q}$
disjoint pairs. A fixed sufficiently large $n$ gives failure at most
$e^{-c'q}$ for the simultaneous connections. In that case one
component contains all but fewer than $\alpha q$ clusters of
$\mathcal S$. Indeed, if no component contains $\alpha q$ clusters,
combine components up to the first total of at least $\alpha q$.
The total is below $2\alpha q$, leaving at least $\alpha q$ clusters
in the complement, a contradiction. Once a component contains
$\alpha q$ clusters its complement must contain fewer.

On $3\lceil r\rceil(\ZZ^2\times\{0\}^4)$ call a coarse edge good
when the two counts and the local component just described exist.
These events have a fixed dependence range. A dual circuit of length
$j$ has at least $j/C_D$ edges with disjoint determining boxes, by
greedy selection. Summing over circuits around the origin gives
\[
 \PP(\text{the good component of the origin is finite})
 \le \sum_{j\ge4} C j^2 4^j (C t_r^{-\sigma})^{j/C_D}
 =O(t_r^{-\sigma_1})
\]
for some $\sigma_1>0$. Successive good edges share more than half
of the same list at their common endpoint in their respective
components, so these components intersect. An infinite good path
therefore puts at least $(c_0-\alpha)qdm_r$ vertices of $Q_0$ in
infinite open clusters. The probability of this event is at least
$1/2$ for large $r$. Taking expectations and using translation
invariance gives
\[
  \theta\big(\beta_c + (n - 1) h_r\big) \ge \frac{1}{2}\,\frac{(c_0 - \alpha) d q m_r}{|Q_0|} \ge c_1 a_r.
\]
For every sufficiently small $v > 0$, choosing $r$ so that $v = (n - 1) h_r$ gives $a_r = h_r t_r^{2/7} \asymp v |\log v|^{2/7}$, completing the proof of Theorem~\ref{thm:supercritical}.
\end{proof}

\section{Coarse invasion height via red--blue cluster coloring}\label{sec:coarse-height}

In this section we establish an almost sure coarse upper bound on the intensity labels selected by Prim's invasion after exiting $B_r$. Recall from Definitions~\ref{def:model} and~\ref{def:scales} that for a single invasion $(V_1(j))_{j \ge 1}$ from the origin, $\eta_{1,j}$ is the intensity label of the $j$-th selected edge, $\sigma_1(r) := \min\{j \ge 1 : V_1(j) \not\subset B_r\}$ is the exit time from $B_r$, and $t_r := \log r$, $u_r := \log t_r$, $m_r := r^4 t_r^{-10/21}$, $h_r := m_r^{-1/2}$, $b_r := \beta_c - h_r$.

\begin{proposition}[Almost sure coarse invasion height bound]\label{prop:coarse-height}
There exists a deterministic constant $C_{\mathrm{coarse}} > 0$ such that almost surely, for all sufficiently large dyadic $r = 2^k$,
\begin{equation}\label{eq:coarse-height}
  \sup_{j \ge \sigma_1(r)} \eta_{1,j} \le \beta_c + C_{\mathrm{coarse}} h_r u_r^2.
\end{equation}
More precisely, there exist deterministic constants $C_{\mathrm{hi}}, C_{\mathrm{rad}} > 0$ such that, setting $p_{\mathrm{hi}}(s) := \beta_c + C_{\mathrm{hi}} h_s$ and defining the maximal visited radius before the last choice above $p_{\mathrm{hi}}(s)$ by
\[
  R_{\mathrm{hi}}(s) := \sup\Big\{\max_{x \in V_1(j)} \|x\|_\infty : j \ge 1,\; \eta_{1,j} > p_{\mathrm{hi}}(s)\Big\}
\]
(with $\sup \varnothing := 0$), one has $R_{\mathrm{hi}}(s) < \infty$ almost surely for every $s \ge e^e$, and almost surely for all sufficiently large dyadic $s$,
\begin{equation}\label{eq:coarse-rad}
  R_{\mathrm{hi}}(s) \le C_{\mathrm{rad}} s u_s.
\end{equation}
\end{proposition}

To prove Proposition~\ref{prop:coarse-height}, we combine two complementary mechanisms: (i) a deterministic-box volume lower bound for every low-intensity path in $B_{C r}$ (Lemma~\ref{lem:path-mass}), and (ii) an independent red--blue coloring of all $b_s$-open clusters that builds local blue supercritical infinite components while leaving all red-to-blue edge excesses unconditioned (Proposition~\ref{prop:red-blue}).

\subsection{Visited cluster volume along low-intensity paths}\label{subsec:path-mass}

\begin{lemma}[Simultaneous cluster mass along low-intensity paths]\label{lem:path-mass}
Fix $C,\lambda,M,C_*,C_p>0$. There are $d_1,d_2>0$ such
that the following holds for all large $r$. Take deterministic
intensities $b,p$ with
\[
 \beta_c-C_*h_r u_r^2\le b\le\beta_c-h_r,
 \qquad b\le p\le\beta_c+C_p h_r u_r^2 .
\]
With probability at least $1-O(t_r^{-M})$, for every $p$-open
path $\Gamma$ in $B_{Cr}$ with endpoints $x,y$ satisfying
$\|x-y\|_\infty\ge\lambda r$, the full $b$-clusters satisfy
\begin{equation}\label{eq:path-mass}
  \sum_{\substack{A:\; A \cap \Gamma \neq \varnothing \\ |A| \ge d_1 m_r / u_r^4}} |A \cap B_{(C+1)r}| \ge \frac{d_2 m_r}{u_r^3}.
\end{equation}
\end{lemma}

\begin{proof}
Put $R=\varepsilon m_r/u_r^3$, with $\varepsilon\in(0,1)$ to be
chosen. We first rule out $b$-clusters of volume at most $R$
and diameter comparable to $r$. We then use the pivotal bound
\eqref{eq:Z6-320} to rule out long chains of such clusters.

\emph{Step 1. Distant mass and diameter.}
Fix $\lambda_0,H_0>0$. Explore the cluster of $x$ in a deterministic
subgraph $G$ by querying edges from discovered to undiscovered
vertices. Stop on exhaustion or discovery of $\lfloor R\rfloor+1$
vertices. Let $Y$ count the discovered vertices outside
$B_{\lambda_0r}(x)$, setting $Y=0$ if the volume exceeds $R$.
There are at most $\lfloor R\rfloor$ successful queries. With
$\Delta=K_0 u_r^2h_r<b/2$ for large $r$, the reflection estimate
of~\cite[Lemma~13.3]{HutchcroftZ6} gives
\[
 \EE_b^G Y\le e^{C R\Delta^2}
     \big(\EE_{b-\Delta}^G Y\,\EE_{b+\Delta}^G Y\big)^{1/2}.
\]
By monotonicity of the unrestricted distant mass and
Lemma~\ref{lem:basic-window}(a), the first expectation on the right
is at most $C_{\lambda_0} X_r e^{-c_{\lambda_0}\sqrt{K_0}u_r}$.
For the second, sum \eqref{eq:supercrit-vol-tail} at
$\beta_c+\Delta$ up to $R$ to get the bound
$C(1+\Delta^2 R)\sqrt{R}\,t_r^{2/7}\le C_{K_0} X_r$.
Since $R\Delta^2=\varepsilon K_0^2u_r$, choosing $K_0$ large and
then $\varepsilon$ small gives, uniformly in $G$ and $x\in V(G)$,
\begin{equation}\label{eq:R-far-mass}
  \EE_b^G\!\left[\1_{\{|K_b^G(x)| \le R\}}\,|K_b^G(x) \setminus B_{\lambda_0 r}(x)|\right] \le X_r t_r^{-H_0}.
\end{equation}

Set $\rho=\min(1,\lambda)/100$. A cluster meeting $B_{(C+1)r}$
with sup diameter at least $\min(1,\lambda)r/10$ contains two vertices
in $B_{(C+2)r}$ at distance at least $\rho r$. Indeed, from the
first vertex follow a path to the first exit from its ball of
radius $\rho r$. Apply \eqref{eq:local-count} in this larger box
with $\ell=\rho r/8$ and $n=m_r/u_r^6$. The exceptional probability
is $O(t_r e^{-c u_r^{3/2}})=O(t_r^{-M})$. Every remaining such
cluster contributes at least $n^2$ ordered pairs at distance
greater than $\rho r/2$ in $B_{(C+3)r}$. For clusters of size at
most $R$, \eqref{eq:R-far-mass} with $\lambda_0=\rho/2$ bounds their
expected count, after this restriction, by
\[
 C r^6 X_r t_r^{-H_0}/n^2=C t_r^{1-H_0}u_r^{12}=O(t_r^{-M})
\]
if $H_0>M+2$. Apply this argument both in the full lattice and
in the graph induced by $B_{(C+1)r}$. A cluster meeting $B_{Cr}$
and leaving $B_{(C+1)r}$ contains an inside segment of diameter at
least $r-L$ before its first exit. The cluster of that segment in
the induced graph thus has more than $R$ vertices on the same
high-probability event.

\emph{Step 2. Microscopic segments and moderate-volume simple chains.} Call a $b$-cluster \emph{microscopic} if $|A| < v m_r$ with $v := t_r^{-16}$. By Proposition~\ref{prop:thin-recursion}(a) applied at scale $r t_r^{-3}$, every microscopic cluster intersecting $B_{(C+2)r}$ has diameter at most $r t_r^{-3}$ with failure probability $O(t_r^{-M})$. For any simple chain of $n + 1$ distinct microscopic $b$-clusters linked by $(b, p]$-open edges, conditioning sequentially on each cluster from the tail backward and using Lemma~\ref{lem:entropy-tail}(b) bounds each step by $(p - b)\EE_{\beta_c}[|K_{\beta_c}(0)| \wedge \lceil v m_r \rceil] \le C t_r^{2/7} u_r^2 \cdot t_r^{-8} \le t_r^{-7}$. Summing over $x \in B_{(C+2)r}$ gives expected count at most $C r^6 \chi(b) t_r^{-7\lceil 3 t_r \rceil} = O(t_r^{-M})$ for chains of $\lceil 3 t_r \rceil + 1$ consecutive microscopic clusters.

Next, consider simple chains of distinct $b$-clusters $A_0, \dots, A_n$ ($n \ge 0$) joined by $(b, p]$-open edges such that $A_0 \subset B_{(C+1)r}$, $|A_0|, |A_n| \ge v m_r$, and $\sum_{i=0}^n |A_i| \le R$. Marking a vertex $x \in A_0$ and a vertex $y \in A_n$ (at least $(v m_r)^2$ choices) and opening the $n$ chosen $(b, p]$-edges via Proposition~\ref{prop:Z6-internal}(b) produces a single $b$-cluster $K_b(x) = \bigcup_{i=0}^n A_i$ of volume at most $R$ in which the $n$ opened edges are $b$-open pivotals for $\{x \leftrightarrow_b y\}$. Since each jump pays at most $(p - b) a_b$ per unit edge weight, the expected number of such chains with $n$ jumps is at most
\[
  \frac{C r^6}{(v m_r)^2}\,\EE_b\!\left[\1_{\{|K_b(0)| \le R\}}\sum_{y \in K_b(0)} \binom{\Piv_b(0, y)}{n}\big(a_b (p - b)\big)^n\right].
\]
Set $\delta := C_2 h_r^2 u_r^4$ in \eqref{eq:Z6-320} with $C_2$ chosen large enough that $b a_b \sqrt{\delta} / 4 \ge 4 a_b (p - b)$. Then:
\begin{itemize}
  \item Multiplying by $2^{n - K_1 u_r}$ and summing over $n \ge K_1 u_r$ via \eqref{eq:Z6-320} bounds the expected number of chains with $n \ge K_1 u_r$ by $C (r^6 \chi(b) / (v m_r)^2)\,e^{2\delta R} 2^{-K_1 u_r} \le C t_r^{33 + 2 C_2 \varepsilon - K_1 \log 2}$.
  \item Restricting to chains whose endpoints $A_0, A_n$ have distance at least $\lambda r / 3$, summing over all $n \ge 0$, and applying Cauchy--Schwarz between \eqref{eq:Z6-320} (with double exponent) and \eqref{eq:R-far-mass} bounds the expected number of such long-range chains by $C t_r^{33 + C_2 \varepsilon - H_0 / 2}$.
\end{itemize}
Fixing $C_2$, then $H_0 > 2(M + 35)$, then $\varepsilon > 0$ small, and finally $K_1$ large yields $O(t_r^{-M})$ for both expectations.

\emph{Step 3. Extracting the first heavy segment.} On the intersection of the high-probability events of Steps~1 and~2, project $\Gamma$ onto $b$-clusters and loop-erase to obtain a simple chain of distinct $b$-clusters visited by $\Gamma$. If any cluster on the chain leaves $B_{(C+1)r}$ or has volume at least $R/4$ inside $B_{(C+1)r}$, then Step~1 already gives \eqref{eq:path-mass} with $d_2 \le \varepsilon / 4$. Otherwise every cluster on the chain lies inside $B_{(C+1)r}$ and has volume at most $R/4$ and diameter at most $\lambda r / 10$. If the entire chain had total volume less than $R/2$, deleting any leading and trailing runs of microscopic clusters (which contribute diameter at most $O(r t_r^{-2} + L t_r)$) would leave a chain with endpoints at distance at least $\lambda r / 3$, contradicting Step~2. Hence we may take the shortest initial segment of total volume at least $R/2$ (hence at most $3R/4$). Deleting its leading and trailing microscopic runs loses at most $O(t_r v m_r) = o(R)$ volume. By Step~2, the remaining chain contains at most $K_1 u_r + 1$ clusters. Clusters of volume smaller than $d_1 m_r / u_r^4$ contribute at most $(K_1 u_r + 1) d_1 m_r / u_r^4 \le R / 8$ once $d_1 < \varepsilon / (16(K_1 + 1))$, leaving total mass at least $d_2 m_r / u_r^3$ with $d_2 := \varepsilon / 4$ and proving \eqref{eq:path-mass}.
\end{proof}

\subsection{Independent red--blue coloring and supercritical escapes}\label{subsec:red-blue}

Fix a scale $s \ge e^e$ and set $b := b_s$, $\ell_s := \lceil s u_s \rceil$. Partition $\ZZ^6$ into cubes $Q_i := \ell_s i + [0, \ell_s)^6$ ($i \in \ZZ^6$), and let $Q_i^+ := \ell_s i + [-3\ell_s, 4\ell_s)^6$ be the cube enlarged by $3\ell_s$ in each direction. Independently color every full-lattice $b$-open cluster red or blue with probability $1/2$ each (implemented by assigning an independent fair coin to the lexicographically minimal vertex of each cluster). The colors do not affect the edge labels $(\omega_e)$ or Prim's invasion.

Let $\mathscr{F}_{\mathrm{col}}$ be the $\sigma$-algebra generated by the entire $b$-open/closed bond configuration, all cluster colors, and the excess labels $(\omega_e - b)$ \emph{solely for $b$-closed edges whose endpoints both belong to blue $b$-clusters}. Note that conditional on $\mathscr{F}_{\mathrm{col}}$, all $b$-closed edges having at least one endpoint in a red $b$-cluster retain independent $\operatorname{Exp}(D_L^{-1})$ excesses above $b$. Fix a small $\gamma \in (0, \gamma_0]$ (as in Proposition~\ref{prop:uniform-rows}); a \emph{source} in $Q_i^+$ is a red $b$-cluster intersecting $Q_i^+$ of volume at least $t_s^{-\gamma} m_s$.

\begin{proposition}[Red--blue local percolation and pre-high-choice mass bound]\label{prop:red-blue}
For each sufficiently small fixed $\gamma>0$ there are constants
$C_{\mathrm{hi}},\zeta_0,\sigma,c',C,c_*,d,B>0$, an exponent
$\gamma'>\gamma$ and integers $J,k_{\mathrm{col}}\ge1$ such that
the following holds for all sufficiently large $s$. Set
$p_{\mathrm{hi}}(s)=\beta_c+C_{\mathrm{hi}}h_s$. There is an
$\mathscr F_{\mathrm{col}}$-measurable choice of good cubes $Q_i$
with the following properties.
\begin{enumerate}[label=(\alph*)]
  \item For every $i \in \ZZ^6$ such that $Q_i$ is not good, at least one local witness event $E_{i, j}$ ($j \ge 1$) occurs, where $E_{i, j}$ depends only on the edge labels and coloring coins inside $B_{J j \ell_s}(\ell_s i)$ and satisfies
  \begin{equation}\label{eq:rb-witness}
    \PP(E_{i, j}) \le t_s^{-\sigma j} \qquad (i \in \ZZ^6,\; j \ge 1).
  \end{equation}
  \item In every good cube $Q_i$, there exist $\mathscr{F}_{\mathrm{col}}$-measurable families of $b$-clusters $\mathcal{G}_0(i), \dots, \mathcal{G}_{k_{\mathrm{col}}}(i)$ contained in $B_{J \ell_s}(\ell_s i)$ such that $\mathcal{G}_0(i)$ consists of all red sources in $Q_i^+$, $\mathcal{G}_1(i), \dots, \mathcal{G}_{k_{\mathrm{col}} - 1}(i)$ consist of red clusters of volume in $[d m_s, B m_s]$, $\mathcal{G}_{k_{\mathrm{col}}}(i)$ consists of blue clusters of volume in $[d m_s, B m_s]$ belonging to an infinite $p_{\mathrm{hi}}(s)$-open component of the blue subgraph (using only blue clusters and blue--blue edges), and for every $0 \le a < k_{\mathrm{col}}$ and every $A \in \mathcal{G}_a(i)$,
  \begin{equation}\label{eq:rb-rows}
    h_s \sum_{J' \in \mathcal{G}_{a+1}(i),\; J' \neq A} W(A, J') \ge c_* \frac{|A|}{m_s}, \qquad
    \max_{J' \in \mathcal{G}_{a+1}(i),\; J' \neq A} h_s W(A, J') \le t_s^{-\gamma'}.
  \end{equation}
  \item Fix any residue class $\Lambda \subset \ZZ^6$ modulo $4J + 3$ (so that the balls $B_{J \ell_s}(\ell_s i)$ for $i \in \Lambda$ are pairwise disjoint), and let $\mathcal{I} \subseteq \Lambda$ be any $\mathscr F_{\mathrm{col}}$-measurable selection of good cubes. For Prim's invasion $(V_1(j))_{j \ge 1}$, let $S_0^{\mathrm{cap}}(j)$ denote the per-cube capped total normalized volume of distinct red sources $A \in \mathcal{G}_0(i)$ ($i \in \mathcal{I}$) entered by the time $V_1(j)$ has been formed, before choosing edge $j$. Thus
  \[
    S_0^{\mathrm{cap}}(j) := \sum_{i \in \mathcal{I}} \min\!\left(t_s^{\zeta_0},\; \frac{1}{m_s}\sum_{A \in \mathcal{G}_0(i),\; A \cap V_1(j) \neq \varnothing} |A|\right).
  \]
  Then for every real $v \ge 1$, almost surely,
  \begin{equation}\label{eq:rb-supermart}
    \PP\!\left(\exists\, j \ge 1 : \eta_{1,j} > p_{\mathrm{hi}}(s) \text{ and } S_0^{\mathrm{cap}}(j) \ge v \;\Big|\; \mathscr{F}_{\mathrm{col}}\right) \le C e^{-c' v}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Proof of (a) and (b).}
For this proof abbreviate $q=t_s$, $u=u_s$, $m=m_s$, $h=h_s$.
The labels above $b$ on closed edges incident to a red cluster
will remain unobserved throughout the construction.

\paragraph{The coloured layers.}
Take $N_0=5(a_0+1)$ with $a_0e>2$ in the notation of
Proposition~\ref{prop:mixing}, and put $k=k_{\mathrm{col}}=N_0+5$.
Start from the clusters meeting $Q_i^+$ of size at least
$t_s^{-\gamma}m$. Use the wide-box case of
Proposition~\ref{prop:uniform-rows} at each step, enlarging the
box by $D\ell_s$ on every side. The positive layers use a common
size window $[dm,Bm]$ containing the target window and $[m,2m]$.
Choose $D$ large and fixed. By Proposition~\ref{prop:thin-recursion}(b)
all clusters intersecting these boxes have diameter at most
$D\ell_s/3$ except with probability $O(t_s^{-\sigma})$. Thus all
the neighbouring target clusters are included, and a further buffer
certifies the whole clusters and their boundary edges. There are at
most $t_s^3$ clusters on these lists except with polynomially small
probability, by \eqref{eq:shape-count} in the enlarged box and
Markov's inequality.

Keep red clusters through layer $k-1$ and blue ones in layer $k$.
For each row the weights $h W(A,J')$ are bounded by $t_s^{-\gamma'}$
and their sum is at least $c t_s^{-\gamma}$. The sum of squares is
at most $t_s^{-\gamma'}$ times the sum. Hoeffding's inequality for
the independent cluster colours bounds the probability of retaining
less than a quarter of the sum by
$\exp(-c t_s^{\gamma'-\gamma})$. A union bound suffices, even when
clusters occur on several lists.

Write $P_a,F_a$ for the physical and smoothed matrices restricted
to these colours, both divided by the retained physical row sums.
In the squared error estimate of Proposition~\ref{prop:mixing}(a)
the larger box costs $O(u^6)$ and the changed denominator a constant
factor. The grid estimates \eqref{eq:T-grid-moments} apply to all
size-window clusters in this box, since their proof used only
increasing upper bounds. We may therefore use \eqref{eq:matrix-ops},
with $e$ decreased in advance if necessary, and the positive layers
have at most $C q u^6$ members. A run of five smoothed matrices
has entries at most $C/q$ and row sums at most $C$. Thus the squared
row norms in such a run are at most $C/q$ even in the larger box.
Expanding the product as in the proof of
Proposition~\ref{prop:mixing}(a) gives
\[
 \|P_0\cdots P_{N_0-1}(A,\cdot)\|_2\le C/\sqrt q
\]
for every source. Only the displayed bounds on the actual finite
lists and matrices need to be tested locally.

\paragraph{Blue clusters connected to infinity.}
We show that the blue terminal clusters missed by the infinite
components have little mass in each box of side comparable to $s$.
Fix a small $\delta>0$ to be specified below. Tile the lattice by
half-open cubes $Q(z)$ of side $3\lceil s\rceil$ centred at
$z\in 3\lceil s\rceil\ZZ^6$. In each plane parallel to the first
two axes, run the construction of Section~\ref{subsec:proof-supercrit}
with lists of blue clusters in the size window $[dm,Bm]$ having
at least $d' m$ vertices in $Q(z)$ and contained in $B_{C's}(z)$.
For $C'$ large and $d'$ small, each list has between $c_0 q$ and
$C_0 q$ members except with probability $O(t_s^{-\sigma})$.
For the lower bound use the narrower list in \eqref{eq:local-S-count}
and the colour coins. For the upper bound count vertices of clusters
of size at least $dm$ in $Q(z)$.

There is a uniform version of the intermediary estimate for these
blue lists. First disregard colour, take the two local source lists
and all certified intermediaries of Proposition~\ref{prop:mixing}(b),
and use norm bound $\alpha^{-1/2}/\sqrt q$ for fixed
$0<\alpha<c_0/10$. For each pair of individual sources $A,B_1$ the
sum
\[
 \frac1q\sum_K\1_{\{K\ \mathrm{blue}\}}
       \min(1,w_{A,K})\min(1,w_{B_1,K})
\]
differs from half the uncoloured sum by at most
$c_{\mathrm{int}}/6$ except with probability $O(e^{-cq})$,
conditionally on the bonds. This follows from Hoeffding's inequality
since there are $O(q)$ intermediaries. A union bound over the
$O(q^2)$ source pairs followed by averaging proves the estimate with
constant $c_{\mathrm{int}}/3$ for \emph{all} eligible probability
vectors, including ones chosen after seeing the colours. The proof
for direct and two-edge connections now uses only blue--blue edges.
After a fixed number $n$ of rounds, each adjacent pair of lists has
a local component containing all but at most $\alpha q$ of their
members with failure probability $O(t_s^{-\sigma})$. We use the
event of connection at the final intensity, with
$C_{\mathrm{hi}}=n-1$. The rounds are just a coupling for estimating
its probability. All these events are measurable in
$\mathscr F_{\mathrm{col}}$.

If $z$ lies in an infinite good coarse component, at most $\alpha q$
members of its list can fail to lie in an infinite blue component.
Let $\mathcal E$ be the terminal clusters outside all such infinite
blue components. Except on local failures, for each relevant $z$,
\begin{equation}\label{eq:missed-blue}
 \sum_{A\in\mathcal E}|A\cap Q(z)|\le\delta q m.
\end{equation}
Indeed, vertices of clusters leaving $B_{C's}(z)$ have an arm to
distance $(C'-4)s$. Corollary~\ref{cor:one-arm-bounds} and
Lemma~\ref{lem:basic-window}(c) make their number at most
$\delta qm/3$ with failure $O(t_s^{-\sigma})$ for $C'$ large enough.
The remaining clusters of size at least $dm$ contained in $B_{C's}(z)$
number at most $C_{C',d}q$ with the same error, by the vertex count.
Those contributing less than $d'm$ each cost at most $\delta qm/3$
if $d'$ is small. Finally choose $\alpha B<\delta/3$ and then the
number of rounds. All the tests required for the local counts can
use paths stopped at the boundary or at the indicated volume,
with a layer of width $L$ to spare.

\paragraph{The last five steps.}
The product $F_{N_0}\cdots F_{k-1}$ has entries bounded by
\[
 \frac Cq\sum_{z,w}\nu_A(z)\mu_{B_1}(w)
       \big((1+|z-w|_2)^{-9}+u^{-24}\big),
\]
where $z,w$ here index the fine grid at scale $s$. For the terms
without the $u^{-30}$ error in \eqref{eq:T-grid-moments}, multiply
each kernel by $(1+|\cdot|_2)^9$ before applying Young's inequality.
This weight is submultiplicative. The exponent $24$ in
\eqref{eq:F-grid} keeps the weighted $L^1$ norms bounded and the
exponential decay keeps the four weighted $L^{4/3}$ norms bounded.
For a term containing the error use its supremum and the other
kernels' $L^1$ norms. Summing over $B_1\in\mathcal E$ now costs
at most $C\delta$ by \eqref{eq:missed-blue}. Indeed the weight is
summable over basic cubes and there are $O(u^6)$ of them. A fine
cell straddling a face is charged to each adjacent basic cube.
The constant depends only on the original layers, so we can choose
$\delta$ with $C\delta<1/4$ before making the blue lists.
Replacing the last five factors one at a time costs at most
\[
 (C/\sqrt q)\, t_s^{-e} \sqrt{C q u^6}=o(1)
\]
in the probability of $\mathcal E$, by the preceding row estimate
and the operator bounds. Thus every source has probability at most
$1/2$ of reaching a rejected terminal.

\paragraph{Selecting the layers.}
Set $g_k=\1_{\mathcal E}$ and $g_a=P_a g_{a+1}$ for $a<k$.
Keep at level $a$ precisely the clusters satisfying
\[
 g_a(A)\le \theta_a,\qquad
 \theta_a=\tfrac12+\frac{a}{2(k+1)} .
\]
Every source is kept and $\theta_k<1$ excludes all rejected terminals.
For a retained row, the probability assigned to the next retained
layer is at least $1-\theta_a/\theta_{a+1}\ge1/(2(k+1))$.
These are the required families $\mathcal G_a(i)$, with the constant
in the lower row bound reduced accordingly.

\paragraph{Local witnesses.}
Call the cube good if the local tests above pass and every basic
centre in the buffer lies in an infinite good component in its plane.
Membership and boundary tests use whole clusters certified inside
the enlarged box. If certification fails, the path reaching the
buffer boundary is itself detected locally. We never require a
local test to decide an infinite connection. Failure at a centre
to reach infinity has a finite witness, a surrounding dual circuit
of bad coarse edges. As in Section~\ref{subsec:proof-supercrit},
the sum of probabilities at length $n'$ is at most
$C(n')^2 4^{n'}(C t_s^{-\sigma_0})^{n'/C_D}$. Put the local
failures and circuits with $n'\le u$ in $E_{i,1}$ and those with
$(j-1)u<n'\le ju$ in $E_{i,j}$ for $j\ge2$. Each circuit can be
checked within distance $O(j\ell_s)$ of the cube. Taking the union
over $O(u^6)$ centres, increasing $J$ and decreasing $\sigma$ proves
\eqref{eq:rb-witness}.

\emph{Proof of (c).} Fix $0 < \zeta_0 < \gamma' - \gamma$, shrinking the lower volume constant $d$ of the positive layers if necessary so that $d \le 1$. Set per-cube layer caps $L_0 := t_s^{\zeta_0}$, $k_a := \lceil \varepsilon_0 L_a \rceil$, and $L_{a+1} := d k_a$ inductively for $0 \le a < k_{\mathrm{col}}$, where $\varepsilon_0 > 0$ is a small constant chosen below. Define $S_a^{\mathrm{cap}}(j)$ identically to $S_0^{\mathrm{cap}}(j)$ with $\mathcal{G}_a(i)$ and cap $L_a$ in place of $\mathcal{G}_0(i)$ and $L_0$.

We prove by a layer-by-layer union bound over $a = 0, \dots, k_{\mathrm{col}} - 1$ that conditional on $\mathscr{F}_{\mathrm{col}}$, for every $v>0$,
\[
  \PP\!\left(\exists\, j \ge 1 : \eta_{1,j} > p_{\mathrm{hi}}(s),\; S_a^{\mathrm{cap}}(j) \ge v,\; S_{a+1}^{\mathrm{cap}}(j) < \frac{d \varepsilon_0}{2} v \;\Big|\; \mathscr{F}_{\mathrm{col}}\right)
  \le e^{-c_3 v}.
\]
Once this holds for each $a < k_{\mathrm{col}}$, summing over $a = 0, \dots, k_{\mathrm{col}} - 1$ (scaling $v$ by $(d \varepsilon_0 / 2)^a$) shows that with conditional probability $1 - C e^{-c' v}$, if $S_0^{\mathrm{cap}}(j) \ge v$ and $\eta_{1,j} > p_{\mathrm{hi}}(s)$, then $V_1(j)$ must have already entered at least one blue cluster $K \in \mathcal{G}_{k_{\mathrm{col}}}(i)$ belonging to a $p_{\mathrm{hi}}(s)$-open infinite component. Because the invasion cannot select an edge of label $> p_{\mathrm{hi}}(s)$ once it has entered an infinite $p_{\mathrm{hi}}(s)$-open component, the event in \eqref{eq:rb-supermart} is impossible on that intersection, proving \eqref{eq:rb-supermart}.

For each fixed transition $a$ start a fresh analysis of the same
invasion, without using the auxiliary tests for any other transition.
In each selected cube maintain a set of marked targets, of size
$N_i\le k_a$. On entry to any cluster (including the root), first
mark it if it is an unmarked target and the cap has not been reached.
If it is a new source $A\in\mathcal G_a(i)$ and $N_i<k_a$, test its
edges to the unmarked targets, one target at a time, stopping at the
cap. Mark a target on finding an edge of label at most
$p_{\mathrm{hi}}(s)$. Perform these tests immediately upon entry,
before exposing any further boundary edges of the new cluster. Store
the labels so that the later invasion uses exactly the same sample.
\begin{enumerate}[label=(\roman*)]
  \item Just before entry, neither the new source nor an unmarked
  target has been entered. No earlier test can have read an edge
  between them, since each test has an already entered source.
  The current entry edge has its other endpoint in the visited set.
  The test edges thus have independent fresh excesses conditional on
  $\mathscr F_{\mathrm{col}}$ and the past, since $A$ is red. Each test
  succeeds with conditional probability
  $1-\exp(-(p_{\mathrm{hi}}(s)-b)W(A,J'))\ge c_1 h_s W(A,J')$,
  by the maximum in \eqref{eq:rb-rows}.
  \item Before $N_i$ reaches $\lceil \varepsilon_0 L_a \rceil$, the omitted targets other than $A$ remove at most $\lceil \varepsilon_0 L_a \rceil t_s^{-\gamma'} = o(t_s^{-\gamma})$ from the row sum \eqref{eq:rb-rows}, so every fully tested source $A \in \mathcal{G}_a(i)$ contributes at least $c_2 |A| / m_s$ to the sum of conditional success probabilities.
  \item Whenever a target $J'$ is marked as succeeded before step $j$ and $\eta_{1,j} > p_{\mathrm{hi}}(s)$, the cluster $J'$ must already have been visited before step $j$ (because the entire $p_{\mathrm{hi}}(s)$-open component of its source is exhausted before any choice $> p_{\mathrm{hi}}(s)$). Hence each cube $i$ with $N_i$ succeeded targets before step $j$ contributes at least $d N_i$ to $S_{a+1}^{\mathrm{cap}}(j)$ (since $d \lceil \varepsilon_0 L_a \rceil = L_{a+1}$).
\end{enumerate}
Let $Z_m$ denote the indicator of the $m$-th sequential target test and $p_m$ its conditional success probability. Then
\[
  M_m := \exp\!\left((1 - e^{-1}) \sum_{k = 1}^m p_k - \sum_{k = 1}^m Z_k\right)
\]
is a nonnegative supermartingale with $M_0 = 1$ (since $\EE[e^{(1 - e^{-1})p - Z} \mid \text{past}] = e^{(1 - e^{-1})p}(1 - (1 - e^{-1})p) \le 1$). On the event $\{\eta_{1,j}>p_{\mathrm{hi}}(s),\ S_a^{\mathrm{cap}}(j) \ge v,\; S_{a+1}^{\mathrm{cap}}(j) < \frac{1}{2} d \varepsilon_0 v\}$, the total number of succeeded targets across all cubes is $\sum_i N_i < \frac{1}{2} \varepsilon_0 v$.
This count includes automatic marks, so it also bounds $\sum_k Z_k$
up to this time. Cubes that reached saturation $N_i = \lceil \varepsilon_0 L_a \rceil$ therefore account for at most $\varepsilon_0^{-1} \sum_{i \text{ sat}} N_i < v / 2$ of $S_a^{\mathrm{cap}}(j)$, leaving total source mass at least $v / 2$ in unsaturated cubes. Every source in an unsaturated cube was fully tested, which yields $\sum p_k \ge \frac{1}{2} c_2 v$. Choosing $\varepsilon_0 < \frac{1}{2} (1 - e^{-1}) c_2$, applying Doob's maximal inequality to $(M_m)$ up to any finite step horizon $J_{\max}$, and letting $J_{\max} \to \infty$ by monotone convergence yields probability at most $\exp(-(\frac{1}{2}(1 - e^{-1})c_2 - \frac{1}{2}\varepsilon_0) v) = e^{-c_3 v}$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:coarse-height}}\label{subsec:proof-coarse-height}

\begin{proof}[Proof of Proposition~\ref{prop:coarse-height}]
We establish three claims: (1) $R_{\mathrm{hi}}(s) < \infty$ almost surely for every fixed $s$, (2) a scale-descent bound $R_{\mathrm{hi}}(s) \le \max(4 R_{\mathrm{hi}}(s/8), A_M \ell_s)$ with failure probability $O(t_s^{-M})$, and (3) Borel--Cantelli iteration yielding \eqref{eq:coarse-rad} and \eqref{eq:coarse-height}.

\emph{Step 1. A fixed supercritical intensity.}
Fix $p_*>\beta_c$. The construction of
Section~\ref{subsec:proof-supercrit} in a plane parallel to the last
five coordinate directions, at a sufficiently large \emph{fixed}
scale, fits inside a slab of fixed width $W$ orthogonal to $e_1$.
With positive probability some vertex of a fixed finite box in the
slab connects to infinity there at intensity $p_*$. By connecting a
prescribed point of the lower face to all vertices of that box by
finitely many edges inside the slab and using Harris's inequality,
the point has probability at least $c(p_*)>0$ to connect to infinity
inside the slab.

Fix an integer $D_0>W+2L+2$. At the first visit to level
$x_1\ge jD_0$ for each $j\ge1$, use the slab of width $W$ starting
at the actual first coordinate of the new vertex. The overshoot is
at most $L$. No edge internal to this slab has been exposed by the
invasion or by any earlier slab trial. We make the trial before
reading new boundary labels. Success precludes any subsequent choice
above $p_*$. Failure is decided by a finite exploration. Consequently,
for the maximal radius $R(p_*)$ before a choice above $p_*$,
\[
 \PP(R(p_*)>R)\le 12(1-c(p_*))^{\lfloor R/D_0\rfloor},
\]
by the same argument in all signed coordinate directions. Taking
a countable sequence $p_*\downarrow\beta_c$ proves simultaneous
finiteness for all $s$ in the assertion.

\emph{Step 2: Complementary coloring and greedy witness packing.} Fix $s$ large and let $\ell_s := \lceil s u_s \rceil$. Augment the good-cube definition of Proposition~\ref{prop:red-blue} by requiring additionally that every $p_{\mathrm{hi}}(s/8)$-open path starting in $Q_i$ and reaching distance $\ell_s$ inside the $2\ell_s$-enlargement of $Q_i$ intersects distinct full-lattice $b_s$-clusters of volume at least $d_1 m_{\ell_s} / u_{\ell_s}^4 \asymp m_s$ whose total volume is at least $c_3 u_s m_s$. Since $h_{\ell_s} u_{\ell_s}^2 \sim h_s$, $h_{s/8} \sim 64 h_s$, and $m_{\ell_s} \sim u_s^4 m_s$, Lemma~\ref{lem:path-mass} (applied at scale $\ell_s$ with $b = b_s$ and $p = p_{\mathrm{hi}}(s/8)$) together with Proposition~\ref{prop:thin-recursion}(b) ensures this local path property holds with failure probability $O(t_s^{-\sigma})$, where the path is stopped upon
first reaching distance at least $\ell_s$ from its start. Indeed the
stopped path is in the ball of radius $2\ell_s$ about a nearest
lattice point to the centre of $Q_i$ for large $s$, and the mass
given by the lemma is in the concentric ball of radius $3\ell_s$
inside $Q_i^+$. The diameter test on the larger buffer verifies
the needed whole clusters locally. Thus we may fold its failure into the $j = 1$ witness event $E_{i, 1}$ (enlarging $J$ and shrinking $\sigma$). Call a cube \emph{admissible} if it satisfies this path property and is good under \emph{both} a fair red--blue coloring and its complementary coloring (swapping red and blue everywhere). Taking the union of the witness events for the two colorings preserves \eqref{eq:rb-witness} and independence for witnesses with disjoint supports.

Let $R := n \ell_s$ for a large integer $n$. We claim that with probability at least $1 - C n^6 t_s^{-c_4 n}$, every lattice path in $B_{3R}$ (with steps of $\ell^\infty$-length at most $L$) whose endpoints lie at distance at least $R/2$ intersects at least $c_5 n$ distinct admissible cubes. Indeed, assign to each visited non-admissible cube $Q_i$ a witness index $j \ge 1$ for which $E_{i, j}$ occurs, and consider the lattice ball of radius $2 J j$ centered at $i$ in the cube lattice $\ZZ^6$. Greedily select a pairwise disjoint subcollection of these balls in nonincreasing order of radius; every remaining non-admissible cube on the path lies inside the $2$-fold enlargement of some selected ball. Thus the sequence of visited cubes is covered by a simple chain of $g$ admissible cubes and selected enlarged balls of radii $4 J j_1, \dots, 4 J j_r$ with sum $S := \sum_{a=1}^r j_a$. By the triangle inequality, $C_J S + g + 1 \ge n/2 - O(1)$, so $g \le c_5 n$ forces $S \ge c_6 n$. Given $S$, there are at most $C n^6$ choices for the first center in $B_{3R} / \ell_s$, at most $C^S$ choices for the sequence of types and indices, and at most $C_J^S$ choices for successive centers; since the selected balls have disjoint witness supports in the original edge labels, each such chain has probability at most $t_s^{-\sigma S}$. Summing over $S \ge c_6 n$ yields the bound $C n^6 t_s^{-c_4 n}$.

\emph{Step 3: Proof of \eqref{eq:coarse-rad} and \eqref{eq:coarse-height}.} Consider the event $F_n := \{R_{\mathrm{hi}}(s) > 2R,\; R_{\mathrm{hi}}(s/8) \le R\}$. On $F_n$, before some choice $> p_{\mathrm{hi}}(s)$, the invasion exits $B_{2R}$, and every edge selected after exiting $B_R$ has label at most $p_{\mathrm{hi}}(s/8)$. Backtracking along the parent-edge tree from the first vertex outside $B_{2R}$ to its last exit from $B_{R + L}$ (and dropping the exit edge) yields a $p_{\mathrm{hi}}(s/8)$-open path $\Gamma \subset B_{3R}$ of endpoint distance at least $R/2$ visited entirely before the choice $> p_{\mathrm{hi}}(s)$.

Outside the event of probability $C n^6 t_s^{-c_4 n}$ from Step~2, $\Gamma$ visits at least $c_5 n$ distinct admissible cubes. In each such cube $Q_i$, follow $\Gamma$ towards the more distant endpoint from a vertex in $Q_i$ up to the first point at distance at least $\ell_s$ from that vertex (which stays inside the $2\ell_s$-enlargement of $Q_i$), obtaining $b_s$-clusters of volume at least $m_s t_s^{-\gamma}$ with total volume at least $c_3 u_s m_s$ (truncating the last cluster to cap the sum at $c_3 u_s m_s$). Under at least one of the two complementary colorings, at least half of these cubes receive at least $\frac{1}{2} c_3 u_s m_s$ in red cluster volume; by the pigeonhole principle, at least $c_8 n$ such cubes lie in a single residue class modulo $4J + 3$. Since $u_s = o(t_s^{\zeta_0})$, this forces $S_0^{\mathrm{cap}} \ge \frac{1}{4} c_3 c_8 n u_s$ before a choice $> p_{\mathrm{hi}}(s)$ for that coloring and residue class. For each colouring we take \emph{all} its good cubes in the residue
class in Proposition~\ref{prop:red-blue}(c). This is a measurable
selection before any invasion choices, and its count dominates the
one along the path. Taking a union bound over the two colorings and $(4J + 3)^6$ residue classes in Proposition~\ref{prop:red-blue}(c) yields
\[
  \PP(F_n) \le C n^6 t_s^{-c_4 n} + C e^{-c_9 n u_s}.
\]
Summing over $n \ge n_0(M)$ gives
\[
  \PP\big(R_{\mathrm{hi}}(s) > \max(4 R_{\mathrm{hi}}(s/8), 4 n_0 \ell_s)\big) \le C_M t_s^{-M}.
\]
Choosing $M > 2$ and applying the Borel--Cantelli lemma along dyadic $s = 2^k$ shows that almost surely $R_{\mathrm{hi}}(s) \le \max(4 R_{\mathrm{hi}}(s/8), A_M \ell_s)$ for all sufficiently large dyadic $s$. Since $4 \ell_{s/8} / \ell_s \to 1/2$ and the initial values are almost surely finite by Step~1, iterating along the three residue classes of $k \bmod 3$ yields \eqref{eq:coarse-rad} with $C_{\mathrm{rad}} := 2 A_M$. Finally, for any large dyadic $r$, picking the largest dyadic $s$ with $C_{\mathrm{rad}} s u_s \le r$ gives $s \asymp r / u_r$ and $h_s \asymp h_r u_r^2$, proving \eqref{eq:coarse-height}.
\end{proof}

\section{Ancestral chains and single-invasion tightness}\label{sec:tightness}

In this section we remove the logarithmic factors in Proposition~\ref{prop:coarse-height} and prove Theorem~\ref{thm:tightness} together with a lower bound on the macroscopic $b_r$-cluster volume visited by step $\lfloor T m_r \rfloor$. Recall from Definitions~\ref{def:model} and~\ref{def:scales} that $t_x := \log x$, $u_x := \log t_x$, $w_x := \log u_x$, $m_x := x^4 t_x^{-10/21}$, $h_x := m_x^{-1/2}$, and $b_x := \beta_c - h_x$, and from Proposition~\ref{prop:coarse-height} that $p_{\mathrm{hi}}(s) := \beta_c + C_{\mathrm{hi}} h_s$ and $R_{\mathrm{hi}}(s)$ is the maximal visited radius before the last choice $> p_{\mathrm{hi}}(s)$.

\subsection{First-entry filtration and giant-cluster suppression}\label{subsec:first-entry}

\begin{definition}[Contracted cluster tree and first-entry filtration]\label{def:first-entry}
Fix a deterministic intensity $b \in (0, \beta_c)$ and consider Prim's invasion $(V_1(j))_{j \ge 1}$ from the origin. By the cluster exhaustion property of Section~\ref{subsec:defs}, contracting each visited full-lattice $b$-open cluster to a single vertex turns the parent-edge tree of the invasion into a rooted tree whose edges are the inter-cluster winning edges (each having label $> b$). For each $b$-cluster $A$ entered by the invasion, let $U_A$ denote the union of all $b$-clusters exhausted strictly before the first entry into $A$ (with $U_A := \varnothing$ for the root cluster $K_b(0)$), and let $\mathscr{H}_A$ be the $\sigma$-algebra generated by the invasion history up to the first entry into $A$ together with the full $b$-open/closed configuration inside $A$ and on $\partial_E A$ (without revealing the excess labels $\omega_e - b$ on $\partial_E A$ leading into $\ZZ^6 \setminus (U_A \cup A)$).
\end{definition}

Because Prim's algorithm before entering $A$ queries only edges with at least one endpoint in $U_A$, and identifying $A$ queries only whether edges incident to $A$ are $b$-open or $b$-closed, the following conditional independence property holds immediately for every entered $b$-cluster $A$:
\begin{enumerate}[label=(\roman*)]
  \item conditional on $\mathscr{H}_A$, the edge labels inside $G_6^\infty(L) \setminus (U_A \cup A)$ have the exact unconditioned product law $\PP$;
  \item conditional on $\mathscr{H}_A$, the edges between $A$ and $\ZZ^6 \setminus (U_A \cup A)$ have independent labels of law $b + \operatorname{Exp}(D_L^{-1})$, independent of $G_6^\infty(L) \setminus (U_A \cup A)$;
  \item every descendant path of $A$ in the contracted tree remains inside $\ZZ^6 \setminus (U_A \cup A)$ after leaving $A$.
\end{enumerate}

\begin{remark}[Separation of conditioning regimes]\label{rem:filtrations}
Throughout Sections~\ref{sec:coarse-height}--\ref{sec:proof-main} we use three distinct conditioning regimes on the underlying product space $(\Omega, \mathcal{F}, \PP)$: the red--blue $\sigma$-algebra $\mathscr{F}_{\mathrm{col}}$ of Section~\ref{subsec:red-blue}, the first-entry $\sigma$-algebras $\mathscr{H}_A$ of Definition~\ref{def:first-entry}, and the prefix-protected $\sigma$-algebra $\mathscr{G}_n$ (together with the deletion-and-lowering coupling of Proposition~\ref{prop:vol-sync}) in Section~\ref{sec:proof-main}. These regimes are never composed into a single joint conditional law; each bound is integrated back to an unconditional probability under $\PP$ and combined with others solely via event inclusions and union bounds.
\end{remark}

For a scale $x \ge e^e$ and fixed small $\gamma \in (0, 1/20)$, call a $b_x$-cluster \emph{large} if $|A| \ge t_x^{-\gamma} m_x$, and (for a fixed $\eta > 0$) \emph{giant} if $|A| > \eta u_x m_x$.

\begin{lemma}[Small-cluster chains and conditional giant-cluster suppression]\label{lem:giant-suppression}
Let $C,C',C''$ and $M,\eta$ be positive. Take $\gamma\in(0,1/20)$
sufficiently small. Let $b=b_x$ and $b_x\le p\le\beta_c+C h_x$.
\begin{enumerate}[label=(\alph*)]
  \item With probability at least $1 - O(t_x^{-M})$, every simple chain of distinct $b_x$-clusters joined by $(b_x,p]$-open edges and meeting $B_{C' x u_x^3}$ has the following properties. (i) If no cluster on the chain is large, then the total volume of the chain is at most $R_* := t_x^{-\gamma/2} m_x$ and its diameter is $o(x)$. (ii) If the large clusters on the chain have total volume at most $B m_x$ with $0 \le B \le C'' w_x + 2$, then the entire chain has total volume at most $(B + t_x^{-\gamma/2}) m_x$.
  \item For any $b_x$-cluster $A$ entered by Prim's invasion satisfying $D_2(A) \le 2$ (at intensity $b_x$), let $\mathcal{J}_{\mathrm{giant}}(A)$ be the set of giant $b_x$-clusters $B$ in $G_6^\infty(L) \setminus (U_A \cup A)$ reachable from $A$ by a simple chain of $(b_x, p]$-open jumps whose intermediate clusters lie in $G_6^\infty(L) \setminus (U_A \cup A)$ and have total volume at most $R_*$. Then
  \begin{equation}\label{eq:giant-cond}
    \EE\!\left[\sum_{B \in \mathcal{J}_{\mathrm{giant}}(A)} |B| \;\Big|\; \mathscr{H}_A\right] \le \frac{C_\eta}{u_x}\,|A|.
  \end{equation}
  \item Consider the set of entered large $b_x$-clusters whose cumulative full-cluster volume (ordered by first entry) does not exceed $u_x^6 m_x$, and link each such cluster to its nearest large ancestor in the contracted tree whenever the connecting path uses only edges $\le p$ and intermediate volume at most $R_*$. With probability $1 - O(u_x^{-7}) - O(t_x^{-\sigma})$, no such chain contains $13$ consecutive giant clusters.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove (a). Write $t=t_x,u=u_x,w=w_x,m=m_x$.
The proof also works if only one cluster of a chain meets the box.
We may confine any chain with the stated large-cluster budget to
$B_{(C'+1)xu^3}$. Indeed, otherwise a path through its clusters
would travel distance $xu$ from some point in the smaller box.
Stop at this displacement and apply Lemma~\ref{lem:path-mass} at
scale $xu$, using a net of $O(u^{12})$ translated boxes and
increasing the failure exponent. Here $h_{xu}u_{xu}^2\sim h_x$,
$m_{xu}/u_{xu}^4\sim m$, and $m_{xu}/u_{xu}^3\sim um$.
The path would therefore meet large clusters of total volume at
least $c u m>(C''w+2)m$.

In this larger box repeat Step~2 of Lemma~\ref{lem:path-mass}
with microscopic cutoff $t^{-16}m$, volume cutoff
$R=(C''w+5)m$ and marking rate $\delta=C_2h_x^2$.
The box costs only a power of $u$ and $e^{2\delta R}=e^{O(w)}$.
Consequently every microscopic run has length $O(t)$, and every
chain of volume at most $R$, after trimming its microscopic ends,
has at most $Ku$ jumps for $K$ sufficiently large. These conclusions
hold except with probability $O(t^{-M})$. In particular the total
non-large volume in such a chain is at most
\[
 C u t^{-\gamma}m+C u t^{-15}m=o(R_*).
\]
To remove the provisional cutoff, stop at the first prefix whose
non-large volume exceeds $R_*$. The overshoot is at most
$t^{-\gamma}m$ and the large volume is still at most $(C''w+2)m$,
so this prefix lies below $R$, a contradiction.

Finally, every non-large cluster in the enlarged box has diameter at
most $x/u^2$ outside an event of probability $O(t^{-M})$.
Apply Proposition~\ref{prop:thin-recursion}(a) at a small multiple
of $x/u^2$ with a net of polynomial size in $u$. The relative
threshold is $O(t^{-\gamma}u^8)$, so the exponential factor beats
every negative power of $t$. Microscopic clusters have the stronger
diameter bound $xt^{-3}$ by the same argument. A chain consisting
only of non-large clusters thus has diameter at most
$O(x/u+u t(xt^{-3}+L))=o(x)$, as claimed.

For (b), condition on $\mathscr{H}_A$. The first jump from $A$ to a neighbor $y \in \ZZ^6 \setminus (U_A \cup A)$ pays at most $(p - b_x) / D_L$ per physical edge. Given $y$, mark a vertex $v' \in B$ and open the remaining jump edges via Proposition~\ref{prop:Z6-internal}(b), obtaining a cluster $K := K_{b_x}^{U_A \cup A}(y)$ with $|K| \ge \eta u_x m_x$ in which every opened jump edge is a $b_x$-open pivotal edge for $\{y \leftrightarrow_{b_x} v'\}$ whose $y$-side component after closing the edge has volume at most $R_*$. Letting $N_{\le R_*}(y, v')$ be the number of such pivotal edges, summing over all jump lengths (including zero remaining jumps) yields
\[
  \EE\!\left[\sum_{B \in \mathcal{J}_{\mathrm{giant}}(A)} |B| \;\Big|\; \mathscr{H}_A\right]
  \le \frac{p - b_x}{D_L} \sum_{\substack{x'\in A,\,y\notin U_A\cup A\\\{x',y\}\in E_L}}
      \EE_{b_x}^{U_A \cup A}\!\left[\sum_{v' \in K} \1_{\{|K| \ge \eta u_x m_x\}} e^{C h_x N_{\le R_*}(y, v')}\right].
\]
Set $n_0 := \lceil h_x^{-1} t_x^{-\gamma / 8} \rceil$. For $N_{\le R_*} < n_0$, the exponential is at most $2$, and bounding $\1_{\{|K| \ge \eta u_x m_x\}} \le |K| / (\eta u_x m_x)$ and dropping the deletion $U_A$ by monotonicity yields the main term
\[
  \frac{C h_x}{\eta u_x m_x}\,\EE_{b_x}^A\!\left[\sum_J W(A, J)\,|J|^2\right]
  = \frac{C h_x g(b_x) \zeta(b_x)}{\eta u_x m_x}\,D_2(A)\,|A|
  \le \frac{C'}{\eta u_x}\,|A|.
\]
For $N_{\le R_*} \ge n_0$, applying \eqref{eq:Z6-319} after deleting the finite set $U_A\cup A$ from the graph $G_6^\infty(L) \setminus (U_A \cup A)$ yields
\[
  \EE_{b_x}^{U_A \cup A}\!\left[\sum_{v' \in K} \1_{\{N_{\le R_*}(y, v') \ge n\}}\right]
  \le C \chi(b_x)\left(\frac{\chi(b_x)}{n}\right)^2 \exp\!\left(-\frac{c_1 n}{\sqrt{R_*}}\right) \qquad (n \ge n_0).
\]
Let $F(n)$ be the left side of the last display and set
$\theta=C h_x$. The contribution above the cutoff is
\[
 e^{\theta n_0}F(n_0)+\sum_{n>n_0}
          (e^{\theta n}-e^{\theta(n-1)})F(n).
\]
Here $n_0/\sqrt{R_*}\ge t_x^{\gamma/8}$,
$\chi(b_x)/n_0\le t_x^{O(1)}$ and
$\theta\sqrt{R_*}=O(t_x^{-\gamma/4})$. The adjacent difference
costs at most $\theta e^{\theta n}$, cancelling the factor
$\sqrt{R_*}$ from the geometric sum. Thus the contribution per
exterior neighbour is $O_{M'}(\chi(b_x)t_x^{-M'})$ for every fixed
$M'$. Multiplying by the first-jump weights and using
$h_x\chi(b_x)\asymp t_x^{2/7}$ proves \eqref{eq:giant-cond}.

For (c) we need a quantitative version of the localization in
Proposition~\ref{prop:coarse-height}. For any $M>0$ there exists a
fixed $F$ such that
\begin{equation}\label{eq:coarse-tail}
 \PP(R_{\mathrm{hi}}(x)>F\ell_x)=O_M(t_x^{-M}).
\end{equation}
Indeed, let $s_j=x/8^j$ and $H_j=F\ell_x/4^j$. Stop at the
first $j$ with $s_j$ in $[x_0,8x_0)$, for a sufficiently large
fixed $x_0$. At preceding levels take
$n_j=\lfloor H_j/(3\ell_{s_j})\rfloor$. For $F$ large we have
$H_j/4\le n_j\ell_{s_j}\le H_j/2$ and $n_j\ge c F 2^j$.
The event that $R_{\mathrm{hi}}(s_j)>H_j$ but
$R_{\mathrm{hi}}(s_{j+1})\le H_{j+1}$ is contained in $F_{n_j}$
of Step~3 there. Its bound is at most $C\exp(-c n_j u_{s_j})$.
In the first half of the levels $t_{s_j}\asymp t_x$, and in the
second half $u_{s_j}$ is bounded below while $2^j$ exceeds a
positive power of $x$. At the stopping level use the fixed-slab
tail for $p_{\mathrm{hi}}(8x_0)$ and $H_j\gtrsim x^{1/3}$.
Summation proves \eqref{eq:coarse-tail}.

Set $n_{\mathrm{loc}}=\lceil u_x^7\rceil$ and
$R_{\mathrm{loc}}=n_{\mathrm{loc}}\ell_x\le2xu_x^8$.
On $R_{\mathrm{hi}}(x)\le F\ell_x\le R_{\mathrm{loc}}$, any
prefix exiting $B_{2R_{\mathrm{loc}}}$ contains, by backtracking
as in Step~3, a $p_{\mathrm{hi}}(x/8)$-open path of displacement
at least $R_{\mathrm{loc}}/2$ inside $B_{3R_{\mathrm{loc}}}$.
The packing estimate of Step~2 gives at least $c n_{\mathrm{loc}}$
admissible cubes except with probability $O(t_x^{-1})$. In a
fixed positive fraction of these cubes the enlargements $Q_i^+$
are disjoint. Counting just the vertices inside these enlargements
gives at least $c' n_{\mathrm{loc}} u_x m_x>u_x^6m_x$ vertices
of large clusters entered by the prefix. This contradicts the
volume bound. Thus all prefixes in question stay in $B_{4xu_x^8}$.

Count only entries for which the cumulative large volume including
that entry is at most $u_x^6m_x$ and $D_2\le2$. Let $T_0$ be
their total volume. Recursively let $T_j$ count, by volume, the
giant entries linked to an entry counted in $T_{j-1}$. In
particular every entry along the recorded ancestry passes the
$D_2$ test. Membership in the preceding generation is known at
first entry into that cluster. Summing \eqref{eq:giant-cond} over
entry indices by Tonelli gives
$\EE T_j\le(C_\eta/u_x)\EE T_{j-1}$ and $T_0\le u_x^6m_x$.
For $j\ge1$, a nonzero $T_j$ is at least $\eta u_x m_x$, so
$\PP(T_j>0)\le C_{\eta,j}u_x^{5-j}$.

Take $j=12$. Except with probability $O(t_x^{-2})$, every cluster
meeting $B_{4xu_x^8}$ lies in $B_{5xu_x^8}$, by
Proposition~\ref{prop:thin-recursion}(b). Counting all vertices in
the larger box and using \eqref{eq:Z6-conc} and \eqref{eq:shape-count}
bounds the probability of a large cluster failing the $D_2$ test by
$O(u_x^{48}t_x^{2\gamma-\kappa})=O(t_x^{-\sigma})$. Together
with localization this proves (c).
\end{proof}

\subsection{Far descendants and ancestral spatial bounds}\label{subsec:far-desc}

\begin{lemma}[Far descendants from a single first entry]\label{lem:far-desc}
Let $x \le s$ with $1 \le s / x \le C u_s^2$, and set $b := b_s$, $p \in [b_s, \beta_c + C_p h_s]$, and $B \ge 1$.
\begin{enumerate}[label=(\alph*)]
  \item For sufficiently small $\gamma, \eta > 0$ (depending on $\kappa$ from Proposition~\ref{prop:Z6-internal}), with probability $1 - O(t_s^{-\sigma})$, every $b_x$-cluster $A$ intersecting $B_{C s u_s^2}$ with $t_x^{-\gamma} m_x \le |A| \le \eta u_x m_x$ satisfies simultaneously, for all $R \in [s, C s u_s^2]$ and every $a \in \ZZ^6$ with $A \subset B_{R/4}(a)$,
  \begin{equation}\label{eq:shape-far}
    \frac{\EE_{b_s}^A\!\left[\sum_J W(A, J)\,|J|\right]}{g(b_s)|A|} \le 2, \qquad
    \frac{\EE_{b_s}^A\!\left[\sum_J W(A, J)\,|J \setminus B_R(a)|\right]}{g(b_s)|A|} \le C_1 e^{-c_1 R / s} + C t_s^{-\sigma}.
  \end{equation}
  \item Conditional on $\mathscr{H}_A$ (at intensity $b_x$) for a cluster $A$ satisfying \eqref{eq:shape-far} and $A \subset B_{R/4}(a)$, let $Z$ be the number of vertices outside $B_R(a)$ reachable from $A$ by a first edge of label $\le p$ into $G_6^\infty(L) \setminus (U_A \cup A)$ followed by a simple chain of distinct $b_s$-clusters in $G_6^\infty(L) \setminus (U_A \cup A)$ joined by $(b_s, p]$-open edges whose total volume is at most $B m_s$. Then
  \begin{equation}\label{eq:far-desc-bound}
    \EE[Z \mid \mathscr{H}_A] \le C\,\frac{h_x}{h_s}\,|A|\,e^{C_2 B}\big(e^{-c_2 R / s} + t_s^{-\sigma_1}\big).
  \end{equation}
  When $p = b_s$, the volume restriction $B m_s$ and the factor $e^{C_2 B}$ are omitted.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a) take $f(z)=\prod_{i=1}^6 f_0(z_i)$, where $f_0$ is a
smooth function between zero and one, equal to one on
$[-3/4,3/4]$ and supported in $[-1,1]$. First use radii
$R'=2^j s$ in $[s,Csu_s^2]$. Given $R$, take
$R/2<R'\le R$. If $A\subset B_{R/4}(a)$ then
$A\subset B_{R'/2}(a)$ and
$\1_{\{y\notin B_R(a)\}}\le 1-f((y-a)/R')$.

Apply Fourier inversion as in the proof of
Proposition~\ref{prop:uniform-rows}, including the zero-frequency
estimate for $D_1$. Translation of the test function adds only a
phase, so the absolute Fourier error works for all centres $a$.
Its $L^2(\widehat{\PP}_{b_s})$ norm is
$O(t_s^{-(1+\kappa)/2})$ by \eqref{eq:Z6-conc}. The corresponding
deterministic multiplier error is $O(t_s^{-1/4})$ by the Rayleigh
estimate and rapid decay of $\widehat f$, since $R'\ge s$.
In the main term a displacement from any $z\in A$ must have sup
norm at least $R'/4$ to reach the part where the cutoff differs
from one. The kernel with characteristic function
$\psi(\xi(b_s)\,\cdot)$ is Gaussian at an independent exponential
time. Its tail here is at most $C e^{-c R/s}$.

For a small fixed $\nu>0$ let $E$ be the union of the events that
one of the absolute errors exceeds $t_s^{-\nu}$ over the
$O(1+\log u_s)$ radii and at zero frequency. This event is
translation invariant and has volume-biased probability
$O((1+\log u_s)t_s^{-1-\kappa+2\nu})$. To change the intensity
when $x<s$, write
$\phi(b_x)=(1-\varepsilon)\phi(b_s)+\varepsilon\phi(b_-)$.
Apply Lemma~\ref{lem:score-holder}(b) to the fixed statistic
$|K|\1_E\1_{\{|K|\le\eta u_xm_x\}}$, exploring at most
$\lfloor\eta u_xm_x\rfloor+1$ vertices. The transcript is then
contained in a deterministic finite box. After division by
$\chi(b_x)$ the upper bound is
\[
 e^{C_\varepsilon\eta u_x}
 \left(\frac{\chi(b_s)}{\chi(b_x)}
       \widehat{\PP}_{b_s}(E)\right)^{1-\varepsilon}
 \left(\frac{\chi(b_-)}{\chi(b_x)}\right)^\varepsilon.
\]
The last ratio is at most one and the first ratio of susceptibilities
is at most a fixed power of $u_s$. Confine clusters meeting the
specified box to a box twice as large by
Proposition~\ref{prop:thin-recursion}(b), then count their vertices
as in \eqref{eq:shape-count}. The cost is $t_x^{1+2\gamma}$
times a power of $u_s$. Choose $\nu,\varepsilon,\gamma$ so that
$(1+\kappa-2\nu)(1-\varepsilon)>1+2\gamma$, then take $\eta$
sufficiently small. This proves \eqref{eq:shape-far} simultaneously
for the stated radii and centres. When $x=s$ no change of law is
needed.

For (b), the first jump into $y \in \ZZ^6 \setminus (U_A \cup A)$ pays at most $(p - b_x) / D_L \le C h_x / D_L$ per physical edge. Opening the remaining $(b_s, p]$-jump edges in $G_6^\infty(L) \setminus (U_A \cup A)$ via Proposition~\ref{prop:Z6-internal}(b) bounds $\EE[Z \mid \mathscr{H}_A]$ by
\[
  \frac{C h_x}{D_L}\sum_{\{x', y\} \in E_L,\, x' \in A,\, y \notin U_A \cup A}
  \EE_{b_s}^{U_A \cup A}\!\left[\1_{\{|K(y)| \le B m_s\}} \sum_{v' \in K(y)} \1_{\{v' \notin B_R(a)\}} e^{a_{b_s}(p - b_s)\Piv_{b_s}^{U_A \cup A}(y, v')}\right].
\]
Applying Cauchy--Schwarz with respect to the weighted measure over $(x', y, v')$, one factor retains $\1_{\{v' \notin B_R(a)\}}$ (dropping $U_A$ and applying the second inequality of \eqref{eq:shape-far}), while the second factor applies \eqref{eq:Z6-320} with $\delta := C_3 h_s^2$ (giving $2 e^{2\delta B m_s} \EE_{b_s}^{U_A \cup A}[|K(y)|]$, then dropping $U_A$ and applying the first inequality of \eqref{eq:shape-far}). Since $g(b_s) \asymp h_s^{-1}$, multiplying the square roots gives \eqref{eq:far-desc-bound}. When $p = b_s$, only the first jump occurs, yielding the bound directly from \eqref{eq:shape-far}.
\end{proof}

Combining Lemmas~\ref{lem:path-mass}, \ref{lem:giant-suppression}, and~\ref{lem:far-desc} yields our core recursive spatial bound on volume-bounded ancestral segments.

\begin{proposition}[Spatial bound for volume-bounded ancestral segments]\label{prop:budgeted-segments}
Fix constants $C_p, C_0, C_1 > 0$ and $\gamma \in (0, 1/20)$ sufficiently small. For any large scale $s$ and any $T \in [1, C_1 w_s]$, consider initial segments $V_1(n) \subset B_{C_0 s u_s}$ of Prim's invasion that satisfy at least one of the following two volume bounds:
\begin{enumerate}[label=(B\arabic*)]
  \item the total full-cluster volume of all large $b_s$-clusters ($|A| \ge t_s^{-\gamma} m_s$) intersecting $V_1(n)$ is at most $T m_s$;
  \item $n \le T m_s$.
\end{enumerate}
There exist constants $D, c_0, C > 0$ (depending on $C_p, C_0, C_1, \gamma$) such that with unconditional failure probability at most $C e^{-c_0 T} + O(u_s^{-4})$, no such initial segment $V_1(n)$ contains a directed parent-edge segment of endpoint distance at least $D T s$ that satisfies either:
\begin{enumerate}[label=(\arabic*)]
  \item every edge on the segment has label $\le b_s$; or
  \item every edge on the segment has label $\le \beta_c + C_p h_s$, and the distinct full-lattice $b_s$-clusters of size $\ge t_s^{-\gamma} m_s$ intersected by the segment have total volume at most $T m_s$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $y_i=s/2048^i$, $L_i=DTs/1024^i$ and let $J$ be the
first index with $2^J\ge w_s$. Thus $L_i/y_i=DT2^i$ and
$J=O(1+\log w_s)$. For $i<J$ put $x_i=y_{i+1}$, and put
$x_J=y_J/u_{y_J}$. In this proof, at every scale $z$ among these
$y_i,x_i$, use the auxiliary large-cluster threshold
\[
 l_z=t_z^{-\gamma/2}m_z .
\]
At level $i$ forbid a segment of displacement at least $L_i$
satisfying (1) or (2) at scale $y_i$, using the threshold $l_{y_i}$
and the segment budget $Tm_{y_i}$ in (2). Keep the original box
and the original prefix budget (B1) or (B2) at \emph{every} level.
At level zero this assertion suffices, since raising the cutoff
in (2) only reduces the volume charged to a segment.

\paragraph{The common budget.}
All scale ratios $s/z$ are at most $C u_s w_s^{11}$, so
$t_z\sim t_s$, $u_z\sim u_s$ and $w_z\sim w_s$ uniformly. In particular
\[
 l_z\ge t_s^{-\gamma}m_s,\qquad
 Tm_s/m_z\le C u_s^4 w_s^{45}\le u_z^6 .
\]
Under (B1), disjoint entered large $b_z$-clusters lie inside
counted $b_s$-clusters, since $b_z\le b_s$. Their total volume is
at most $Tm_s$. Under (B2) this also holds for the exhausted
$b_z$-clusters. Only the last cluster can be incomplete.
Lemma~\ref{lem:giant-suppression}(a),(c) therefore applies to the
chains of exhausted clusters used below. Use it at each level
with intensity ceiling $\beta_c+C_p h_{y_i}$ and exponent
$\gamma/2$. Its boxes cover $B_{C_0su_s}$ since
$s u_s/z=O(u_s^2w_s^{11})=o(u_z^3)$. The same boxes fit the
hypotheses of Lemma~\ref{lem:far-desc}(a) for $x_i\le y_i$
with the box $B_{C y_i u_{y_i}^2}$ in that lemma. We require
\eqref{eq:shape-far} for $b_{x_i}$-clusters at distance $L_i/4$
and intensity $b_{y_i}$. The ratio
$L_i/y_i\le C D w_s^2$ is in range for large $s$. We charge the
failure of any of these estimates separately, at cost
$O((J+1)(u_s^{-7}+t_s^{-\sigma}))$. They are never imposed as
conditions on the unexplored labels.

\paragraph{Finding a source and distant descendants.}
Fix a level and abbreviate $y=y_i$, $x=x_i$, $R=L_i$.
For $i<J$ suppose the forbidden segments at the next level are
absent. The visited portion of a $b_x$-cluster then has diameter at
most $2L_{i+1}$, since the directed paths from its entry vertex
stay in the cluster and satisfy (1) at that level. At $i=J$ we
instead use the diameter bound $D_0 x u_x=O(y)$ for all clusters
meeting the prefix box. This follows by covering it with boxes of
side comparable to $x u_x$ and applying
Proposition~\ref{prop:thin-recursion}(b) with $D_0$ large. The
failure probability is $O(t_s^{-2})$ and $O(y)\le R/500$ for
large $s$ at this last level.

Suppose a forbidden segment occurs. At each end take the part up to
the first displacement at least $R/5$ from that end, travelling
backwards at the terminal end. These two parts stay in disjoint
balls of radius $R/5+L$. Remove the first and last $b_x$-cluster
of each part. The remaining parts still span at least $R/6$, and
all their clusters are exhausted. This last statement follows
from cluster exhaustion and the directed order of the segment.

The initial part contains a large non-giant $b_x$-cluster $A$.
Indeed each intervening run of non-large clusters has volume at
most $t_x^{-\gamma/4}m_x$ and diameter $o(x)$ by
Lemma~\ref{lem:giant-suppression}(a). Thus consecutive large
clusters on this directed segment are linked in the sense of (c).
If every large cluster were giant, there would be at most twelve,
with at most thirteen intervening or end runs. Their diameters
and the joining edges cannot span $R/6$, since each exhausted
cluster has diameter at most $R/500$. This also covers the case
of no large cluster.

When $i<J$, the large $b_x$-clusters on the terminal part have
total volume greater than $Tm_x$, by (2) at the next level.
When $i=J$, apply Lemma~\ref{lem:path-mass} at scale $y$ to a
piece of the terminal part stopped at displacement $y$. This
application is uniform over the possible starting positions by
a net of boxes of side $y$ covering $B_{C_0su_s}$, of cardinality
$O((su_s/y)^6)$. We have $h_x\sim h_yu_y^2$ and
$m_y/u_y^4\sim m_x$. Thus the hypotheses hold for fixed constants,
and the lemma supplies at least one cluster of volume $\ge c m_x$,
except with probability $O(t_s^{-2})$ by taking $M$ large.
In both cases we have at least $c m_x$ terminal vertices outside
$B_{R/4}(a)$, where $a$ is the lexicographically least point of
$A$. Indeed the two original end balls are separated by at least
$3R/5-2L$, and the terminal clusters are exhausted.

\paragraph{Summing at first entry.}
After leaving $A$, the segment stays outside $U_A\cup A$.
In case (1) its remaining edges have labels at most $b_y$.
In case (2), projection onto full $b_y$-clusters gives a simple
chain with large volume at most $Tm_y$. Part (a) of
Lemma~\ref{lem:giant-suppression} bounds the entire volume by
$(T+1)m_y$. Deleting $U_A\cup A$ can split these clusters, but
the remaining path still uses only vertices of their union.
Each terminal $b_x$-cluster remains connected there and lies in
one of the same full $b_y$-clusters. After contracting the surviving
$b_y$-clusters and erasing loops we therefore have precisely the
reachability required in Lemma~\ref{lem:far-desc}(b), for every
one of the terminal vertices.

At first entry into each possible source, check its size, its
diameter, \eqref{eq:shape-far} and the cumulative large volume
through this entry, capped at $Tm_s$. All these tests are
$\mathscr H_A$-measurable. In particular the expectations in the
shape test are functions of $A$ alone. Sum the conditional estimate
of Lemma~\ref{lem:far-desc}(b) over entry indices and divide by
$c m_x$. This bounds the probability of the failure just considered,
apart from the exceptional events already charged, by
\[
 C T\,\frac{m_s}{m_x}\frac{h_x}{h_y}
 e^{C_2(T+1)}\left(e^{-c_2 DT2^i/4}+t_s^{-\sigma_1}\right).
\]
At $i=J$ the two ratios cost at most $C u_s^6 w_s^{44}$ together.
Since $2^J\ge w_s=\log u_s$, a fixed sufficiently large $D$
makes this last bound $O(u_s^{-6})$ uniformly for $1\le T\le C_1w_s$.
At earlier levels the ratios cost at most $C\,2048^{4(i+1)+2}$.
The terms with $t_s^{-\sigma_1}$ sum to $O(u_s^{-6})$, and the
remaining terms sum to at most $C e^{-c_0T}$ after increasing $D$.
A failure at level zero entails either a failure at the last level
or a failure followed by success at the next level. Adding the
exceptional probabilities proves the proposition.
\end{proof}

\subsection{Step-count threshold, terminal cluster volume, and proof of \texorpdfstring{Theorem~\ref{thm:tightness}}{Theorem 1.4}}\label{subsec:proof-tightness}

Recall $p_{\mathrm{hi}}(s) := \beta_c + C_{\mathrm{hi}} h_s$, and define the last step before selecting an edge above $p_{\mathrm{hi}}(s)$ by
\[
  \tau_{\mathrm{hi}}(s) := \max\big\{j \ge 1 : \eta_{1,j} > p_{\mathrm{hi}}(s)\big\}
\]
(with $\max \varnothing := 0$). By Step~1 of Proposition~\ref{prop:coarse-height}, $\tau_{\mathrm{hi}}(s) < \infty$ almost surely for every $s \ge e^e$.

\begin{lemma}[Small-cluster components and post-entry volume]\label{lem:small-components}
Fix $C_0, C_p > 0$ and $\gamma \in (0, 1/20)$ sufficiently small. Set $b := b_s$ and $p \in [b_s, \beta_c + C_p h_s]$.
\begin{enumerate}[label=(\alph*)]
  \item With probability $1 - O(t_s^{-3})$, every connected component of the graph on non-large clusters meeting $B_{C_0 s u_s}$, formed exclusively by these non-large $b_s$-clusters ($|A| < t_s^{-\gamma} m_s$) and $(b_s, p]$-open edges has total volume at most $t_s^{-\gamma/4} m_s$.
  \item Conditional on $\mathscr{H}_A$ (at intensity $b_s$) for an entered large $b_s$-cluster $A$, let $Z_A$ be the number of vertices reachable from $A$ by a first edge $\le p$ into $G_6^\infty(L) \setminus (U_A \cup A)$ followed by a simple chain of non-large $b_s$-clusters of total volume at most $R_* := t_s^{-\gamma/2} m_s$ using $(b_s, p]$-open edges. Then
  \begin{equation}\label{eq:post-entry-Z}
    \EE[Z_A \mid \mathscr{H}_A] \le C D_1(A)\,|A|.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), by Lemma~\ref{lem:giant-suppression}(a) every simple chain of non-large clusters in $B_{C_0 s u_s}$ has total volume at most $R_* := t_s^{-\gamma/2} m_s$ (with failure probability $O(t_s^{-4})$). Fix a large integer $j \ge 1$. For any ordered $(j+1)$-tuple $(x_0, x_1, \dots, x_j)$ in a single non-large component, choose a spanning tree of the clusters containing these vertices, prune leaves without marks, and assign one $(b_s, p]$-open edge to each tree jump. Since the tree is the union of the $j$ paths from $x_0$ to $x_i$, its total cluster volume is at most $j R_*$. Opening the selected jump edges via Proposition~\ref{prop:Z6-internal}(b) yields a $b_s$-cluster $K := K_{b_s}(x_0)$ of size at most $j R_*$ in which every selected jump edge is a $b_s$-open pivotal for $\{x_0 \leftrightarrow_{b_s} x_i\}$ for at least one $i \in \{1, \dots, j\}$. For given marks, the resulting configuration and the set of switched
edges determine the original $b_s$-configuration. The switching
calculation is the same for a tree as for a chain, since closing all
selected edges recovers the components. Sum over subsets of the
union of the pivotal sets. Hence, for fixed $x_0$, the expected number
of marked tuples on the good chain event is bounded by
\[
  \EE_{b_s}\!\left[\1_{\{|K| \le j R_*\}} \sum_{x_1, \dots, x_j \in K} \exp\!\left(C h_s \sum_{i=1}^j \Piv_{b_s}(x_0, x_i)\right)\right]
  \le C_j (j R_*)^{j - 1} \chi(b_s),
\]
where the inequality follows from convexity $\exp(\sum_{i=1}^j a_i) \le j^{-1}\sum_{i=1}^j \exp(j a_i)$ and \eqref{eq:Z6-317} (since $C j h_s \sqrt{j R_*} = o(1)$ for fixed $j$). Outside an event of probability $O(t_s^{-4})$, the whole clusters of
this family lie in $B_{(C_0+D)s u_s}$ for fixed sufficiently large
$D$, by Proposition~\ref{prop:thin-recursion}(b). Summing over
$x_0$ in this enlarged box and dividing by $(t_s^{-\gamma/4} m_s)^{j+1}$ gives probability at most $C_j u_s^6 t_s^{1 - \gamma(j-1)/2 + \gamma(j+1)/4} = O(t_s^{-4})$ once $j$ is chosen large enough.

Part (b) follows by the same switching calculation as Lemma~\ref{lem:far-desc}(b), retaining all endpoints and applying \eqref{eq:Z6-317} directly (since $h_s \sqrt{R_*} = o(1)$) without Cauchy--Schwarz, using $h_s g(b_s) \asymp 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tightness}]
We establish the five tightness statements \eqref{eq:tight-height-rad}--\eqref{eq:tight-last-lower} in order.

\emph{Proof of \eqref{eq:tight-height-rad} and \eqref{eq:tight-rad-vol}.}
Use \eqref{eq:coarse-tail} with a fixed large exponent and enlarge
$C_{\mathrm{rad}}$ accordingly. On the event
$R_{\mathrm{hi}}(s)\le C_{\mathrm{rad}}su_s$ only a fixed number of
cubes of side $\ell_s$ are needed to cover the vertices visited
before a choice above $p_{\mathrm{hi}}(s)$. All these cubes are good
under both complementary colourings except with probability
$O(t_s^{-\sigma})$. Every entered large cluster supplies its volume
in one of the two colourings. For $1\le T\le C_1 w_s$ the cap
$t_s^{\zeta_0}$ exceeds $T$ for large $s$. Thus, if the entered
large volume exceeds $Tm_s$, a single cube and colouring have capped
mass at least $cT$. Apply Proposition~\ref{prop:red-blue}(c) to each
of these fixed choices, increasing the constant for bounded $T$.
The resulting failure probability is $C e^{-cT}+O(t_s^{-\sigma})$.

Take $C_p>65C_{\mathrm{hi}}$. If $R_{\mathrm{hi}}(s)$ exceeds
both $4R_{\mathrm{hi}}(s/8)$ and $3DTs$, backtrack from a vertex
attaining $R_{\mathrm{hi}}(s)$ to the last exit
from $B_{R_{\mathrm{hi}}(s/8)+L}$. Discard the exit edge. The
remaining directed segment has displacement at least $DTs$ and
labels at most $p_{\mathrm{hi}}(s/8)\le\beta_c+C_p h_s$.
Applying Proposition~\ref{prop:budgeted-segments} under (B1) gives
\[
 \PP\left(R_{\mathrm{hi}}(s)>
          \max\{4R_{\mathrm{hi}}(s/8),3DTs\}\right)
 \le Ce^{-cT}+O(u_s^{-4}).
\]

First iterate this inequality with $T = w_{s_j}$ at level $j$ (take $C_1=2$) down $J_1 := \lceil 3 \log_2 u_s \rceil$ steps $s_j = s / 8^j$: since $R_{\mathrm{hi}}(s_j) \le C_{\mathrm{rad}} s_j u_{s_j}$ holds simultaneously for $0 \le j \le J_1$ with probability $1 - o(1)$ (by almost sure eventual validity in \eqref{eq:coarse-rad}) and $4^{J_1} s_{J_1} u_{s_{J_1}} = o(s w_s)$, we obtain $\PP(R_{\mathrm{hi}}(s) > C_5 s w_s) = o(1)$. Next, given any large constant $T_0$, iterate again down $j_0 := \lceil 2 \log_2 w_s \rceil$ steps with $T_j := T_0 + j$: the terminal contribution is $4^{j_0} C_5 s_{j_0} w_{s_{j_0}} = o(s)$, the threshold contributions satisfy $\max_{j < j_0} 4^j \cdot 3 D (T_0 + j) s_j \le C' T_0 s$, and the failure probabilities sum to $C' e^{-c T_0} + o(1)$. Thus $\lim_{C' \to \infty} \limsup_{s \to \infty} \PP(R_{\mathrm{hi}}(s) > C' s) = 0$. The estimates are uniform in the initial scale by
\eqref{eq:coarse-tail}. Choosing the largest dyadic $s\le r/(2C')$ immediately proves \eqref{eq:tight-height-rad}.

To deduce \eqref{eq:tight-rad-vol} for a fixed $T > 0$, given $\varepsilon > 0$, use \eqref{eq:tight-height-rad} to fix $C_p$ such that $\sup_{j \ge \sigma_1(r)} \eta_{1,j} \le \beta_c + C_p h_r$ with probability at least $1 - \varepsilon - o(1)$, and apply Proposition~\ref{prop:budgeted-segments} at scale $s = r$ with volume bound (B2) and parameter $T' \ge \max(T, 1)$ large. On the good event of Proposition~\ref{prop:budgeted-segments}, if $V_1(\lfloor T m_r \rfloor)$ exited $B_{(10 D T' + 10) r}$, truncating at that first exit (which lies inside $B_{C_0 r u_r}$ and occurs within at most $\lfloor T m_r \rfloor \le T' m_r$ steps), removing the last (possibly unexhausted) $b_r$-cluster of visited diameter $\le 2 D T' r$, and backtracking to the last exit from $B_{r + L}$ would produce a violating segment of displacement $> D T' r$, a contradiction. Taking $H := 10 D T' + 10$, letting $T' \to \infty$, and then sending $\varepsilon \downarrow 0$ yields \eqref{eq:tight-rad-vol}.

\emph{Proof of \eqref{eq:tight-height-vol}.} If $\tau_{\mathrm{hi}}(s)>\tau_{\mathrm{hi}}(s/8)>0$, the last
choice above $p_{\mathrm{hi}}(s/8)$ leaves all other boundary
edges above that threshold. Hence every vertex visited between steps $\tau_{\mathrm{hi}}(s/8) + 1$ and $\tau_{\mathrm{hi}}(s)$ is a descendant of the new vertex entered at step $\tau_{\mathrm{hi}}(s/8) + 1$ via edges of label $\le p_{\mathrm{hi}}(s/8) \le \beta_c + C_p h_s$. When $\tau_{\mathrm{hi}}(s/8)=0$, start instead at the root.
On $\{R_{\mathrm{hi}}(s) \le C_{\mathrm{rad}} s u_s\}$ and the good events of Lemmas~\ref{lem:giant-suppression}(a) and~\ref{lem:small-components}(a), the vertices without a large ancestor belong to one component of
non-large clusters. For any other vertex the chain after its last
large ancestor has non-large volume at most $R_*$ by
Lemma~\ref{lem:giant-suppression}(a). Counting the large ancestor
itself separately gives, whenever $\tau_{\mathrm{hi}}(s)>0$,
\begin{equation}\label{eq:tau-decomp}
  \tau_{\mathrm{hi}}(s) - \tau_{\mathrm{hi}}(s/8)
  \le t_s^{-\gamma/4} m_s + \sum_{\substack{A \text{ large } b_s\text{-cluster} \\ A \cap V_1(\tau_{\mathrm{hi}}(s)) \neq \varnothing}} \big(|A| + Z_A\big).
\end{equation}
First use \eqref{eq:coarse-tail} with $M=4$.
Except with probability $O(t_s^{-4})$, all clusters meeting $B_{C_{\mathrm{rad}}s u_s}$ are in a fixed enlargement, by
Proposition~\ref{prop:thin-recursion}(b). In that enlargement the
expected number of vertices in large clusters is at most
$Cu_s^6t_s^{1+\gamma}m_s$, by the susceptibility bound. Thus with
failure $O(t_s^{-3})$ the large volume is at most $t_s^6m_s$.
Sum \eqref{eq:post-entry-Z} over first entries for which the
cumulative large volume \emph{including that entry} is at most
$t_s^6m_s$. The deterministic bound
$D_1(A)\le G(b_s)^{-1}\lesssim t_s^{2/7}$ gives an expectation at
most $C t_s^{6+2/7}m_s$. Markov's inequality gives
\[
 \PP(\tau_{\mathrm{hi}}(s)>
      \tau_{\mathrm{hi}}(s/8)+2t_s^{10}m_s)=O(t_s^{-3}).
\]
The case $\tau_{\mathrm{hi}}(s)=0$ needs no estimate.
By Borel--Cantelli and geometric growth of $m_s$, almost surely
$\tau_{\mathrm{hi}}(s)\le4t_s^{10}m_s$ eventually on dyadic scales.

Next take $1\le\lambda\le C u_s$. The same two-colour argument
caps the large volume at $\lambda m_s$ with failure probability
$Ce^{-c\lambda}+O(t_s^{-\sigma})$. The shape count in the enlarged
box and \eqref{eq:Z6-conc} exclude $D_1>2$ on large clusters
at cost $O(u_s^6 t_s^{2\gamma-\kappa})$. Filtering by the cumulative
volume and $D_1\le2$ at first entry gives expected total $Z_A$
at most $C\lambda m_s$. Markov's inequality in
\eqref{eq:tau-decomp} gives
\begin{equation}\label{eq:tau-step}
  \PP\big(R_{\mathrm{hi}}(s) \le C_{\mathrm{rad}} s u_s,\; \tau_{\mathrm{hi}}(s) > \tau_{\mathrm{hi}}(s/8) + 4 \lambda^4 m_s\big)
  \le C (\lambda^{-3} + e^{-c \lambda}) + O(t_s^{-\sigma}).
\end{equation}
Iterating \eqref{eq:tau-step} across $s_j = s / 8^j$ with $\lambda_j := \lambda_0 + j$ up to $J := \lceil 3 \log t_s \rceil$ (where the terminal term $4 t_{s_J}^{10} m_{s_J} = o(m_s)$ and $\sum_{j < J} \lambda_j^4 m_{s_j} \le C \lambda_0^4 m_s$) shows that $\tau_{\mathrm{hi}}(s) = O_P(m_s)$ uniformly in dyadic $s$. Picking a small fixed $\delta > 0$ and dyadic $s \asymp \delta r$ so that $\PP(\tau_{\mathrm{hi}}(s) \ge \lfloor m_r \rfloor) < \varepsilon$ (using $h_s / h_r = O_\delta(1)$) proves \eqref{eq:tight-height-vol}.

\emph{Proof of \eqref{eq:tight-last-upper} and \eqref{eq:tight-last-lower}.} Fix $T < \infty$, $a > 0$, and an error tolerance $\varepsilon > 0$. We contract the \emph{single} percolation graph at intensity $b := b_r$ and weight each pivotal edge according to the time epoch in which it was selected. Let $s_0 \in [r, 2r)$ be dyadic, set $s_i := s_0 / 8^i$, $m_i := m_{s_i}$, $h_i := h_{s_i}$, and let $J$ be the first index with $s_J \le r / t_r^8$ (so $J = O(u_r)$). Classify each inter-cluster edge of the contracted $b_r$-tree selected at step $k < n$ ($n \le T m_r$) into \emph{late epochs} $i = 0$ ($k > \tau_{\mathrm{hi}}(s_1)$) and $1 \le i < J$ ($\tau_{\mathrm{hi}}(s_{i+1}) < k \le \tau_{\mathrm{hi}}(s_i)$), and \emph{early epochs} $k \le \tau_{\mathrm{hi}}(s_J)$ (further subdivided down to a fixed large dyadic scale, plus a finite initial segment of at most $n_*$ steps). Every epoch-$i$ jump has label at most $p_{\mathrm{hi}}(s_{i+1}) \le \beta_c + C h_i$, and along any ancestral path the epoch index is nonincreasing.

By \eqref{eq:tight-rad-vol}, \eqref{eq:coarse-rad}, and iterating \eqref{eq:tau-step} from $i = 1$ to $J + \lceil 3 \log t_r \rceil$ with $\lambda_j = \lambda_0 + j$ (choosing $H, \lambda_0, n_*$ large), outside an event of probability $\varepsilon + o(1)$ we have simultaneously: $V_1(n) \subset B_{H r}$; for all $1 \le i < J$, $R_{\mathrm{hi}}(s_i) \le C_{\mathrm{rad}} s_i u_{s_i}$ and $\tau_{\mathrm{hi}}(s_i) \le L_i m_i$ with $L_i := C (\lambda_0 + i)^4$; and for all early scales, $\tau_{\mathrm{hi}}(s_i) \le 4 t_{s_i}^{10} m_i$.

Fix $0 < 2\gamma < \kappa / 2$. Call the source $b_r$-cluster $A$ of an epoch-$i$ jump \emph{qualified} if $|A| \ge m_i t_r^{-\gamma}$ (for $0 \le i < J$), or unconditionally for all early-epoch jumps. By \eqref{eq:Z6-conc} and \eqref{eq:shape-count}, because $s_i^6 \chi(b_r) / m_i^2 \asymp t_r (r / s_i)^2$, the expected number of qualified epoch-$i$ sources in $B_{C_{\mathrm{rad}} s_i u_{s_i}}$ (or $B_{H r}$ for $i = 0$) with $D_1(A) > C_6 r / s_i$ is at most $C'_H u_r^6 t_r^{2\gamma - \kappa}$; taking a union bound over $0 \le i < J$ ensures
\begin{equation}\label{eq:epoch-D1}
  D_1(A) \le C_6 \frac{r}{s_i}
\end{equation}
for all qualified late-epoch sources simultaneously with probability
$1-o(1)$. Here an actual source of a selected inter-cluster edge
is exhausted by the time of that edge. Thus its full volume lies
in the relevant box on the localization event. Equivalently the
shape count above bounds the probability of finding any such
exceptional full cluster in the box.

At each late epoch apply the chain calculation of
Lemma~\ref{lem:path-mass}, Step~2, to $b_r$-clusters in $B_{Hr}$
with microscopic cutoff $v m_i$, $v=t_r^{-16}$, and jumps up to
$\beta_c+C h_i$. The cost of a microscopic step is bounded by
\[
 C h_i\,\EE_{\beta_c}(|K(0)|\wedge\lceil v m_i\rceil)
 \le C h_i\sqrt{v m_i}\, t_r^{2/7}\le t_r^{-7}.
\]
Consequently no microscopic run has more than $O(t_r)$ terms
except with arbitrarily small polynomial failure probability.
For non-microscopic endpoints, the prefactor
$r^6\chi(b_r)/(v m_i)^2$ is bounded by a fixed power of $t_r$
since $r/s_i\le8t_r^8$. Use marking rate $C'h_i^2$ in
\eqref{eq:Z6-320} at volume cutoff $2m_i t_r^{-\gamma/2}$.
The exponential volume cost is bounded. Thus after trimming
microscopic ends every chain within this cutoff has at most
$K u_r$ jumps, except with probability $O(t_r^{-4})$ for $K$
large. In a chain of unqualified sources the first prefix exceeding
$m_i t_r^{-\gamma/2}$ still lies below twice this bound, whereas
its total mass is at most
$C u_r(t_r^{-\gamma}+t_r^{-15})m_i=o(m_i t_r^{-\gamma/2})$.
This contradiction bounds every such chain simultaneously in all
late epochs. After the last qualified jump along a path, the total
volume of the remaining sources through an epoch-$i$ jump is
therefore at most $R_i=C_1m_i t_r^{-\gamma/2}$ by geometric
summation over epochs $j\ge i$.

Now condition on $\mathscr{H}_A$ at the first entry into a $b_r$-cluster $A$. After a first jump to $y \in \ZZ^6 \setminus (U_A \cup A)$ of label at most $\beta_c + C h_i$, consider all simple chains in $G_6^\infty(L) \setminus (U_A \cup A)$ to a terminal cluster containing a marked vertex $v'$ whose jumps satisfy the epoch-$j$ volume bound $R_j$ and label bound $\beta_c + C h_j$ for some $0 \le j < J$. Opening the selected jumps via Proposition~\ref{prop:Z6-internal}(b) yields a $b_r$-cluster $K := K_{b_r}^{U_A \cup A}(y)$ in which each opened jump edge contributes a weight at most $1 + C_2 \sum_{j : \text{root-side} \le R_j} h_j$. Letting $Q_j(y, v') := N_{\le R_j}(y, v')$ in $G_6^\infty(L) \setminus (U_A \cup A)$, summing over all possible residual chains yields the bound
\[
  \EE_{b_r}^{U_A \cup A}\!\left[\sum_{v' \in K} \exp\!\left(C_2 \sum_{j = 0}^{J - 1} h_j Q_j(y, v')\right)\right]
  \le 2\,\EE_{b_r}^{U_A \cup A}\big[|K|\big] + O_M\big(\chi(b_r) t_r^{-M}\big).
\]
For $0\le j<J$ set $\theta_j=C_2Jh_j$,
$n_j=\lceil h_j^{-1}t_r^{-\gamma/8}\rceil$ and
\[
 F_j(n)=\EE_{b_r}^{U_A\cup A}
   \left[\sum_{v'\in K}\1_{\{Q_j(y,v')\ge n\}}\right].
\]
By convexity we can bound the exponential inside the expectation
by the average of $e^{\theta_j Q_j(y,v')}$ over $j$. On
$Q_j<n_j$ each corresponding term is at most
$e^{\theta_j n_j}\le2$ for large $r$, since $J=O(u_r)$.
For the complementary range summation by parts gives
\[
  \EE_{b_r}^{U_A \cup A}\!\left[\sum_{v' \in K} \1_{\{Q_j(y, v') \ge n_j\}} e^{\theta_j Q_j(y, v')}\right]
  = e^{\theta_j n_j} F_j(n_j) + \sum_{n > n_j} \big(e^{\theta_j n} - e^{\theta_j (n - 1)}\big) F_j(n).
\]
Applying \eqref{eq:Z6-319} to $F_j(n)$ and noting that $\theta_j \sqrt{R_j} = O(u_r t_r^{-\gamma / 4}) = o(1)$, $n_j / \sqrt{R_j} \ge c' t_r^{\gamma / 8}$, and $\chi(b_r) / n_j \le t_r^{O(1)}$, the adjacent-difference factor $e^{\theta_j n} - e^{\theta_j(n-1)} = O(\theta_j e^{\theta_j n})$ cancels the $\sqrt{R_j}$ factor from the geometric tail sum, yielding $O_M(\chi(b_r) t_r^{-M})$ uniformly in $0 \le j < J$. Summing over the first jump from $A$ and dropping $U_A$ in the expectation $\EE_{b_r}^{U_A \cup A}[|K|]$ gives that the conditional expectation of the total number of vertices in all reachable terminal $b_r$-clusters is at most
\[
  C h_i |A|\,\big(g(b_r) D_1(A) + O_M(\chi(b_r) t_r^{-M})\big).
\]

For each late epoch $i$ test a source at its first entry.
Require \eqref{eq:epoch-D1}, $|A|\ge m_i t_r^{-\gamma}$ and
cumulative volume of \emph{all} entered $b_r$-clusters, through $A$,
at most $\min(n,L_i m_i)$, where $L_0=\infty$. The epoch endpoints
are not part of this test. On the event of the simultaneous bounds,
any last qualified source of an ancestral path to a cluster visited
by time $n$ passes its epoch's test. Indeed the source is exhausted
before its jump. All vertices of the terminal cluster can be marked
in the preceding estimate, even if the invasion has visited just
one of them.

For the early epochs $i\ge J$ down to the fixed large dyadic
cutoff, impose only the cumulative bound $4t_{s_i}^{10}m_i$.
Use $D_1\le G(b_r)^{-1}$ and charge the first jump at rate
$C h_i$. Before the cutoff there are at most $n_*$ initial steps
on the chosen event. For these impose only the budget $n_*$ and
bound the first-jump probability by one per edge. If the path has
no qualified jump, apply the residual-chain estimate directly at
the root with no deleted vertices. Thus the total expected count
in these cases divided by $m_r$ is at most
\[
 C\frac{\chi(b_r)}{m_r}
 \left(1+n_*+\sum_{i\ge J} t_{s_i}^{10}\sqrt{m_i}\right)=o(1),
\]
where the sum stops at the fixed cutoff. Indeed it is bounded by
$C t_r^{10}\sqrt{m_J}$ and $s_J\le r/t_r^8$.
The deterministic early cutoff is chosen so that the eventual
coarse bounds hold above it with the prescribed high probability.
There are only finitely many possible terminal dyadic scales
there, so $n_*$ can then be chosen by almost sure finiteness of
their last high times.

For the late epochs sum the first-entry estimates, using
$h_i/h_r\asymp(r/s_i)^2$ and \eqref{eq:epoch-D1}. Each cluster of
volume greater than $a m_r$ contributes at least $a m_r$ marks.
Dividing by this number gives
\[
  \PP\big(U_{\max}(r, n) > a m_r\big)
  \le \varepsilon + o(1) + \frac{C}{a} \sum_{i = 0}^{J - 1} \left(\frac{r}{s_i}\right)^3 \min\!\left(\frac{n}{m_r},\; L_i \frac{m_i}{m_r}\right).
\]
For $i \ge 1$, the $i$-th summand is bounded by $C (\lambda_0 + i)^4 8^{-i}$, which is summable in $i$. Fixing $\varepsilon > 0$ and $T$ first, taking $\limsup_{r \to \infty}$, and then sending $a \to \infty$ (with $n = \lfloor T m_r \rfloor$) gives $\lim_{a \to \infty}\limsup_{r \to \infty} \PP(U_{\max}(r, \lfloor T m_r \rfloor) > a m_r) \le \varepsilon$, proving \eqref{eq:tight-last-upper} as $\varepsilon \downarrow 0$. Likewise, fixing $\varepsilon > 0$ and $a > 0$, taking $\limsup_{r \to \infty}$ with $n = \lfloor \delta m_r \rfloor$, sending $\delta \downarrow 0$ via dominated convergence against $\sum_{i \ge 1} C(\lambda_0 + i)^4 8^{-i} < \infty$, and finally letting $\varepsilon \downarrow 0$ proves \eqref{eq:tight-last-lower}.
\end{proof}

As an immediate corollary of Lemma~\ref{lem:small-components} and \eqref{eq:tight-height-vol}--\eqref{eq:tight-rad-vol}, Prim's invasion accumulates arbitrarily large macroscopic $b_r$-cluster volume as the volume multiplier $T$ grows.

\begin{corollary}[Lower bound on entered large-cluster volume]\label{cor:large-vol-lower}
For any small fixed $\gamma \in (0, 1/20)$ and integer $n \ge 1$, define
\[
  S_r(n) := \frac{1}{m_r} \sum_{\substack{J \cap V_1(n) \neq \varnothing \\ |J| \ge t_r^{-\gamma} m_r}} |J|,
\]
where the sum runs over distinct full-lattice $b_r$-clusters $J$. Then for every fixed $M < \infty$,
\begin{equation}\label{eq:large-vol-lower}
  \lim_{T \to \infty} \limsup_{r \to \infty} \PP\big(S_r(\lfloor T m_r \rfloor) < M\big) = 0.
\end{equation}
\end{corollary}

\begin{proof}
Set $p := p_{\mathrm{hi}}(r)$ and $n := \lfloor T m_r \rfloor$ with $T > 4M + 4$. By \eqref{eq:tight-rad-vol}, we may restrict to $\{V_1(n) \subset B_{H r}\}$ at arbitrarily small failure probability for $H = H(T)$ large. On this event and the good events of Lemmas~\ref{lem:small-components}(a) and~\ref{lem:giant-suppression}(a), truncating the decomposition \eqref{eq:tau-decomp} at step $n$ (counting the final cluster at full volume if unexhausted) yields
\[
  n \le \tau_{\mathrm{hi}}(r) + t_r^{-\gamma/4} m_r + m_r S_r(n) + \sum_{\substack{A \text{ large } b_r\text{-cluster} \\ A \cap V_1(n) \neq \varnothing}} Z_A.
\]
Filter large entered sources $A$ at first entry by requiring $D_1(A) \le 2$ (which holds for all large clusters in $B_{H r}$ with probability $1 - o(1)$ by \eqref{eq:Z6-conc}) and cumulative volume $\le M m_r$. By \eqref{eq:post-entry-Z}, the expected sum of $Z_A$ over filtered sources is at most $C M m_r$ with $C$ independent of $T$ and $H$. On $\{S_r(n) < M\}$, every entered large cluster passes the filter, so Markov's inequality yields
\[
  \limsup_{r \to \infty} \PP\big(S_r(\lfloor T m_r \rfloor) < M\big)
  \le \limsup_{r \to \infty} \PP\big(\tau_{\mathrm{hi}}(r) > T m_r / 3\big) + \frac{C' M}{T}.
\]
Sending $T \to \infty$ and using $\tau_{\mathrm{hi}}(r) = O_P(m_r)$ from the proof of \eqref{eq:tight-height-vol} gives \eqref{eq:large-vol-lower}.
\end{proof}

\section{Volume-synchronized meeting and proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}\label{sec:proof-main}

We now assemble the mixing infrastructure of Section~\ref{sec:contacts-supercrit} and the single-invasion tightness of Section~\ref{sec:tightness} into the proof of Theorem~\ref{thm:main}. Recall from Definition~\ref{def:model} the two invasions $(V_1(j), \eta_{1,j})$ from $0$ and $(V_2(j), \eta_{2,j})$ from $e_1$, the meeting events $M_j := \{V_1(j) \cap V_2(j) \neq \varnothing\}$, and the disjoint event $D := \bigcap_{j \ge 1} M_j^c$.

\subsection{An unweighted volume-synchronized meeting inequality}\label{subsec:vol-sync}

Fix integers $A \ge 3$, $B \ge 2$, $n \ge 2$ and a deterministic intensity $b \in (0, \beta_c]$. For each $i \in \{1, 2\}$ and vertex $v \in \ZZ^6$, let $\sigma_i(v) := \min\{j \ge 1 : v \in V_i(j)\}$ be the visit index of $v$ in invasion $i$ (with $\sigma_i(v) := \infty$ if $v$ is never visited). For any full-lattice $b$-open cluster $K$ with $|K| \le B n$, set $w(K) := \min(1, |K| / n)$, denote the unentered event by
\[
  E_K^0 := \big\{K \cap \big(V_1(A n) \cup V_2(A n)\big) = \varnothing\big\},
\]
and define the post-$n$ exposure charges and total unweighted cost by
\begin{align}
  L_i(K) &:= \frac{1}{D_L} \sum_{\substack{e = \{v, z\} \in E_L:\; z \in K \\ n < \sigma_i(v) < A n}}
             \left(\max_{\sigma_i(v) \le j < A n} \eta_{i, j} - b\right)_+ \qquad (i \in \{1, 2\}), \label{eq:L-charge}\\
  \mathcal{U}_n &:= \sum_{K:\; |K| \le B n} w(K)\,\1_{E_K^0}\,\big(e^{L_1(K)} - 1\big)\big(e^{L_2(K)} - 1\big). \label{eq:U-cost}
\end{align}

\begin{proposition}[Volume-synchronized deletion-and-lowering inequality]\label{prop:vol-sync}
For every $A \ge 3$, $B \ge 2$, $n \ge 2$, and $b \in (0, \beta_c]$,
\begin{equation}\label{eq:vol-sync}
  \EE\big[\1_{M_{A n}^c}\,\mathcal{U}_n\big] \le (A + 1)\,\PP\big(M_{(A + B) n} \setminus M_n\big).
\end{equation}
\end{proposition}

\begin{proof}
First note a deterministic counting bound: by the cluster exhaustion property of Section~\ref{subsec:defs}, every $b$-cluster $K$ entered by $V_1(A n)$ is completely exhausted before $V_1(A n)$ moves to the next cluster, except possibly the single cluster containing the $A n$-th vertex. Therefore,
\begin{equation}\label{eq:exhaust-weight}
  \sum_{\substack{K:\; K \cap V_1(A n) \neq \varnothing \\ |K| \le B n}} w(K) \le A + 1,
\end{equation}
and whenever both $V_1(A n)$ and $V_2(A n)$ intersect a common $b$-cluster $K$ with $|K| \le B n$, each invasion exhausts $K$ within at most $|K| \le B n$ additional steps, forcing $M_{(A + B) n}$ to occur.

Now fix a deterministic finite connected vertex set $K \subset \ZZ^6$ with $|K|\le Bn$ and $0,e_1\notin K$.
Sets containing a seed have zero contribution to the left side.
Condition on the event $\mathcal{E}_K$ that $K$ is a full-lattice $b$-open cluster (every edge of $\partial_E K$ has label $> b$) together with all edge labels $(\omega_e)_{e \notin \partial_E K}$ outside $\partial_E K$. Conditional on this information, the boundary excesses $(\omega_e - b)_{e \in \partial_E K}$ are independent $\operatorname{Exp}(D_L^{-1})$ random variables. Run the two Prim invasions on the deleted graph $G_6^\infty(L) \setminus K$, obtaining deterministic sequences $(V_1^{\setminus K}(j), \eta_{1,j}^{\setminus K})$ and $(V_2^{\setminus K}(j), \eta_{2,j}^{\setminus K})$. Assume both deleted sequences have at least $A n$ vertices and are disjoint up to step $A n$ (otherwise $\1_{M_{A n}^c} \1_{E_K^0} = 0$ identically).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex, every node/.style={font=\small}]
  \draw[rounded corners=6pt, fill=blue!10, draw=blue!60!black, thick] (-5.7, 1.45) rectangle (-3.1, 2.35);
  \node at (-4.4, 1.9) {$V_1^{\setminus K}(n)$ (fixed)};
  \draw[rounded corners=6pt, fill=blue!22, draw=blue!70!black, thick] (-2.75, 1.45) rectangle (0.55, 2.35);
  \node at (-1.1, 1.9) {$V_1^{\setminus K}(An) \setminus V_1^{\setminus K}(n)$};
  \draw[->, thick, blue!70!black] (-3.1, 1.9) -- (-2.75, 1.9);

  \draw[rounded corners=6pt, fill=red!10, draw=red!60!black, thick] (-5.7, -2.35) rectangle (-3.1, -1.45);
  \node at (-4.4, -1.9) {$V_2^{\setminus K}(n)$ (fixed)};
  \draw[rounded corners=6pt, fill=red!22, draw=red!70!black, thick] (-2.75, -2.35) rectangle (0.55, -1.45);
  \node at (-1.1, -1.9) {$V_2^{\setminus K}(An) \setminus V_2^{\setminus K}(n)$};
  \draw[->, thick, red!70!black] (-3.1, -1.9) -- (-2.75, -1.9);

  \draw[fill=green!12, draw=green!50!black, very thick] (5.2, 0) ellipse (1.55cm and 1.1cm);
  \node[align=center] at (5.2, 0) {$b$-cluster $K$\\$|K| \le Bn$};

  \draw[dashed, thick, gray!75!black] (-3.3, 1.45) .. controls (-1.7, 0.35) and (1.6, 0.5) .. (3.68, 0.32);
  \draw[dashed, thick, gray!75!black] (-3.3, -1.45) .. controls (-1.7, -0.35) and (1.6, -0.5) .. (3.68, -0.32);
  \node[gray!70!black, font=\footnotesize] at (-0.2, 0) {other excesses kept above threshold};

  \draw[->, very thick, blue!75!black] (0.55, 1.9) -- (3.85, 0.68)
    node[pos=0.52, above=3pt, sloped, font=\footnotesize] {$S_1$ (charge $L_1^\circ(K)$)};
  \draw[->, very thick, red!75!black] (0.55, -1.9) -- (3.85, -0.68)
    node[pos=0.52, below=3pt, sloped, font=\footnotesize] {$S_2$ (charge $L_2^\circ(K)$)};
\end{tikzpicture}
\caption{The deletion-and-lowering coupling in Proposition~\ref{prop:vol-sync}. Keeping the scaled excesses on $\partial_E K \setminus (S_1 \cup S_2)$ above their avoidance thresholds $d_e$ preserves both initial segments $V_1(n)$ and $V_2(n)$ (maintaining $M_n^c$), while lowering at least one edge in each of the disjoint post-$n$ boundary edge sets $S_1$ and $S_2$ ensures that both invasions enter $K$ by step $An$, and hence meet by step $(A + B)n$.}
\label{fig:vol-sync}
\end{figure}

For each edge $e = \{v, z\} \in \partial_E K$ with $z \in K$, let $d_{i, e} := D_L^{-1}(\max_{\sigma_i^{\setminus K}(v) \le j < A n} \eta_{i,j}^{\setminus K} - b)_+$ if $\sigma_i^{\setminus K}(v) < A n$, and $d_{i, e} := 0$ otherwise; set $d_e := \max(d_{1, e}, d_{2, e})$. The event $E_K^0$ occurs if and only if $D_L^{-1}(\omega_e - b) > d_e$ for every $e \in \partial_E K$ (which holds with conditional probability $\exp(-\sum_{e \in \partial_E K} d_e)$), and on $E_K^0$ the true invasions coincide with the deleted invasions up to step $A n$.

For $i=1,2$ define from the deleted trajectories
\[
 S_i=\{\{v,z\}\in\partial_E K:\ z\in K,\ n<\sigma_i^{\setminus K}(v)<An\},
 \qquad L_i^\circ(K)=\sum_{e\in S_i}d_e .
\]
The two sets are disjoint, and $d_e=d_{i,e}$ on $S_i$.
The charges $L_i^\circ(K)$ are fixed by the conditioning.
On $E_K^0$ we have $L_i(K)=L_i^\circ(K)$.

Let $F_K$ be the event that the scaled excess
$D_L^{-1}(\omega_e-b)$ exceeds $d_e$ for every edge off
$S_1\cup S_2$, while in each $S_i$ at least one scaled excess is
at most $d_e$. These excesses are independent exponentials of mean
one. Writing $\PP_*$ and $\EE_*$ for conditional probability and
expectation, we obtain
\begin{align*}
 \PP_*(F_K)
 &=\exp\left(-\sum_{e\in\partial_E K}d_e\right)
       \prod_{i=1}^2 (e^{L_i^\circ(K)}-1)\\
 &=\EE_*\left[\1_{E_K^0}
       \prod_{i=1}^2(e^{L_i(K)}-1)\right].
\end{align*}
Until entry into $K$, each true invasion follows its deleted
trajectory. On $F_K$ the first $n$ vertices of both invasions
are unchanged, since the edges in $S_1\cup S_2$ first become
available after that time. A lowered edge on each side forces
entry by time $An$, apart from null ties. Thus $M_n^c$ and
$M_{(A+B)n}$ both hold on $F_K$. Multiply by $w(K)$, integrate
over the conditioning data on $\mathcal E_K$ and sum over $K$.
The total weight on the meeting event is at most $A+1$ by
\eqref{eq:exhaust-weight}, proving \eqref{eq:vol-sync}.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}\label{subsec:proof-main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $d > 0$, let $r := 2^k$ for a large integer $k$, and set $t := t_r$, $q := t_r$, $m := m_r$, $h := h_r$, $b := b_r = \beta_c - h$, $b' := \beta_c - h / 2$, and $n := \lfloor m \rfloor$. Assume $\PP(M_n^c) \ge d$. We will select deterministic integers $A \ge 3$ and $B \ge 2$ and a constant $c_d > 0$ (all independent of $k$) and prove \eqref{eq:main-rate}.

\emph{Step 1: Removing the old clusters visited by step $n$.} Let $\mathcal{O}$ be the family of all full-lattice $b$-clusters intersecting $V_1(n) \cup V_2(n)$. Notice that $\mathcal{O}$ is determined by the entire $b$-open/closed configuration together with the two invasions up to step $n$. Choose $\gamma>0$ sufficiently small for
Propositions~\ref{prop:uniform-rows} and~\ref{prop:mixing} and
Corollary~\ref{cor:large-vol-lower}. We choose the remaining
constants in the following order.
\begin{enumerate}[label=(\arabic*)]
  \item By \eqref{eq:tight-last-upper} (Theorem~\ref{thm:tightness}) applied to both roots at $T = 1$, fix $B_0 \ge 1$ so that with failure probability $< d / 16$ (for all large $k$), every cluster in $\mathcal{O}$ has volume at most $B_0 m$, and hence $\sum_{J \in \mathcal{O}} |J| \le 2(1 + B_0) m$ (accounting for the single possibly unexhausted $n$-th cluster of each root).
  \item By Corollary~\ref{cor:large-vol-lower} applied to both roots, fix an integer $T_0 > 2$ so that with failure probability $< d / 16$, both invasions satisfy $S_r(T_0 n) \ge 2(1 + B_0) + 2$. We may use the corollary with $T_0-1$ since $\lfloor(T_0-1)m\rfloor\le T_0n$ for large $k$.
  \item By \eqref{eq:tight-last-upper} and \eqref{eq:tight-rad-vol} applied to both roots, fix an integer $B_1 \ge 1$ and $C_1 \ge 1$ so that with combined failure probability $< d / 16$, every $b$-cluster intersecting $V_1(T_0 n) \cup V_2(T_0 n)$ has volume at most $B_1 m$ and $V_1((T_0 + B_1 + 2) n) \cup V_2((T_0 + B_1 + 2) n) \subset B_{C_1 r}$.
\end{enumerate}
Define the initial family of \emph{new} macroscopic sources
\[
  \mathcal{A}_0 := \big\{J \notin \mathcal{O} : t^{-\gamma} m \le |J| \le B_1 m,\; J \subset B_{C_1 r}\big\}.
\]
On the intersection of the three events above, both invasions enter clusters in $\mathcal{A}_0$ of total volume at least $m$ by step $T_0 n$. Indeed, after subtracting all old clusters there
is at least $2m$ of new large volume for each root. Even the last
partly visited cluster is exhausted by $(T_0+B_1+2)n$, since
$B_1m\le(B_1+2)n$ for large $k$. Thus every such cluster lies
entirely in the prescribed box.

\emph{Step 2: Contact-matrix mixing after deleting $\mathcal{O}$.} Recall from Section~\ref{subsec:mixing} the $k_{\mathrm{mix}}$-layer families $\mathcal{A}_1, \dots, \mathcal{A}_{k_{\mathrm{mix}}} \subseteq \mathcal{T}$ (with fixed volume lower bound $d_* m$ and upper bound $B_{\mathcal{T}} m$) and the intermediary family $\mathcal{K}$ (with volume bounds $[d' m, B' m]$). By Propositions~\ref{prop:uniform-rows} and~\ref{prop:mixing}, there is an event $\mathcal{B}$ depending \emph{only} on the $b$-open/closed configuration with $\PP_b(\mathcal{B}^c) < d / 8$ (for large $k$) on which $|\mathcal{T}| + |\mathcal{K}| \le C_2 t$ and the following hold for \emph{every} deleted collection $\mathcal{O}$ satisfying $\sum_{J \in \mathcal{O}} |J| \le 2(1 + B_0) m$:
\begin{itemize}
  \item At most $2(1+B_0)/\min(d_*,d')$ members of each
  positive layer or intermediary list are lost. Each removed target
  costs at most $t^{-\gamma'}$ in the physical row sum. Since
  $\gamma'>\gamma$, the remaining row sum is at least half the
  original one. After extension by zero, the deleted transition
  matrix is entrywise at most twice the original matrix.
  Nonnegativity therefore bounds each row of its product by
  $2^{k_{\mathrm{mix}}}$ times the corresponding undeleted row.
  In particular the norm bound \eqref{eq:l2-dispersion} persists
  with this fixed multiplier.
  \item Use Proposition~\ref{prop:mixing}(b) from the outset
  with the enlarged norm bound. After extending outputs by zero
  on the removed clusters, each deleted intermediary costs at most
  $1/t$ in \eqref{eq:common-intermediary}. The total loss is $O(1/t)$,
  leaving a lower bound of $c_{\mathrm{int}}/2$.
\end{itemize}
Set $\mathcal{H} := \mathcal{B} \cap \{\sum_{J \in \mathcal{O}} |J| \le 2(1 + B_0) m\}$. For each $K \in \mathcal{K} \setminus \mathcal{O}$, define
\[
  f_{k_{\mathrm{mix}}}(J; K) := \1_{\{J \neq K\}} \min\big(1, t h W(J, K)\big) \qquad (J \in \mathcal{A}_{k_{\mathrm{mix}}} \setminus \mathcal{O}),
\]
and propagate backward by $f_j(\cdot; K) := P_j f_{j+1}(\cdot; K)$ ($0 \le j < k_{\mathrm{mix}}$, using the $\mathcal{O}$-deleted matrices $P_j$). On the event where each invasion has entered total volume at least $m$ in $\mathcal{A}_0$ by step $T_0 n$, form two probability vectors $x^{(1)}, x^{(2)}$ on $\mathcal{A}_0$ by taking mass exactly $m$ from the entered sources of each invasion (truncating the last source if needed) and normalizing by $m$. By \eqref{eq:l2-dispersion} and \eqref{eq:common-intermediary},
\[
  \frac{1}{t} \sum_{K \in \mathcal{K} \setminus \mathcal{O}} \big\langle x^{(1)}, f_0(\cdot; K) \big\rangle \big\langle x^{(2)}, f_0(\cdot; K) \big\rangle \ge \frac{c_{\mathrm{int}}}{2}.
\]
Because every term lies in $[0, 1]$ and $|\mathcal{K}| \le C_2 t$, there exist fixed constants $\theta, c' > 0$ such that at least $c' t$ intermediaries $K \in \mathcal{K} \setminus \mathcal{O}$ satisfy $\langle x^{(i)}, f_0(\cdot; K) \rangle \ge 2\theta$ for both $i \in \{1, 2\}$. Define the level sets
\[
  \mathcal{G}_j(K) := \big\{J \in \mathcal{A}_j \setminus \mathcal{O} : f_j(J; K) \ge 2^{-j} \theta\big\} \qquad (0 \le j \le k_{\mathrm{mix}}).
\]
For every such $K$, each invasion enters total volume at least $\theta m$ in $\mathcal{G}_0(K)$ by step $T_0 n$. Letting $E_0(K)$ be the event that both invasions enter volume at least $\theta m$ in $\mathcal{G}_0(K)$ by step $T_0 n$, our combined failure probability ($< d/16 + d/16 + d/16 + d/8 < d/2$) together with $\PP(M_n^c) \ge d$ yields
\begin{equation}\label{eq:base-E0}
  a_0 := \frac{1}{t}\,\EE\!\left[\1_{\mathcal{H}} \1_{M_n^c} \sum_{K \in \mathcal{K} \setminus \mathcal{O}} \1_{E_0(K)}\right] \ge c_3(d) > 0.
\end{equation}

\emph{Step 3: Protecting the first $n$ vertices and iterating Harris transfer.} Condition on the $\sigma$-algebra $\mathscr{G}_n$ generated by the entire $b$-open/closed configuration together with all edge labels having at least one endpoint in $V_1(n) \cup V_2(n)$. Because running both invasions up to step $n$ queries only edges incident to $V_1(n) \cup V_2(n)$, all remaining edges outside $\mathscr{G}_n$ retain their exact independent conditional laws given their $b$-open/closed states. Crucially, the events $\mathcal{H}$ and $M_n^c$, the deleted family $\mathcal{O}$, the matrices $P_j$, and all sets $\mathcal{G}_j(K)$ are $\mathscr{G}_n$-measurable, and \emph{every cluster in $(\mathcal A_0\cup\cdots\cup\mathcal A_{k_{\mathrm{mix}}}\cup\mathcal K)\setminus\mathcal O$ is disjoint from $V_1(n) \cup V_2(n)$}.

Choose deterministic integers $T_0 < T_1 < \dots < T_{k_{\mathrm{mix}}}$ inductively, and for $1 \le j \le k_{\mathrm{mix}}$ define $E_j(K)$ to be the event that both invasions enter $\mathcal{G}_j(K)$ by step $T_j n$, setting
\[
  a_j := \frac{1}{t}\,\EE\!\left[\1_{\mathcal{H}} \1_{M_n^c} \sum_{K \in \mathcal{K} \setminus \mathcal{O}} \1_{E_j(K)}\right].
\]
To bound $a_{j+1}$ from below in terms of $a_j$, fix $K \in \mathcal{K} \setminus \mathcal{O}$ (on $\mathcal{H} \cap M_n^c$) and let $J_* := \bigcup_{J \in \mathcal{G}_{j+1}(K)} J$. Condition further on all edge labels outside the unrevealed boundary set $\partial_E^{\mathrm{new}} J_*$ consisting of all $b$-closed edges between $J_*$ and $\ZZ^6 \setminus (J_* \cup V_1(n) \cup V_2(n))$. Run both invasions on the deleted graph $G_6^\infty(L) \setminus J_*$ up to step $T_j n$ (or exhaustion); since $J_*$ is disjoint from $V_1(n) \cup V_2(n)$, the first $n$ vertices of both deleted invasions coincide identically with $V_1(n)$ and $V_2(n)$, so $M_n^c$ is preserved. Call invasion $i \in \{1, 2\}$ \emph{qualified} if its deleted trajectory satisfies the single-root condition of $E_j(K)$ by step $T_j n$. Observe:
\begin{itemize}
  \item If invasion $i$ is \emph{not} qualified, then whenever it satisfies the true single-root condition of $E_j(K)$, its true trajectory must have deviated from the deleted trajectory before step $T_j n$, meaning it already entered $J_*$ by step $T_j n < T_{j+1} n$.
  \item If invasion $i$ \emph{is} qualified, then its deleted trajectory enters sources in $\mathcal{G}_j(K)\setminus\mathcal G_{j+1}(K)$ of total volume at least $\theta m$ (if $j = 0$) or at least $d_* m$ (if $j \ge 1$). Because every $A \in \mathcal{G}_j(K)$ satisfies $f_j(A; K) \ge 2^{-j} \theta$ and $f_{j+1} \le 1$, at least $2^{-j-1} \theta$ of its row probability goes to $\mathcal{G}_{j+1}(K)$, so the total contact rate $h W(\text{entered sources}, J_*)$ along unrevealed edges in $\partial_E^{\mathrm{new}} J_*$ is at least a fixed positive constant. Hence with conditional probability at least $v > 0$ (depending only on $\theta, k_{\mathrm{mix}}, c_*, d_*$), at least one edge of $\partial_E^{\mathrm{new}} J_*$ incident to these entered sources has label $\le b' = \beta_c - h / 2$. Whenever this happens, either the true invasion deviates earlier into $J_*$, or it reaches the corresponding source by step $T_j n$ and must enter $J_*$ before exhausting the $b'$-open cluster of that source.
\end{itemize}
Let $\mathcal{D}_j$ be the event that either invasion visits a vertex by step $T_j n$ whose full-lattice $b'$-open cluster has volume exceeding $(T_{j+1} - T_j) n$. On $\mathcal{D}_j^c$, entering $J_*$ before exhausting that $b'$-cluster guarantees entry into $J_*$ by step $T_{j+1} n$. Let $\mathscr{C}$ denote the conditioned data (everything outside $\partial_E^{\mathrm{new}} J_*$), let $I_i$ be the event that invasion $i$ enters $J_*$ by step $T_{j+1} n$, let $E_i^{\mathrm{old}}$ be the single-root condition of $E_j(K)$ for invasion $i$, and set $z := \PP(\mathcal{D}_j \mid \mathscr{C})$. Notice that each $I_i$ is \emph{decreasing} in the unrevealed labels $(\omega_e)_{e \in \partial_E^{\mathrm{new}} J_*}$ (lowering an edge into $J_*$ can only bring forward the entry time into $J_*$). Applying the Harris--FKG inequality to $I_1, I_2$ on the independent unrevealed labels $(\omega_e)_{e \in \partial_E^{\mathrm{new}} J_*}$, we check all three qualification cases: when both roots are qualified, $\PP(I_1 \cap I_2 \mid \mathscr{C}) \ge (v - z)_+^2 \ge v^2 - 2z$; when only one root is qualified, $\PP(I_1 \cap I_2 \mid \mathscr{C}) \ge (v - z)_+ \PP(E_{\mathrm{other}}^{\mathrm{old}} \mid \mathscr{C}) \ge v^2 \PP(E_1^{\mathrm{old}} \cap E_2^{\mathrm{old}} \mid \mathscr{C}) - z$; and when neither is qualified, $E_1^{\mathrm{old}} \cap E_2^{\mathrm{old}} \subseteq I_1 \cap I_2$. In every case,
\[
  \PP(I_1 \cap I_2 \mid \mathscr{C})
  \ge v^2\,\PP(E_1^{\mathrm{old}} \cap E_2^{\mathrm{old}} \mid \mathscr{C}) - 2\,\PP(\mathcal{D}_j \mid \mathscr{C}).
\]
Integrating back over $\mathscr{C}$ and summing over $K \in \mathcal{K} \setminus \mathcal{O}$ (using $|\mathcal{K}| \le C_2 t$) yields
\[
  a_{j+1} \ge v^2 a_j - 2 C_2\,\PP(\mathcal{D}_j).
\]
To make the choices independent of $k$, set
$\alpha_0=c_3(d)$ and $\alpha_{j+1}=v^2\alpha_j/2$.
Given $T_j$, take $r'$ with $h_{r'}=h/2$. Then $r'\asymp r$
and $m_{r'}=4m$. By \eqref{eq:tight-last-upper} at $r'$ we can
choose the integer $T_{j+1}>T_j$ such that
$2C_2\PP(\mathcal D_j)\le v^2\alpha_j/2$ for all large $k$.
Starting at \eqref{eq:base-E0}, induction gives $a_j\ge\alpha_j$
for all large $k$ satisfying $\PP(M_n^c)\ge d$. In particular
$a_{k_{\mathrm{mix}}}\ge\alpha_{k_{\mathrm{mix}}}=:c_4(d)>0$.

\emph{Step 4: Exhaustion, late high choice, and applying Proposition~\ref{prop:vol-sync}.} Next choose integers $T_* > T_{k_{\mathrm{mix}}}$ and $A > T_* + 1$ sequentially using \eqref{eq:tight-last-upper} (at intensities $b$ and $b'$) so that outside an event of probability at most $c_4(d) / (4 C_2)$:
\begin{enumerate}[label=(\roman*)]
  \item every $b$-cluster entered by either invasion by step $T_{k_{\mathrm{mix}}} n$ is completely exhausted by step $T_* n$; and
  \item each invasion $i \in \{1, 2\}$ selects at least one edge of label $\eta_{i, j} \ge b'$ for some $T_* n \le j < A n$ (otherwise the $T_*n$-th vertex and all subsequent vertices through time $An$ would lie in the single $b'$-cluster of the $T_* n$-th vertex, whose volume exceeds $(A - T_*) n$).
\end{enumerate}
Let $G_{\mathrm{hi}}$ be the event in (ii), and for each $K \in \mathcal{K} \setminus \mathcal{O}$ let $C_i(K)$ be the number of physical edges between $V_i(T_* n) \setminus V_i(n)$ and $K$. Define the bounded random variable
\[
  Z := \frac{1}{t}\,\1_{\mathcal{H}}\,\1_{G_{\mathrm{hi}}} \sum_{\substack{K \in \mathcal{K} \setminus \mathcal{O} \\ E_K^0 \text{ holds}}}
       \prod_{i = 1}^2 \min\!\left(1,\, \frac{t h C_i(K)}{D_L}\right) \le C_2.
\]
Each invasion visits at most $A / d' + 1$ clusters of $\mathcal{K}$ by step $A n$ (each exhausted cluster uses at least $d^\prime m$ vertices and at most one is incomplete), so restricting the sum from $K \in \mathcal{K} \setminus \mathcal{O}$ to those satisfying $E_K^0$ deletes at most $O(1/t) = o(1)$ from the normalized sum. Whenever $E_{k_{\mathrm{mix}}}(K)$ holds and (i) holds, each invasion has exhausted a cluster $J_i \in \mathcal{G}_{k_{\mathrm{mix}}}(K)$ completely inside $V_i(T_* n) \setminus V_i(n)$ (since $J_i \notin \mathcal{O}$), giving $t h C_i(K) / D_L \ge t h W(J_i, K) \ge 2^{-k_{\mathrm{mix}}} \theta$ since $f_{k_{\mathrm{mix}}}(K;K)=0$ when this coordinate is present. Consequently,
\[
  \EE\big[\1_{M_n^c} Z\big] \ge 4^{-k_{\mathrm{mix}}} \theta^2 \left(a_{k_{\mathrm{mix}}} - \frac{c_4(d)}{4} - o(1)\right) \ge c_5(d) > 0.
\]

Finally, fix an integer $B \ge \max(2, \lceil 2 B' \rceil)$ so that every $K \in \mathcal{K}$ has $|K| \le B n$ and $w(K) \ge \min(1, d')$. On $G_{\mathrm{hi}}$, every vertex $v \in V_i(T_* n) \setminus V_i(n)$ satisfies $\max_{\sigma_i(v) \le j < A n} \eta_{i, j} - b \ge b' - b = h / 2$, so \eqref{eq:L-charge} gives $L_i(K) \ge h C_i(K) / (2 D_L)$. Since $t \ge 1$ and $e^u - 1 \ge u$ for all $u \ge 0$, we have for each $i \in \{1, 2\}$ that
\[
  e^{L_i(K)} - 1 \ge L_i(K) \ge \frac{h C_i(K)}{2 D_L} \ge \frac{1}{2 t}\min\!\left(1,\, \frac{t h C_i(K)}{D_L}\right).
\]
Multiplying this bound across $i = 1, 2$, summing over $K \in \mathcal{K} \setminus \mathcal{O}$ with $E_K^0$ in \eqref{eq:U-cost}, and multiplying by $t$, we obtain
\[
  t\,\mathcal{U}_n \ge \frac{1}{4}\min(1, d')\,Z.
\]
Set $p_k := \PP(M_{(A + B) n} \setminus M_n)$. Since $Z \le C_2$ and $M_n^c \setminus M_{A n}^c \subseteq M_{(A + B) n} \setminus M_n$, we have $\EE[\1_{M_{A n}^c} Z] \ge \EE[\1_{M_n^c} Z] - C_2 p_k \ge c_5(d) - C_2 p_k$. Applying Proposition~\ref{prop:vol-sync} yields
\[
  t (A + 1) p_k \ge t\,\EE\big[\1_{M_{A n}^c}\,\mathcal{U}_n\big] \ge \frac{1}{4}\min(1, d')\,\big(c_5(d) - C_2 p_k\big),
\]
which rearranges to $p_k \ge c_d / k$ for all sufficiently large $k$, proving \eqref{eq:main-rate}.

\emph{Step 5: Almost sure connectivity of $\mathfrak{F}$.} Suppose for contradiction that $\PP(D) = d > 0$. Then $\PP(M_{n_k}^c) \ge d$ for all $k$, so \eqref{eq:main-rate} gives $\PP(M_{(A + B) n_k} \setminus M_{n_k}) \ge c_d / k$ for all $k \ge k_0$. Since $n_{k+1} / n_k \to 16$, every positive integer belongs to at most $C_{A, B}$ intervals $(n_k, (A + B) n_k]$, whence
\[
  \sum_{k = k_0}^\infty \frac{c_d}{k} \le \sum_{k = k_0}^\infty \PP\big(M_{(A + B) n_k} \setminus M_{n_k}\big) \le C_{A, B} < \infty,
\]
a contradiction. Thus $\PP(D) = 0$. Every edge $e_j$ selected by Prim's invasion is the unique minimal-label edge across the finite cut $\partial_E V_i(j)$, so it cannot be the maximal-label edge of any finite cycle and therefore belongs to $\mathfrak{F}$. On $D^c$, the union of the two finite parent-edge paths from $0$ and $e_1$ to a common vertex connects $0$ to $e_1$ in $\mathfrak{F}$. By translation invariance, coordinate symmetry, and countable intersection over all edges $\{x, y\}$ of the nearest-neighbour lattice $\ZZ^6 \subset G_6^\infty(L)$, we conclude that $\PP(N(\mathfrak{F}) = 1) = 1$.
\end{proof}

\begin{remark}[Why the proof stops at $d = 6$ and fails in $d \ge 7$]\label{rem:d7-check}
The factor that matters in Step~4 is the reciprocal of
$q_r=r^d X_r/m_r^2$. In six dimensions $q_{2^k}=k\log 2$.
In seven dimensions the mean-field scales in Table~\ref{tab:scales}
give $q_r=r^7r^2/(r^4)^2=r$. The volume-synchronized inequality
\eqref{eq:vol-sync} still holds. Even granting the analogues of
Theorem~\ref{thm:tightness} and Proposition~\ref{prop:mixing}, however,
Step~4 would only give a lower bound of order $2^{-k}$. This is
summable, so the contradiction in Step~5 disappears. More generally,
the mean-field scales give $q_r=r^{d-6}$ for $d\ge7$. On the
nearest-neighbour lattice in these dimensions, Bai, Gu and
Peres~\cite{BaiGuPeres2026} proved that the forest has infinitely
many trees almost surely.
\end{remark}

\section*{AI Statement}
The results of this paper were obtained through interaction with
generative AI. We take full responsibility for them and for the
final manuscript.

\section*{Funding}
The National Natural Science Foundation of China supported Tianyi Bai
(Grant Nos.~12595284, 12595280, and 12501195) and Yuval Peres
(Grant No.~W2531011).

\section*{Formal verification}
The paper is formalized in Lean~4 with Mathlib~\cite{github},
conditionally on the input results quoted from the literature.
We take the statements from~\cite{HutchcroftZ6} as hypotheses
without importing their proofs.


\clearpage
\small
\begin{thebibliography}{99}
\bibitem{Alexander1995}
K. S. Alexander.
\href{https://www.jstor.org/stable/2244781}{Percolation and minimal spanning forests in infinite graphs}.
\emph{Ann. Probab.} \textbf{23} (1995), 87--104.

\bibitem{BaiGuPeres2026}
T. Bai, C. Gu and Y. Peres.
\emph{The minimal spanning forest is disconnected in high dimensions}.
\href{https://arxiv.org/abs/2612.09960v3}{arXiv:2612.09960v3} (2026).

\bibitem{bp3}
T. Bai and Y. Peres.
\emph{The minimal spanning forest on $\ZZ^3$ is connected}.
\href{https://hexagonmath.org/2701.01519v1}{Hexagon 2701.01519v1}~(2027).

\bibitem{github}
T. Bai and Y. Peres.
Lean formalization of the paper.
\href{https://github.com/airwall73/msf-d6-spread-out}{github.com/airwall73/msf-d6-spread-out}~(2027).

\bibitem{HutchcroftZ6}
T. Hutchcroft (project director).
\emph{Large percolation clusters in six dimensions}.
Written by AI assistants at the direction of T. Hutchcroft.
\href{https://github.com/tomhutchcroft/Z6}{github.com/tomhutchcroft/Z6}.

\bibitem{jr}
T. S. Jackson and N. Read.
\href{https://doi.org/10.1103/PhysRevE.81.021130}{Theory of minimum spanning trees. I. Mean-field theory and strongly disordered spin-glass model}.
\emph{Phys. Rev. E} \textbf{81} (2010), 021130.

\bibitem{lps}
R. Lyons, Y. Peres and O. Schramm.
\href{https://arxiv.org/abs/math/0412263}{Minimal spanning forests}.
\emph{Ann. Probab.} \textbf{34} (2006), 1665--1692.

\bibitem{ns94}
C. M. Newman and D. L. Stein.
\href{https://doi.org/10.1103/PhysRevLett.72.2286}{Spin-glass model with dimension-dependent ground state multiplicity}.
\emph{Phys. Rev. Lett.} \textbf{72} (1994), 2286--2289.

\bibitem{ns}
C. M. Newman and D. L. Stein.
\href{https://doi.org/10.1007/BF02179805}{Ground-state structure in a highly disordered spin-glass model}.
\emph{J. Statist. Phys.} \textbf{82} (1996), 1113--1132.

\bibitem{NewmanTassionWu2017}
C. M. Newman, V. Tassion and W. Wu.
\href{https://doi.org/10.1002/cpa.21714}{Critical percolation and the minimal spanning tree in slabs}.
\emph{Comm. Pure Appl. Math.} \textbf{70} (2017), 2084--2120.

\bibitem{EngelenburgEtAl2025}
D. van Engelenburg, C. Garban, R. Panis and F. Severo.
\emph{One-arm exponents of high-dimensional percolation revisited}.
\href{https://arxiv.org/abs/2510.21595}{arXiv:2510.21595} (2025).
\end{thebibliography}
\end{document}